\documentclass[11pt,letterpaper]{article}
\title{Post-Processing Low-Degree Polynomials for Planted Clique and Related Models}
\author{Kiril Bangachev}
\date{December 29, 2026}
\usepackage[left=.98in,right=.98in,top=.98in,bottom=.96in,headheight=22pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathpazo}
\usepackage[scaled=.9]{helvet}
\usepackage{xcolor,microtype,booktabs,enumitem,titlesec,fancyhdr,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks,bookmarksnumbered=true,hyperfootnotes=false,
  pdfauthor={Kiril Bangachev},
  pdftitle={Post-Processing Low-Degree Polynomials for Planted Clique and Related Models},
  pdfsubject={Hypothesis testing, polynomial thresholds and planted clique},
  pdfkeywords={low-degree polynomials, polynomial threshold functions, planted clique, graph reconstruction}]{hyperref}
\usepackage{bookmark}
\titleformat{\subsubsection}{\bfseries\normalsize}{}{0pt}{}
\titlespacing*{\subsubsection}{0pt}{10pt plus 2pt minus 2pt}{4pt}
\newcommand{\shortbreak}{\par\needspace{4\baselineskip}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{black!45}\leaders\hrule height .45pt\hfill}}
\titleformat{\section}{\bfseries\Large}{\thesection}{.6em}{}
\titleformat{\subsection}{\bfseries\large}{\thesubsection}{.6em}{}
\titleformat{\paragraph}[runin]{\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{17pt plus 4pt minus 2pt}{9pt}
\titlespacing*{\subsection}{0pt}{12pt plus 3pt minus 2pt}{4pt}
\titlespacing*{\paragraph}{0pt}{6pt plus 2pt minus 1pt}{.55em}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
  {\bfseries\fontsize{22}{26}\selectfont
    Post-Processing Low-Degree Polynomials\\[2pt]for Planted Clique and Related Models\par}
  \vspace{5pt}
  {\large\@author\par}\vspace{3pt}
  {\small\@date\par}
  \end{center}
  \vspace{-9pt}}
\renewenvironment{abstract}{%
 \begin{list}{}{\setlength\leftmargin{1.5em}\setlength\rightmargin{1.5em}}
 \item[]\small\textbf{Abstract.}\enspace\ignorespaces
}{\end{list}}
\makeatother
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv\,#1}}}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\ep}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newtheoremstyle{research}{7pt}{7pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{research}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{definition}{Definition}[section]
\newenvironment{restate}[2]{%
  \par\addvspace{7pt}\noindent
  \textbf{#1~\ref{#2} (restated).}\enspace\ignorespaces
}{\par\addvspace{7pt}\ignorespacesafterend}
\numberwithin{equation}{section}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\TVd}{d_{\rm TV}}
\newcommand{\R}{\mathbb R}
\newcommand{\Law}{\mathcal L}
\newcommand{\cHq}{c_{h,k}}
\newcommand{\cIq}{c_{I,k}}
\newcommand{\wk}{w_k}

\newcommand{\X}{\mathcal X}
\newcommand{\cE}{\mathcal E}
\newcommand{\ii}{\mathrm i}
\newcommand{\Z}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\Adv}{\operatorname{Adv}}

\newcommand{\AIcredit}{\textbf{Use of AI.} Kiril Bangachev initiated the project, 
directed the research questions and proposed the bounded-coefficient problem. 
ChatGPT proposed conjectures, developed proof arguments and drafted the text. 
Additional model runs checked the arguments. The proofs have not been formally verified.}

\begin{document}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}

\maketitle
\begingroup
\renewcommand{\thefootnote}{}\footnotetext{\AIcredit}\endgroup
\begin{abstract}
The low-degree polynomial method is a useful heuristic for predicting
the computational hardness of statistical problems. However, it does
not directly rule out even simple algorithms that post-process the
computed low-degree statistic. In this work, we investigate the power
of post-processing low-degree polynomials for planted clique detection.

First, for fixed $0<\ep<1/2$, every polynomial threshold function
that detects a planted clique of size $\Theta(n^{1/2-\ep})$ with
constant advantage has degree $\Omega((\ep\log n)^2)$. This matches
the low-degree prediction up to absolute multiplicative constants.

Second, we show that with arbitrary (not necessarily computationally
efficient) post-processing of the exact polynomial value, degree one
suffices for detection with high probability. For polynomials invariant
under vertex permutations, the optimal degree is
$\Theta(\log n/\log\log n)$.

Finally, for every fixed $C>0$, we show that for any polynomial $f$
of degree at most $K_{C,\ep}\log\log n$ with integer coefficients
of magnitude at most $n^C$, the distributions of $f$ under the
Erd\H{o}s--R\'enyi and planted clique models have total variation
distance $o(1)$, for some constant $K_{C,\ep}>0$.
\end{abstract}

\section{Introduction}\label{sec:intro}
In the \emph{planted clique testing problem}, we observe a graph on $[n]=\{1,\ldots,n\}$. Under the null law $Q=G(n,1/2)$, each edge is present independently with probability $1/2$. Under the planted law $P$, we first draw a graph from $Q$, independently include each vertex in a set $S$ with probability $\rho=n^{-1/2-\ep}$, and add all missing edges inside $S$. We fix $0<\ep<1/2$, so $\E|S|=n^{1/2-\ep}$.

A test $T$ maps a graph to $\{0,1\}$, with $1$ denoting a decision in favor of the planted law. Its \emph{advantage} is $|\Pr_P[T=1]-\Pr_Q[T=1]|$. Suppose the test sees only the value of a polynomial in the edge indicators. What degree is needed for constant advantage? How does the answer change if the test can only compare that value to a threshold?

\subsection{Main results for planted clique}\label{sec:results}
Write $\ell_n=\log n/\log\log n$ and $D_*=c_{\rm pc}(\ep\log n)^2$, where $c_{\rm pc}$ is the absolute constant in Section~\ref{sec:pcsharp}. The first row concerns mean separation and the others concern detection with constant advantage.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Observation or criterion} & \textbf{Degree} & \textbf{Result} \\
\midrule
Low Degree Polynomials & $(1+o(1))D_*$ & Theorem~\ref{th:intro-threshold}\\
Polynomial Threshold Functions & $\Theta(D_*)$ & Theorem~\ref{th:intro-threshold}\\
Post processing permutation invariant polynomials & $\Theta(\ell_n)$ & Theorem~\ref{th:intro-exact}\\
Post processing any polynomials & $1$ & Theorem~\ref{th:intro-exact}\\
Post processing polynomials with poly-sized bounded integer coefficients & $\Omega_\ep(\log\log n)$ & Theorem~\ref{th:intro-full}\\
\bottomrule
\end{tabular*}\par
\smallskip
\noindent The first two bounds hold with or without vertex symmetry. The optimal degree in the last row is open.
\end{center}

\needspace{9\baselineskip}
\paragraph{Conventions.}
Let $P_k$ denote the planted law with $S$ chosen uniformly among the $k$-subsets of $[n]$, independently of the initial graph. All results in this subsection hold for either alternative $P^\star=P$ or $P^\star=P_{\lfloor n\rho\rfloor}$. Write $X\sim Q$ and $Y\sim P^\star$. We take $n\to\infty$ with $\ep$ fixed. All logarithms are natural unless a base is specified.

We use total degree. A polynomial is \emph{invariant} if relabeling the vertices preserves its value. A test has constant advantage if its advantage is bounded away from zero. It has \emph{both errors $o(1)$} if $\Pr[T(X)=1]=o(1)$ and $\Pr[T(Y)=0]=o(1)$. We impose no restriction on the time needed to evaluate the polynomial or to process its value.

\paragraph{Mean separation and threshold tests.}
A polynomial threshold function (PTF) is a test of the form $\1_{\{f\ge t\}}$ for a real polynomial $f$ and a real cutoff $t$. To compare threshold tests with the low-degree method, define
\[
 A_D=\sup_{\substack{\deg f\le D\\\Var f(X)>0}}
 \frac{|\E f(Y)-\E f(X)|}{\sqrt{\Var f(X)}},
 \qquad
 B_D=\sup_{\substack{\deg f\le D\\t\in\R}}
 \big|\Pr[f(Y)\ge t]-\Pr[f(X)\ge t]\big|.
\]
An empty supremum is zero. Thus $A_D$ measures the largest mean shift in units of the null standard deviation, while $B_D$ measures the best advantage of one threshold.

\shortbreak
\begin{theorem}[Mean separation and polynomial thresholds]\label{th:intro-threshold}
There is an absolute constant $r_*\in(1/3.61,1)$ such that, for every fixed $\delta\in(0,1)$,
\[
 \begin{aligned}
 D\le (1-\delta)D_* &\quad\Longrightarrow\quad A_D=o(1),\\
 D\le (1-\delta)r_*D_* &\quad\Longrightarrow\quad B_D\le n^{-\Omega(1)},\\
 D\ge (1+\delta)D_* &\quad\Longrightarrow\quad A_D\to\infty,\qquad B_D=1-o(1).
 \end{aligned}
\]
In the last line a single invariant polynomial has diverging standardized mean shift and a threshold with both errors $o(1)$. For a uniform clique of size $k$, the first two bounds hold when $k=O(n\rho)$, and all three hold when $k\asymp n\rho$.
\end{theorem}
In particular, the least degree with $A_D\ge1$ is asymptotic to $D_*$. Its ratio to the least degree with $B_D\ge 1/3$ has limit superior at most $r_*^{-1}<3.61$. Section~\ref{sec:pcsharp} gives both constants and proves the theorem in Corollary~\ref{cor:pcsharp}.

\needspace{8\baselineskip}
\paragraph{Arbitrary post-processing.}
For any statistic $F$ with finite range, the best advantage of a binary decision rule on its value is
\[
 \Adv(F)=\sup_{U}\big|\Pr[F(Y)\in U]-\Pr[F(X)\in U]\big|
       =\TV\big(\Law(F(Y)),\Law(F(X))\big),
\]
where $U$ ranges over all subsets of the range. Write $\mathcal C_D(G)$ for the vector of counts of all connected simple graphs with one to $D$ edges in $G$. Each copy is counted once, with no constraints on additional edges. Set
\[
 D_+=2\left\lceil\left(1+\frac{1}{\sqrt{\log\log n}}\right)\ell_n\right\rceil+10
     =(2+o(1))\ell_n .
\]

\needspace{15\baselineskip}
\begin{theorem}[Detection from one exact value]\label{th:intro-exact}
There exists a linear polynomial whose value determines the labeled graph and permits a test with both errors $o(1)$. No constant polynomial has positive advantage. For invariant polynomials the following hold.
\begin{enumerate}[label=(\roman*),leftmargin=1.7em,itemsep=3pt,topsep=3pt]
\item For every $D\ge1$, the value of every invariant polynomial of degree at most $D$ is a function of $\mathcal C_D$. Conversely, one invariant integer polynomial of degree at most $D$ encodes the entire vector.
\item If $D\le\ell_n/84$, then $\Adv(\mathcal C_D)=o(1)$. The bound holds even for any fixed planted set $S$ with $|S|\le n^{1/2-\ep}$, uniformly over its location.
\item At degree at most $D_+$, an explicit invariant integer polynomial permits a test with both errors $o(1)$.
\end{enumerate}
Thus the minimum degree for constant advantage under invariance is $\Theta(\ell_n)$. Both the unrestricted and invariant degree bounds also hold for $P^\star=P_k$ with $k\asymp n\rho$.
\end{theorem}
The proof combines the encoding in Proposition~\ref{prop:encoding}, the count bound in Theorem~\ref{th:countlower} and the reconstruction algorithm in Theorem~\ref{th:recover}. The next result explains the factor $2$ in the upper bound. Whether this factor is needed for detection remains open.

\shortbreak
\begin{theorem}[Reconstruction up to isomorphism]\label{th:intro-reconstruct}
Let $N=\binom n2$. The decoder must recover the observed graph up to a permutation of its vertices.
\begin{enumerate}[label=(\roman*),leftmargin=1.7em,itemsep=3pt,topsep=3pt]
\item Under each of $Q$ and $P^\star$, the explicit polynomial in Theorem~\ref{th:intro-exact}(iii) permits reconstruction with probability $1-o(1)$ using at most $n^{2+o(1)}$ output bits. Given $\mathcal C_{D_+}$, reconstruction takes polynomial time.
\item For every fixed $0<\delta<2$, any decoder given all invariant polynomials of degree at most $(2-\delta)\ell_n$ succeeds with probability $o(1)$ under $Q$.
\item Under $Q$, reconstruction with probability $1-o(1)$ from an observation with at most $2^b$ values requires $b\ge N-\log_2(n!)-o(1)$. A weighted sum of the entries of $\mathcal C_{D_+}$ using $(1+o(1))N$ output bits suffices with probability $1-o(1)$ under both laws.
\item For some $s=(2+o(1))\sqrt{2\log_2 n}$, the multiset of induced $s$-vertex subgraphs, each given up to isomorphism, also suffices with probability $1-o(1)$ under both laws.
\end{enumerate}
\end{theorem}
Section~\ref{sec:general} proves the degree and bit bounds. Appendix~\ref{sec:reconstruction} gives the algorithm and proves part~(iv).

\shortbreak
\begin{theorem}[Changes of decision]\label{th:intro-oscillation}
Let $f$ have degree at most $D$ and let $u_1<\cdots<u_m$ be its distinct values. If a binary rule $\phi$ satisfies $\phi(u_i)\ne\phi(u_{i+1})$ for exactly $s$ indices $i$, then the advantage of $\phi(f)$ is at most $sB_D$. In particular, at degree at most $D_+$, constant advantage requires at least $n^{\Omega(1)}$ changes.
\end{theorem}
Proposition~\ref{prop:oscillation} proves the first assertion by writing $\phi(f)$ as a sum of thresholds and a constant. The second follows from Theorem~\ref{th:intro-threshold} since $D_+=o(D_*)$.

\needspace{19\baselineskip}
\paragraph{Range, coefficients and precision.}
Write $A_e\in\{0,1\}$ for the indicator of an edge $e$. We distinguish integer coefficients in the variables $A_e$ from integer coefficients in the signs $2A_e-1$. In the remaining results, $F$ need not be invariant. Put
\[
 E_n=\frac{n^{-2\ep}}{2\sqrt\pi}.
\]

\shortbreak
\begin{theorem}[Finite range and bounded integer coefficients]\label{th:intro-full}
There exists $c_\ep>0$ such that, for any real polynomial $F$ of degree at most $d$ taking $R$ distinct values on graphs,
\[
 (2/\ep)^d\left(1+\frac{\log R}{\log n}\right)\le c_\ep\log n
 \quad\Longrightarrow\quad
 \Adv(F)\le(1+o(1))E_n .
\]
The edge count attains this bound to leading order. The bound also holds for a vector of such polynomials with joint range of size $R$.

For a single polynomial with integer coefficients of magnitude at most $n^C$ in either basis, where $C>0$ is fixed, constant advantage requires
\[
 d\ge\frac{\log\log n-\log\log\log n-O_{\ep,C}(1)}{\log(2/\ep)} .
\]
For fixed $0<\eta<1$, the bound $\Adv(F)\le(1+o(1))E_n$ holds for all such polynomials of degree at most $(1-\eta)\log\log n/\log(2/\ep)$. For $P^\star=P_k$ with $k\asymp n\rho$, we still have $\Adv(F)=o(1)$ at degree at most $c_{\ep,C}\log\log n$ for some $c_{\ep,C}>0$.
\end{theorem}

\shortbreak
\begin{theorem}[Low bits]\label{th:intro-residues}
Fix $0<\delta<2\ep$ and let $b\ge1$ be an integer. For a degree-$d$ polynomial $F$ with integer coefficients in the indicators,
\[
 d+b-1\le(2\ep-\delta)\log_2 n
 \quad\Longrightarrow\quad
 \Adv(F\bmod 2^b)\le(1+o(1))E_n .
\]
For integer coefficients in the signs, the same conclusion holds whenever $b\le(2\ep-\delta)\log_2 n$, regardless of $d$. The coefficients may be arbitrarily large.
\end{theorem}
Theorems~\ref{full} and~\ref{mod} prove these bounds. We conclude with a construction for the full output.

\shortbreak
\begin{theorem}[Unit coefficients]\label{th:intro-unit}
There is a polynomial in the indicators with coefficients in $\{-1,0,1\}$ and degree at most
\[
 D_*+c_{\rm pc}\ep\log n\log\log n+O_\ep(\log n)
\]
whose value can be thresholded with both errors $o(1)$. The same polynomial and real cutoff work for both planting laws.
\end{theorem}
See Theorem~\ref{upper} for the bound in base-two logarithms and Appendix~\ref{sec:unitproof} for the construction.

\needspace{6\baselineskip}
\subsection{Planted clique and the computational gap}\label{sec:pc}
Write $\cE=\binom{[n]}2$ and $\X=\{-1,1\}^{\cE}$. Under $Q=G(n,1/2)$ the edge signs $X\in\X$ are uniform, with adjacency indicators $A_e=(1+X_e)/2$. Given $X\sim Q$ and $S\subseteq[n]$, define $Y_S$ by $(Y_S)_e=+1$ for $e\subseteq S$ and $(Y_S)_e=X_e$ otherwise. Write $P_k$ for its law when $S$ is a uniform $k$-set. The independent-membership law $P$ is the mixture of the $P_k$ with $k\sim\mathrm{Bin}(n,\rho)$.

Jerrum~\cite{Jer} and Ku\v{c}era~\cite{Kuc} gave early formulations of planted clique. The threshold for unrestricted testing against $P_k$ is $2\log_2 n$ to leading order~\cite[Section~2]{ACV}. For fixed $0<\delta<2$, all tests have advantage $o(1)$ below $(2-\delta)\log_2 n$, and the clique number distinguishes the laws with high probability above $(2+\delta)\log_2 n$.

In our regime the latter argument is particularly simple. Test for a clique of size $b=\lfloor n\rho/2\rfloor$. Under $P$ the planted set has at least $b$ vertices with high probability. Under $Q$ a union bound gives probability at most $\binom nb 2^{-\binom b2}=o(1)$ of such a clique.

\paragraph{Efficient algorithms.}
Sorting vertices by degree recovers the clique for $k\ge C\sqrt{n\log n}$ with $C$ sufficiently large~\cite{AKS,Kuc}. Alon, Krivelevich and Sudakov~\cite{AKS} combined a spectral algorithm with partial enumeration to recover it in polynomial time for $k\ge c\sqrt n$ for every fixed $c>0$. Dekel, Gurel-Gurevich and Peres~\cite{DGP} gave an $O(n^2)$ algorithm for sufficiently large multiples of $\sqrt n$. Deshpande and Montanari~\cite{DM} obtained nearly quadratic time for $k\ge(1+\delta)\sqrt{n/e}$ for any fixed $\delta>0$. Kunisky and Mao~\cite{KM} use signed subgraph counts to improve running times at the square-root scale.

\paragraph{Hardness below the square-root scale.}
The planted clique hypothesis asserts that for $k=n^{1/2-\ep}$ no randomized polynomial-time test has constant advantage. Hirahara and Shimizu~\cite{HS24} relate several formulations of this hypothesis. Reductions from planted clique give conditional lower bounds for sparse principal component detection~\cite{BR,BB19}, community detection~\cite{HWX} and other problems with planted sparse structure~\cite{BBH}. Brennan and Bresler~\cite{BB20} also study variants in which the algorithm receives partial information about the plant.

Unconditional lower bounds are known for restricted classes of algorithms. Feldman et al.~\cite{FGRVX} prove a statistical query lower bound for a distributional variant of bipartite planted clique. A sequence of works studied the sum-of-squares relaxation of the clique number~\cite{DMsos,HKP,MPW,RS}. Barak et al.~\cite{BHK} showed that even under $Q$ the degree-$d$ relaxation has value at least $n^{1/2-o(1)}$ with high probability for $d=o(\log n)$. Our model restricts the degree of a polynomial in the observed edges and allows unlimited time for evaluation and decoding.

\needspace{6\baselineskip}
\subsection{Low-degree polynomials and mean separation}\label{sec:criteria}
The low-degree method grew out of the pseudocalibration argument for planted clique~\cite{BHK} and subsequent work by Hopkins and Steurer~\cite{HS17} and Hopkins et al.~\cite{HKPRSS}. In~\cite{Hop18}, Hopkins formulated a general conjecture relating the power of simple statistics to computational hardness. He characterized the optimal statistic for mean separation and worked out the planted clique example. Kunisky, Wein and Bandeira~\cite{KWB} developed the low-degree likelihood-ratio approach to hypothesis testing further.

We now allow $P$ and $Q$ to be any alternative and null laws on the same coordinate space with the required moments. In this notation, the mean separation in Section~\ref{sec:results} and the corresponding degree are
\[
 A_D=\sup_{\deg f\le D,\ \Var_Q f>0}
 \frac{|\E_P f-\E_Q f|}{\sqrt{\Var_Q f}},\qquad
 d_{\rm LD}=\min\{D:A_D\ge1\}.
\]
We use total degree, set an empty supremum of advantages to zero and take $\min\varnothing=+\infty$. On the cube we multilinearize. The change between indicators and signs preserves degree, although it can change the coefficients substantially.

\paragraph{Computing the optimum.}
Suppose $Q$ is a product of fair signs and standard Gaussians. We assume $P$ is supported on the same product of sign cubes and Euclidean spaces and has the moments used below. Index the coordinates by $e$. A multi-index $\alpha$ assigns $\alpha_e\in\{0,1\}$ to a sign and $\alpha_e\in\{0,1,\ldots\}$ to a Gaussian. Write $|\alpha|=\sum_e\alpha_e$. The product polynomials
\[
 \psi_\alpha(x)=\prod_{e\ {\rm sign}}x_e^{\alpha_e}
 \prod_{e\ {\rm Gaussian}}\frac{\mathrm{He}_{\alpha_e}(x_e)}{\sqrt{\alpha_e!}}
\]
form an orthonormal basis for polynomials under $Q$. Here $\mathrm{He}_j$ is the probabilists' Hermite polynomial, defined by $e^{tx-t^2/2}=\sum_{j\ge0}\mathrm{He}_j(x)t^j/j!$. In particular $\psi_0=1$. For any law $P$ as above,
\[
 \mu_\alpha=\E_P\psi_\alpha,\qquad
 A_D(P,Q)^2=\sum_{1\le|\alpha|\le D}\mu_\alpha^2 .
\]
Indeed the coefficient vector of a centered unit-norm polynomial has Euclidean norm one. Its inner product with the vector of means is maximized by aligning the two vectors. When $dP/dQ\in L^2(Q)$ and $A_D>0$, a maximizer is the degree-$D$ projection of $dP/dQ-1$. The uncentered projection has norm $\sqrt{1+A_D^2}$. On the Boolean cube this is Hopkins's characterization~\cite[Theorem~2.3.1]{Hop18}, since coordinate degree and multilinear degree coincide. The moment formulation also covers singular alternatives.

\paragraph{Example (planted clique).}
For the independent-membership law $P$, a character $\chi_F(X)=\prod_{e\in F}X_e$ has planted mean $\rho^{v(F)}$, where $v(F)$ counts its incident vertices~\cite[proof of Lemma~2.4.1]{Hop18}. If even one edge lies outside the clique its independent fair sign makes the conditional mean vanish. Consequently
\[
 A_D^2=\sum_{1\le |F|\le D}\rho^{2v(F)}.
\]
The degree counts edges, while the weight depends on vertices. This distinction determines the scale $D_*$. For instance, at degree one the signed edge count is optimal for mean separation and gives
\[
 A_1=\sqrt{\binom n2}\,\rho^2\sim n^{-2\ep}/\sqrt{2}.
\]
Thus every linear statistic has a vanishing standardized mean shift, even though the exact value of a suitably weighted linear statistic determines the graph.

\needspace{6\baselineskip}
\subsection{Thresholds and other decision rules}\label{sec:criteria-ptf}
For general $P,Q$, absorb the cutoff of a PTF into the constant term of $f$. The best advantage and corresponding degree are
\[
 B_D=\sup_{\deg f\le D}|\Pr_P[f\ge0]-\Pr_Q[f\ge0]|,\qquad
 d_{\rm PTF}=\min\{D:B_D\ge1/3\}.
\]
The distinction between $A_D$ and $B_D$ matters even for a single cutoff~\cite[Section~4.3]{Wein}. Rare, very large values can dominate the variance of $f$ while barely affecting the probability that $f$ is positive. Thus a bound on the standardized mean shift alone need not bound the advantage of a threshold.

For an arbitrary binary rule $\phi$ on a graph polynomial $f$, the optimal advantage from Section~\ref{sec:results} can equivalently be written as
\[
 \Adv(f)=\TV(\Law_P(f),\Law_Q(f))
 =\sup_{\phi:\R\to\{0,1\}} |\E_P\phi(f)-\E_Q\phi(f)|.
\]
The rule may depend on $n$ and is unrestricted on the finite range of $f$. A graph polynomial is \emph{invariant} if every relabeling of the vertices preserves its value. We write
\[
 U_D=\sup_{\deg f\le D,\ f\ \mathrm{invariant}}\Adv(f),\qquad
 d_{\rm inv}=\min\{D:U_D\ge1/3\}.
\]
The fixed cutoffs in these definitions simplify the statements. Our vanishing and strong-detection bounds give the same asymptotic comparisons for any fixed positive mean cutoff and any fixed advantage in $(0,1)$.

\paragraph{When a large mean shift yields a threshold.}

For $1\le|\alpha|,|\beta|\le d$ let $G_{\alpha\beta}=\E_P[\psi_\alpha\psi_\beta]$ and write $\mu$ for the vector over the same indices. These entries are explicit linear combinations of coefficients through $2d$. On the cube, $G_{F,H}=\mu_{F\triangle H}$ with $\mu_\varnothing=1$.
\shortbreak
\begin{proposition}\label{prop:upper}
Suppose $A_d\to\infty$ and
\begin{equation}\label{eq:upper}
 \mu^\top G\mu=(1+o(1))\|\mu\|_2^4 .
\end{equation}
Then a degree-$d$ threshold has both errors $o(1)$.
\end{proposition}
\begin{proof}
For $L=\sum_\alpha\mu_\alpha\psi_\alpha$, the null mean and variance are $0,A_d^2$, and the planted mean and variance are $A_d^2,\mu^\top G\mu-A_d^4$. Threshold at $A_d^2/2$ and apply Chebyshev.
\end{proof}
More generally, any polynomial with mean gap dominating both standard deviations works. The variance under the alternative matters here. For example, contaminating a Gaussian null with a point of size $n^3$ with probability $1/n$ makes $A_1$ diverge while the total variation distance is at most $1/n$.

Whenever we establish $A_D,B_D=o(1)$ and \eqref{eq:upper} holds with $A_d\to\infty$ at $d\le C D$, both degrees lie in $(D,CD]$ for large $n$. This is the sense in which the degree predictions agree up to constants.

\needspace{6\baselineskip}
\subsection{Related work}

\paragraph{Low-degree predictions.}
Brennan et al.~\cite{BBHLS} relate low-degree tests to statistical query algorithms under structural assumptions on the testing problem. Schramm and Wein~\cite{SW} developed a low-degree method for estimation, including recovery of planted clique membership. For rank-one matrix estimation, Montanari and Wein~\cite{MW} characterize the performance of constant-degree polynomials via approximate message passing. In a different observation model, Mardia, Verchand and Wein~\cite{MVW} study low-degree testing when the clique is larger than $\sqrt n$ and the statistician sees only a nonadaptively chosen subset of the edges.

The general low-degree conjecture has counterexamples. Holmgren and Wein~\cite{HW} identified a limitation of the original noise model. Buhai et al.~\cite{BHJK} and Mao~\cite{Mao} constructed counterexamples to the quasipolynomial-time and polynomial-time conjectures, respectively. These examples leave the planted clique hypothesis open.

\paragraph{Signed subgraph counts.}
Summing $\chi_F$ over all copies of a fixed graph gives its signed count. A signed triangle count detects high-dimensional geometry in random graphs~\cite{BDER}, and Fourier coefficients of more general patterns govern low-degree detection in geometric models~\cite{BBgeo}. For deterministic subgraphs planted in a dense random graph, Yu, Zadik and Zhang~\cite{YZZ} show that signed stars suffice whenever a constant-degree polynomial strongly separates the laws. Here strong separation means that the mean gap dominates both standard deviations.

Bangachev and Bresler~\cite[Theorem~3.7]{BB25} prove a related result for two-community stochastic block models against $G(n,1/2)$ when both expected community sizes diverge. For fixed even $D\ge4$, if a polynomial of degree at most $D$ strongly separates the laws, then so does a signed star count with at most $D$ edges or the signed $4$-cycle count. Our independent-membership clique model is a special case. Section~\ref{sec:arrays} groups patterns by their incident vertices to control the acceptance probabilities of arbitrary thresholds of growing degree.

\paragraph{Threshold functions.}
Diakonikolas et al.~\cite{DKLP} prove PTF lower bounds for non-Gaussian component analysis and ask whether such bounds hold for planted clique. Yu~\cite{Yu} rules out strong detection by symmetric PTFs for noisy random lifts under assumptions on the base graphs. Our planted clique bound controls even constant advantage and allows nonsymmetric PTFs. The proof uses the uniform average-sensitivity bound of OpenAI~\cite{GL}. The weighted spaces in that work also motivate the projection in Appendix~\ref{sec:relative}.

\paragraph{Exact observations and reconstruction.}
Hsieh et al.~\cite{HKKLMT} study what low-degree indistinguishability implies under symmetry and noise assumptions, including for fixed families of graph statistics with a Gaussian null. Chen and Li~\cite{CL} study noisy planted subgraphs with a sparse Erd\H{o}s--R\'enyi null. In our setting the observer sees exact integer counts in a Bernoulli graph and the family of counts grows with $n$. We adapt the Fourier decoupling method of Sah, Sawhney and Zhu~\cite{SSZ} for joint local limits of fixed subgraph families. For reconstruction, the related vertex-deck problem asks how many vertices the observed induced subgraphs must have to determine a random graph~\cite{DPZ}. Our degree parameter counts edges. Corollary~\ref{cor:deck} gives a consequence for vertex decks.

\paragraph{Organization.}
Section~\ref{sec:ideas} outlines the proofs. Section~\ref{sec:product} gives the threshold comparison and its applications. Section~\ref{sec:separation} shows how the comparison can fail for both product and dependent null laws. Sections~\ref{sec:general} and~\ref{sec:limits} treat exact observations and can be read independently of the threshold proofs.

\needspace{6\baselineskip}
\section{Proof ideas}\label{sec:ideas}
We outline three arguments for the testing problem with $\rho=n^{-1/2-\ep}$. The first rules out constant advantage for thresholds below $(1-\delta)r_*D_*$ (Theorem~\ref{th:intro-threshold}). The second explains why exact invariant observations need degree of order $\ell_n$ for detection and $(2+o(1))\ell_n$ for reconstruction (Theorems~\ref{th:intro-exact} and~\ref{th:intro-reconstruct}). The third bounds the advantage of finite-range observations and low bits by $(1+o(1))E_n$ under the hypotheses of Theorems~\ref{th:intro-full} and~\ref{th:intro-residues}.

\needspace{6\baselineskip}
\subsection{Why a threshold is stable under planting}
Consider a PTF $\1_{\{f\ge0\}}$. Draw a random set $A$ by retaining each vertex independently with probability $p>\rho$. Retain each vertex of $A$ independently with probability $\rho/p$ to get the clique $S$. We can use the same independent fair signs $x$ on all edges outside $\binom A2$ for the null and planted graphs. For fixed $A,x$, the only variables still to be sampled are the signs $u$ on $\binom A2$. Define
\[
 r(u)=f(z),\qquad
 z_e=\begin{cases}u_e,&e\subseteq A,\\x_e,&e\not\subseteq A.\end{cases}
\]
Write $r=m+g$, where $m$ is the mean over independent fair interior signs. If $|g|<|m|$ at both interior draws, both decisions are determined by the sign of $m$. This gives two tasks.
\begin{enumerate}[leftmargin=1.65em,itemsep=3pt,topsep=4pt]
\item Under the null we control the average of $\Var(r)/\E r^2$ over the restriction. The denominator belongs to the same restriction as the numerator. This matters when $r$ is extremely small on a typical restriction.
\item Under the conditional alternative we bound $\E g^2$ in units of its null value. Expanding $g^2$ in the orthonormal basis reduces the estimate to information about low-degree coefficients of the alternative.
\end{enumerate}
Theorem~\ref{th:transfer} combines these estimates. For disjoint blocks we generate two samples for each of many groups of blocks. One selector bit per group chooses the sample. A random bit flip resamples a random group. A bound on the relative change of the polynomial across cube edges (Lemma~\ref{lem:jump}) then controls the variance ratio.

\paragraph{Why graph edges need a different argument.}
In an induced graph the events that two incident edges survive are dependent. A direct fourth-moment estimate costs a factor exponential in the edge degree, already too large when $D$ is of order $\log^2 n$. Instead, given $r$, sample $U$ from the interior null and independently sample $V$ with density $r^2/\E r^2$ relative to that null. Symmetry gives the identity
\[
 \E\frac{(r(U)-r(V))^2}{r(U)^2+r(V)^2}
 =\frac{\Var(r)}{\E r^2}.
\]
If $r\equiv0$, draw $V$ independently from the same null law as $U$. Interpret $0/0$ as zero on both sides. The changed sampling law gives rare large values their correct weight. To use selectors again, we must show that changing the law on a hidden group leaves the surrounding observations nearly uniform. We partition vertices into classes, bound marginal densities on shared classes by a moment estimate just above exponent two, and average over intersections of two candidate groups. Appendices~\ref{sec:relative}--\ref{sec:assemble} carry this out.

\paragraph{Counting patterns.}
On $t$ vertices there are $\binom{\binom t2}{j}$ ways to choose $j$ edges. Each pattern using all $t$ vertices contributes $\rho^{2t}$ to squared mean separation for each choice of the vertices. Optimizing the resulting count subject to $j\le D$ gives the scale $D_*$ and its leading constant in Section~\ref{sec:pcsharp}. For the upper bound we average over patterns whose edges are well distributed around every vertex subset. Two terms can have nonzero conditional covariance only if they agree on their edges outside the clique. The probability of agreement supplies the same entropy constant. A separate construction uses auxiliary edges to implement large coefficients by randomly rounding many distinct indicator monomials to $0$ or $\pm1$.

\needspace{6\baselineskip}
\subsection{What an exact value can encode}
A permutation-invariant polynomial has one multilinear coefficient per isomorphism type of edge set. Products of connected counts recover disconnected counts by subtracting terms in which copies overlap. Choose a base larger than the maximum count and use each connected count as a separate digit of a single integer. A linear form can similarly encode the individual edge indicators when symmetry is dropped. A decoder with $s$ changes of value is a constant plus a signed sum of $s$ threshold tests, giving the bound $sB_D$ of Theorem~\ref{th:intro-oscillation}. This turns an optimization over invariant polynomials into a question about the law of one vector.

\paragraph{Recovering the graph.}
Use rooted subgraph counts as columns of a matrix $Z$ indexed by vertices, and assign each vertex a tag from its neighbors' degrees. The count vector determines the Gram matrix $Z^\top Z$ as well as $Z^\top A Z$ and $Z^\top\operatorname{diag}(z)Z$, where $A$ is the adjacency matrix and $z$ is the vector of tags. A trace estimate proves that $Z$ has full row rank with high probability. The tags are distinct with high probability, so diagonalizing the tag operator identifies the vertex coordinates up to scaling and permutation. The zero pattern of the adjacency operator then recovers the graph. Forming the two products of rooted counts explains the factor two in the degree.

\paragraph{Comparing exact counts.}
An arbitrary decision rule may alternate between neighboring lattice points. To compare the two laws, we first approximate the expectation of any such rule under both laws by the expectation of one smooth function of normalized signed counts. Fourier inversion and repeated differencing control the high frequencies. Coupling the graph before and after planting leaves a small random error and a deterministic shift. The derivative bound alone would lose too much for small $\ep$. Discrete integration by parts bounds the expected derivative in the direction of the shift.

\needspace{6\baselineskip}
\subsection{Controlling a small output range}
We expand a test of $F$ in phases $\exp(\ii sF)$, with $\ii^2=-1$ and $s\in\R$ for the full output and $s=2\pi a/2^b$, $a\in\Z$, for residues modulo $2^b$. Under the respective hypotheses of Theorems~\ref{full} and~\ref{mod}, projection onto characters supported on few vertices captures the planted expectation. The leading nonconstant term of the projected likelihood ratio is proportional to the centered edge count $Z=2|E(G)|-\binom n2$. Higher terms contribute $o(n^{-2\ep})$ to the acceptance gap.

For the full output, multiplying a phase by a conjugate phase with the same free coordinates cancels the top degree in the exponent. This permits induction while forcing clique edges one at a time. We interpolate over small sets of planted vertices. If the magnitude $z$ of the terminal projection is small, we bound the error directly. Otherwise all interpolated denominators have magnitude at least $z/2$, so we telescope the ratios.

For residues, repeated binary differences give a constant phase. Conditioning on shifts preserves uniformity of the private vertices after averaging over the graph. Bounding overlaps yields the logarithmic range in Theorem~\ref{mod}.

\needspace{6\baselineskip}
\section{Threshold lower bounds under a product null}\label{sec:product}
To prove Theorems~\ref{th:intro-threshold} and~\ref{th:intro-unit}, we compare a null sample and a planted sample that agree outside a random set of coordinates.

\paragraph{Coordinates and labels.}
Let $\mathcal I$ be a finite index set and $Q=\bigotimes_{e\in\mathcal I}Q_e$ a product law on $\mathcal X=\prod_{e\in\mathcal I}\mathcal X_e$. Each $Q_e$ is uniform on $\{-1,1\}$ or standard Gaussian on $\R$, with $\mathcal X_e$ the corresponding space. The index set and laws may depend on $n$. We assume all moments used below are finite and use the notation $\psi_\alpha,A_D,B_D$ of Sections~\ref{sec:criteria} and~\ref{sec:criteria-ptf}.

Assign each coordinate $e$ a nonempty set $s(e)\subseteq[n]$ of \emph{labels}. For $A\subseteq[n]$, define
\[
 R(A)=\{e\in\mathcal I:s(e)\subseteq A\},\qquad
 R(A)^c=\mathcal I\setminus R(A).
\]
We call these sets the interior and exterior of $A$. Write $Q_A$ and $Q_A^{\rm out}$ for the corresponding marginal laws of $Q$. In a block model $s(e)=\{i\}$ for each coordinate in block $i$. In a graph $s(\{i,j\})=\{i,j\}$, so $R(A)=\binom A2$. The exterior then includes edges with just one endpoint in $A$.

\needspace{10\baselineskip}
\begin{definition}[Planted model and independence hypothesis]\label{def:plant}
Fix $0<p\le1$. A law $P$ on $\mathcal X$ satisfies the \emph{independence hypothesis} at rate $p$ for these labels if there exists a family $(P_A)_{A\subseteq[n]}$, with each $P_A$ a probability law on $\prod_{e\in R(A)}\mathcal X_e$, such that the following procedure produces $Y\sim P$.
\begin{enumerate}[label=(\roman*),leftmargin=1.7em,itemsep=2pt,topsep=3pt]
\item Include each label in $A$ independently with probability $p$.
\item Conditional on $A$, draw $V\sim P_A$ and $W\sim Q_A^{\rm out}$ independently.
\item Set $Y_e=V_e$ for $e\in R(A)$ and $Y_e=W_e$ for $e\in R(A)^c$.
\end{enumerate}
Only $Y$ is observed. Equivalently, $P=\E_A[P_A\otimes Q_A^{\rm out}]$, with the coordinates placed in their original positions. The coordinates of $V$ may be dependent, and $P_A$ may depend on all of $A$.
\end{definition}

\needspace{5\baselineskip}
\paragraph{Example (planted clique).}
Fix $\rho\le p\le1$. Given $A$, include each vertex of $A$ in $S$ independently with probability $\rho/p$. To draw $V$, set the signs on $\binom S2$ to $+1$ and draw the other signs on $\binom A2$ independently and uniformly. Each vertex then belongs to $S$ independently with probability $p(\rho/p)=\rho$. This gives precisely the law $P$ from Section~\ref{sec:intro}. The set $A$ can be much larger than the planted set $S$.

\needspace{11\baselineskip}
\paragraph{Results for planted clique.}
We recall the two degree bounds proved in Sections~\ref{sec:pcsharp} and~\ref{sec:unit}.
\begin{restate}{Theorem}{th:intro-threshold}
Fix $0<\ep<1/2$ and $0<\delta<1$. Under independent planting with $\rho=n^{-1/2-\ep}$ or uniform planting of $K\asymp n\rho$ vertices,
\[
 \begin{aligned}
 D\le (1-\delta)D_* &\ \Longrightarrow\ A_D=o(1),\\
 D\le (1-\delta)r_*D_* &\ \Longrightarrow\ B_D\le n^{-\Omega(1)},\\
 D\ge (1+\delta)D_* &\ \Longrightarrow\ A_D\to\infty,\quad B_D=1-o(1).
 \end{aligned}
\]
Here $D_*=c_{\rm pc}(\ep\log n)^2$ and $r_*^{-1}<3.61$. A single invariant polynomial suffices in the last line. The first two bounds extend to $K=O(n\rho)$.
\end{restate}

\begin{restate}{Theorem}{th:intro-unit}
For independent planting or a uniform clique of size $\lfloor n\rho\rfloor$, a threshold on an indicator polynomial of degree at most $D_*+c_{\rm pc}\ep\log n\log\log n+O_\ep(\log n)$ with coefficients in $\{-1,0,1\}$ has both errors $o(1)$.
\end{restate}

\paragraph{General results.}
We use three comparisons.
\begin{itemize}[leftmargin=1.4em,itemsep=3pt,topsep=3pt]
\item \emph{Transfer.} Theorem~\ref{th:transfer} bounds $B_D$ using a relative variance under $Q_A$ and a second moment under $P_A$. Under the thinning, moment decay and strong separation hypotheses of Theorem~\ref{th:match}, $d_{\rm PTF}=\Theta(d_{\rm LD})$.
\item \emph{Blocks and rows.} In the block model, Theorem~\ref{th:blocks} gives $B_D\le n^{-\Omega(1)}$ under~\eqref{eq:weighted} for $D\le a\log n/(200\log 3)$ and $p=n^{-a}$ with $a>0$ fixed. For independent mixtures, Theorem~\ref{th:rows} uses the moments of one row. In the Boolean and Gaussian examples of Corollary~\ref{cor:sharp}, $d_{\rm LD}\sim d_{\rm PTF}\sim (2\ep/\gamma)\ell_n$ for $L=\lceil(\log n)^{1+\gamma}\rceil$, $\gamma>0$ fixed.
\item \emph{Arrays.} Proposition~\ref{prop:main} and Theorems~\ref{th:array} and~\ref{th:env} bound $B_D$ for induced subarrays. In the correlated models of Theorem~\ref{th:plants} and Corollary~\ref{cor:noisy}, both degrees have order $(\ep\log n)^{k/(k-1)}$ for fixed edge size $k$ and signal strength.
\end{itemize}

\needspace{9\baselineskip}
\subsection{A general transfer principle}\label{sec:transfer}
Fix any representation $(P_A)$ from Definition~\ref{def:plant}. Given $A$, draw $U\sim Q_A$ independently of $(V,W)$. Use $U$ on $R(A)$ and $W$ elsewhere to form $X$. Then $X\sim Q$ even conditional on $A$, and $X$ and $Y$ agree on the exterior. The bound holds for each representation separately.

\needspace{10\baselineskip}
\begin{definition}[Restricted polynomial]\label{def:restriction}
Let $f\colon\mathcal X\to\R$ be a polynomial. For a fixed $A$, an exterior assignment $x\in\prod_{e\in R(A)^c}\mathcal X_e$ and an interior assignment $u\in\prod_{e\in R(A)}\mathcal X_e$, write
\[
 (u\oplus_A x)_e=
 \begin{cases}
 u_e,& e\in R(A),\\
 x_e,& e\in R(A)^c .
 \end{cases}
 \qquad
 r_{A,x}(u)=f(u\oplus_A x).
\]
The restriction has degree at most $\deg f$ in the interior variables. For a full vector $X$, write $r_{A,X}$ for $r_{A,X_{R(A)^c}}$. Our coupling gives
\[
 f(X)=r_{A,W}(U),\qquad f(Y)=r_{A,W}(V).
\]
\end{definition}
\needspace{6\baselineskip}
\paragraph{Example (a linear polynomial).}
For $f(z)=\sum_{i<j}a_{ij}z_{ij}$ on graph signs, Definition~\ref{def:restriction} gives
\[
 r_{A,x}(u)=\sum_{\{i,j\}\subseteq A}a_{ij}u_{ij}
     +\sum_{\{i,j\}\nsubseteq A}a_{ij}x_{ij},
\]
where $1\le i<j\le n$ in both sums. Only the first sum depends on $u$.

\paragraph{Two quantities controlling the test.}
For fixed $A,x$ abbreviate $r=r_{A,x}$. Write $m=\E_{U\sim Q_A}r(U)$ and $g=r-m$. All unsubscripted moments of $r$ in this argument are over the fresh null interior $U$, with $A,x$ held fixed. Define
\[
 \Delta_D(p)=\sup_{\deg f\le D}
 \E_{A,W}\!\left[
  \frac{\Var_{U\sim Q_A}(r_{A,W}(U))}
       {\E_{U\sim Q_A}[r_{A,W}(U)^2]}
 \right].
\]
The ratio is zero when its denominator vanishes. It measures the fraction of the squared norm of the restriction left after subtracting its mean. We take the ratio \emph{before} averaging over $A$ and the exterior. The second quantity depends on $A$ and the chosen interior law $P_A$. It is
\[
 \Lambda_D(A)=
 \sup_{\substack{\deg h\le D,\ \E_{Q_A}h=0\\\E_{Q_A}h^2=1}}
             \E_{V\sim P_A}h(V)^2.
\]
Here $h$ ranges over interior polynomials, and an empty supremum is zero. Equivalently, $\Lambda_D(A)$ is the largest eigenvalue of the matrix $(\E_{P_A}\psi_\alpha\psi_\beta)_{\alpha,\beta}$ on the nonconstant interior basis elements of degree at most $D$, when this index set is nonempty.

\needspace{9\baselineskip}
\begin{mainthm}[Transfer]\label{th:transfer}
Suppose $P$ satisfies Definition~\ref{def:plant}. For any $K\ge1$ and integer $D\ge0$,
\[
 B_D\le 2(1+K)\Delta_D(p)+\Pr_A[\Lambda_D(A)>K].
\]
For each polynomial $f$ of degree at most $D$, the same bound holds for the probability that $\1_{\{f(X)\ge0\}}$ and $\1_{\{f(Y)\ge0\}}$ disagree under the coupling above.
\end{mainthm}
\begin{proof}
Fix $A$ and $W=x$, and write $r=m+g$ as above. Set $\sigma^2=\Var_{Q_A}(r)$ and $M=\E_{Q_A}r^2=m^2+\sigma^2$. If $M=0$, continuity and full support of the interior null imply $r=0$ everywhere on the interior space, so the decisions agree.

Suppose $M>0$ and $\Lambda_D(A)\le K$. For $\sigma>0$, take $h=g/\sigma$ in the definition of $\Lambda_D(A)$ to obtain
\[
 \E_{Q_A}g^2=\sigma^2,\qquad \E_{P_A}g^2\le K\sigma^2 .
\]
For $\sigma=0$ the second inequality again follows from full support. If $m^2\ge M/2$, a disagreement requires $|g(U)|\ge |m|$ or $|g(V)|\ge |m|$. The union bound and Markov's inequality bound its conditional probability by
\[
 \frac{(1+K)\sigma^2}{m^2}\le 2(1+K)\frac{\sigma^2}{M}.
\]
If $m^2<M/2$, the right-hand side is at least one. Bound the probability by one on $\{\Lambda_D(A)>K\}$ and average over $A,W$. This proves the disagreement bound. The difference of acceptance probabilities is at most the disagreement probability. Taking the supremum over $f$ proves the theorem, since we may subtract any cutoff from $f$.
\end{proof}

\needspace{9\baselineskip}
\subsubsection{Thinning and an unconditional Fourier formula}
The conditional laws $P_A$ in Definition~\ref{def:plant} need not come from a single joint signal. In the following special case they do, and we can compute the relevant moments directly from $P$.

\begin{definition}[Thinning]\label{def:thinning}
Let $Z$ be a random vector in $\mathcal X$. Independently draw $A$ by retaining each label at rate $0<p\le1$, and draw $X\sim Q$ independently of $(A,Z)$. Define $\mathcal N_p(Z)$ to be the law of $Y$ given by
\[
 Y_e=\begin{cases}
 Z_e,&s(e)\subseteq A,\\
 X_e,&s(e)\nsubseteq A .
 \end{cases}
\]
We also write $\mathcal N_p(\Law(Z))$ for this law. Here $P_A$ is the marginal law of $Z$ on $R(A)$.
\end{definition}

For a multi-index $\alpha$ let $S(\alpha)=\bigcup_{e:\alpha_e>0}s(e)$ and $v(\alpha)=|S(\alpha)|$. For any law $M$ on $\mathcal X$ write $\mu_\alpha(M)=\E_M\psi_\alpha$. Set $\mu_\alpha=\mu_\alpha(P)$ and extend $P_A$ by the null exterior when computing $\mu_\alpha(P_A)$. If $P=\mathcal N_p(Z)$, centering in each refreshed coordinate gives
\[
 \mu_\alpha(P_A)=\1_{\{S(\alpha)\subseteq A\}}\E\psi_\alpha(Z),
 \qquad
 \mu_\alpha=p^{v(\alpha)}\E\psi_\alpha(Z).
\]
Squaring the first identity and averaging over $A$ yields
\begin{equation}\label{eq:thinning}
 \E_A\sum_{1\le|\alpha|\le d}\mu_\alpha(P_A)^2
 =\sum_{1\le|\alpha|\le d}p^{-v(\alpha)}\mu_\alpha^2 .
\end{equation}
The factor $p^{-v(\alpha)}$ appears because $\Pr[S(\alpha)\subseteq A]=p^{v(\alpha)}$ and the square of the indicator equals the indicator itself.

\needspace{6\baselineskip}
\subsection{A sufficient condition for matching degrees}\label{sec:agreement}
We give a sufficient condition for the least degree of a successful PTF to be within a constant factor of the degree predicted by mean separation. Recall that $d_{\rm LD}$ is the first degree at which $A_D\ge1$ and $d_{\rm PTF}$ is the first at which $B_D\ge1/3$. A polynomial \emph{strongly separates} the laws if the absolute difference of its means is positive and both standard deviations are little-$o$ of this difference.

\shortbreak
\begin{mainthm}[Matching degrees]\label{th:match}
Let $d_0=d_{\rm LD}\to\infty$. Suppose the coordinates and labels in Definition~\ref{def:plant} have one of the following forms.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt,topsep=2pt]
\item \textbf{Blocks.} The labels index $n$ blocks of product signs or Gaussians, and $d_0=O(\log n)$.
\item \textbf{Arrays.} There is at most one independent null sign per $k$-subset of $[n]$, each observation carrying its $k$ incident labels. Here $k\ge2$ is fixed and $d_0=O((\log n)^{k/(k-1)})$.
\end{itemize}
Assume there are fixed constants $a_0,b,\lambda>0$ and $C\ge1$ such that
\begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=4pt]
\item $P=\mathcal N_{n^{-a_0}}(Z)$ for a random vector $Z$ as in Definition~\ref{def:thinning}.
\item For all sufficiently large $n$ and every integer $t\ge1$,
\[
 \sum_{\substack{1\le|\alpha|\le\lambda d_0\\v(\alpha)=t}}\mu_\alpha^2
 \le n^{-2bt}.
\]
\item For some $d\le C d_0$, either $A_d\to\infty$ and \eqref{eq:upper} holds, or there is a polynomial of degree at most $d$ that strongly separates $P$ and $Q$.
\end{enumerate}
Then for a constant $c>0$,
\[
  B_{\lfloor c d_0\rfloor}=o(1),\qquad B_{\lceil C d_0\rceil}=1-o(1).
  \qquad\text{In particular}\quad d_{\rm PTF}=\Theta(d_{\rm LD}).
\]
\end{mainthm}
\begin{proof}
Choose $0<a<\min(a_0,b,1)$ and set $p=n^{-a}$. Two independent rounds of thinning at rates $p$ and $q$ have the same law as thinning once at rate $pq$. Indeed, each label survives both rounds independently with probability $pq$. A coordinate survives exactly when all its labels do. Conditional on the two sets of labels, every other coordinate is an independent null draw. Thus (i) gives a representation at rate $p$ by first thinning $Z$ at rate $n^{-(a_0-a)}$.

Take $D=\lfloor c d_0\rfloor$ with $2c<\lambda$. In the block case, (ii) gives
\[
 \sum_{1\le|\alpha|\le2D}p^{-v(\alpha)}\mu_\alpha^2
 \le \sum_{t\ge1}n^{-(2b-a)t}=o(1).
\]
Since $d_0=O(\log n)$, we may decrease $c$ to meet the degree hypothesis of Theorem~\ref{th:blocks}. This gives $B_D=o(1)$.

In the array case, (ii) bounds the mass on each set size $t$ through degree $2D$ by $n^{-2bt}$. Since $(2D)^{1-1/k}=O(c^{1-1/k}\log n)$, we may choose $c$ small enough that the two degree inequalities in Theorem~\ref{th:array} hold with margins of order $\log n$. This gives the same conclusion.

For the upper bound, apply Proposition~\ref{prop:upper} in the first case of (iii). In the second case use the midpoint of the two means as the cutoff, reversing the sign of the polynomial if necessary. Chebyshev's inequality gives both errors $o(1)$.
\end{proof}
The conditions in Theorem~\ref{th:match} address three distinct issues. They describe how the signal is generated, how fast its Fourier mass decays with support size and how the proposed test behaves under the alternative. Sections~\ref{sec:rows} and \ref{sec:examples} give more specialized estimates.

\needspace{6\baselineskip}
\subsection{Product blocks and weighted Fourier mass}\label{sec:blocks}
Let $X\sim Q$ have independent coordinates, each a fair sign or a standard Gaussian. Partition the coordinates into $n$ blocks and write $X^{(i)}$ for block $i$. Assign label $i$ to every coordinate in this block. Then $v(\alpha)$ is the number of blocks in which $\psi_\alpha$ is nonconstant.

To draw $Y\sim P=\mathcal N_p(Z)$, sample $X$, a latent vector $Z$ and a set $A$ independently, including each $i\in[n]$ in $A$ independently with probability $p$. Set
\[
 Y^{(i)}=\begin{cases}
 Z^{(i)} & \text{if }i\in A,\\
 X^{(i)} & \text{if }i\notin A.
 \end{cases}
\]
The blocks of $Z$ may have arbitrary dependence. In particular $P_A$ is their joint marginal on the blocks in $A$.

\shortbreak
\begin{mainthm}[Block criterion]\label{th:blocks}
Let $p=n^{-a}$ for fixed $a>0$. Suppose $D\le a\log n/(200\log 3)$, which includes all $D=o(\log n)$, and assume
\begin{equation}\label{eq:weighted}
 \sum_{1\le|\alpha|\le2D}p^{-v(\alpha)}\mu_\alpha^2\le n^{o(1)}.
\end{equation}
Then $A_D\le n^{-a/2+o(1)}$ and $B_D\le n^{-\Omega_a(1)}$. In particular the degrees agree up to constants if Proposition~\ref{prop:upper} applies at $d=O(D)$.
\end{mainthm}

\begin{proof}
Since $v(\alpha)\ge1$ for each nonconstant basis element, \eqref{eq:weighted} gives $A_D^2\le p\,n^{o(1)}$. For any null-centered, unit-norm interior polynomial $g$ of degree at most $D$, expand $g^2$ in the product basis. Cauchy--Schwarz gives
\[
 \E_{P_A}g^2\le 1+A_{2D}(P_A,Q_A)\|g\|_4^2
 \le 1+3^D A_{2D}(P_A,Q_A).
\]
Here $Q_A$ is the interior null. The fourth-moment inequality $\|g\|_4^2\le3^D\|g\|_2^2$ follows on signs by induction on the number of bits, writing $g=g_0+xg_1$. Conditional fourth moments are $g_0^4+6g_0^2g_1^2+g_1^4\le(g_0^2+3g_1^2)^2$. Apply the triangle inequality and induct with degrees $D,D-1$. Approximate each Gaussian by a normalized sum of independent signs and take limits of moments to obtain the mixed case.

Taking the supremum over $g$ and using the thinning identity \eqref{eq:thinning}, we obtain
\[
 \E_A\Lambda_D(A)^2
 \le 2+2\cdot 9^D\E_A A_{2D}(P_A,Q_A)^2
 \le 2+9^D n^{o(1)}\le n^{a/100+o(1)}.
\]
We will show that
\begin{equation}\label{eq:blocks}
 \Delta_D(p)\lesssim 3^D\sqrt{D+1}\,p^{1/24}.
\end{equation}
Consequently $\Delta_D(p)\le n^{-a/24+a/200+o(1)}$. Take $K=n^{a/48}$ in Theorem~\ref{th:transfer}. Both $(1+K)\Delta_D(p)$ and $\E_A\Lambda_D(A)^2/K^2$ decay polynomially in $n$, proving the threshold bound by Markov's inequality.
\end{proof}

\subsubsection{Proof of the restriction estimate}
Fix a polynomial $f$ of degree at most $D$. Independently assign each block to group $j$ with probability $p$ for each $j\in[m]$, where $m=\lfloor1/(2p)\rfloor$, and leave it unassigned with the remaining probability $1-mp$. For each group draw two independent null assignments, indexed by $-1$ and $+1$. Draw a single null assignment for all unassigned blocks, independently of the other draws. If the selector vector is $z\in\{\pm1\}^m$, use assignment $z_j$ for group $j$. Each coordinate of the resulting input is affine in $z$, so composing with $f$ gives a polynomial $g(z)$ of degree at most $D$.

Let $z$ and $I$ be independent and uniform on $\{\pm1\}^m$ and $[m]$, respectively. Put $u=g(z)$ and $v=g(z^{\oplus I})$, where $z^{\oplus I}$ flips bit $I$. Set $J=(u-v)^2/(u^2+v^2)$, with $J=0$ at $(0,0)$. If $|v-u|<\eta|u|$ then $J\le\eta^2$, and always $J\le2$. Lemma~\ref{lem:jump} with $\eta=m^{-1/24}$ gives
\[
 \E J\le\eta^2+O((D+1)m^{-1/6}\eta^{-2})=O((D+1)p^{1/12}).
\]
For a selector polynomial with zeros, first add a positive constant tending to zero, avoiding its finitely many forbidden values. The bounded ratio has the stated limit, including at $(0,0)$.

The set $A$ of blocks in group $I$ has independent Bernoulli-$p$ membership. Conditional on $A$ and the common exterior $x$, the two evaluations have the law of $r(U),r(V)$ for $r=r_{A,x}$ and independent $U,V\sim Q_A$. Thus Cauchy--Schwarz, $J^2\le2J$ and the fourth-moment bound give
\[
 2\Var_{Q_A}(r)=\E[J(u^2+v^2)\mid A,x]
 \le 2\sqrt{2\E[J\mid A,x]}\,3^D\|r\|_{L^2(Q_A)}^2 .
\]
Divide by the squared norm when it is positive, using the zero convention otherwise. Average over $A,x$ and apply Jensen's inequality to obtain \eqref{eq:blocks}.

\subsubsection{Reading the assumption}
For a block model, condition \eqref{eq:weighted} is an inequality on the observed distribution. For instance, it holds whenever the total squared mass at each support size $t$ up to degree $2D$ is at most $n^{-(a+\eta)t}$ for some $\eta>0$. Thinning is a separate assumption on the \emph{law}, stronger than an identity of finitely many moments. Under the general conditional model of Theorem~\ref{th:transfer}, the same argument works with $\E_A A_{2D}(P_A,Q_A)^2\le n^{o(1)}$ for the threshold bound. In that case the full latent vector need not exist.

The factor two in the degree of \eqref{eq:weighted} comes from testing $g^2$. For independent sparse mixtures, the moment matrix has additional structure that allows an essentially exact comparison.

\needspace{6\baselineskip}
\subsection{Independent sparse mixtures}\label{sec:rows}
Here each block is a row. Let $Q_0$ be a product of fair signs and standard Gaussians and $R$ a law on the same space. Fix $0<\ep<1/2$ and put $\rho=n^{-1/2-\ep}$. Under the alternative, independently for each row, draw from $R$ with probability $\rho$ and from $Q_0$ otherwise. Thus
\[
 Q=Q_0^{\otimes n},\qquad P=\big((1-\rho)Q_0+\rho R\big)^{\otimes n}.
\]
Both the row dimension and the signal law $R$ may depend on $n$.

Let $\Psi_d(x)=(\psi_\alpha(x))_{1\le|\alpha|\le d}$ be the column vector of nonconstant orthonormal basis polynomials for one row under $Q_0$. Define
\[
 b_d=\E_R\Psi_d,\quad C_d=\E_R[\Psi_d\Psi_d^\top],\qquad
 W_d=\|b_d\|_2^2,\quad V_d=\|C_d\|_{\rm op}.
\]
In particular $C_d$ is the uncentered second-moment matrix. The expansion of $g^2$ in the proof of Theorem~\ref{th:blocks} gives $V_d\le1+3^d\sqrt{W_{2d}}$.

\shortbreak
\begin{mainthm}[One-row criterion]\label{th:rows}
For the independent mixture above, the following bounds hold.
\begin{itemize}[leftmargin=1.3em,itemsep=2pt,topsep=2pt]
\item If $d=o(\log n)$ and for fixed $\eta>0$,
\[
 n\rho^2 W_d\le n^{-\eta},\qquad \rho V_d\le n^{-\eta},
\]
then $A_d,B_d=o(1)$.
\item If $n\rho^2 W_d\to\infty$ and $1+\rho V_d=o(n\rho^2 W_d)$, then $A_d\to\infty$ and a degree-$d$ threshold has both errors $o(1)$.
\end{itemize}
\end{mainthm}

\begin{proof}
Independence of the rows gives
\[
 n\rho^2W_d\le A_d^2\le (1+\rho^2W_d)^n-1.
\]
For the lower bound keep only basis elements supported on one row. For the upper bound allow degree $d$ separately in each row. This proves both claims about $A_d$.

For the second assertion take $f(X)=\sum_{i=1}^n b_d^\top\Psi_d(X^{(i)})$. Its null mean is zero, its planted mean is $n\rho W_d$, and its variances under $Q$ and $P$ are $nW_d$ and at most $n(1+\rho V_d)W_d$, respectively. Thresholding at $n\rho W_d/2$ gives the claimed errors by Chebyshev's inequality.

For the threshold lower bound choose $0<a<\min(\eta/2,1/2)$, set $p=n^{-a}$, and take the latent rows independently from $(1-q)Q_0+qR$ with $q=\rho/p$. Thinning the rows at rate $p$ gives precisely $P$ since $pq=\rho$. Fix a retained set $A$ with $s=|A|\le2np$. The moment matrix of $(1,\Psi_d^\top)^\top$ on a retained row is
\[
 G=\begin{pmatrix}1&q b_d^\top\\ q b_d&(1-q)I+q C_d\end{pmatrix}
 \preceq \operatorname{diag}\big(1+q^2 W_d/\tau,\ (1+q V_d+\tau)I\big)
\]
for $\tau=(d+1)^{-1}$, by Young's inequality. Tensor this positive semidefinite inequality over the retained rows. A basis element of total degree at most $d$ is nonconstant in at most $d$ rows. Thus the compression of $G^{\otimes s}$ to the span of those basis elements has operator norm at most
\[
 (1+q^2W_d/\tau)^s (1+qV_d+\tau)^d\le \exp(1+o(1)).
\]
Indeed $sq^2W_d\le2n^{a-\eta}$ and $qV_d\le n^{a-\eta}$. In particular $\Lambda_d(A)\le4$ for large $n$. Since $\Pr[|A|>2np]\le\exp(-\Omega(np))$, Theorem~\ref{th:transfer} with $K=4$ and \eqref{eq:blocks} give $B_d=o(1)$.
\end{proof}

\subsubsection{Two sharp thresholds}
Fix $\gamma>0$, set $L=\lceil(\log n)^{1+\gamma}\rceil$, and put
\[
 d_*=\frac{2\ep}{\gamma}\frac{\log n}{\log\log n}.
\]
Consider the two choices of $(Q_0,R)$ below.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt,topsep=2pt]
 \item \textbf{Boolean rows.} $Q_0$ is uniform on $\{\pm1\}^L$, and $R$ is the point mass at $(1,\ldots,1)$.
 \item \textbf{Shifted Gaussian rows.} $Q_0=N(0,1)$ and $R=N(\sqrt L,1)$ on $\R$.
\end{itemize}

\shortbreak
\begin{corollary}\label{cor:sharp}
For both row models, $d_{\rm LD}\sim d_{\rm PTF}\sim d_*$. More precisely, for every fixed $\delta\in(0,1)$ we have $A_d,B_d=o(1)$ at $d\le(1-\delta)d_*$. At $d\ge(1+\delta)d_*$ a single threshold has both errors $o(1)$ and $A_d\to\infty$.
\end{corollary}
\begin{proof}
In the Boolean model $b_d$ has all entries one and $C_d=b_db_d^\top$, so $V_d=W_d=\sum_{j=1}^d\binom Lj$. In the Gaussian model the normalized probabilists' Hermite polynomial of degree $j$ has mean $L^{j/2}/\sqrt{j!}$ under $R$, by expanding $\E_R e^{tX-t^2/2}=e^{t\sqrt L}$. Hence $W_d=\sum_{j=1}^d L^j/j!$ and $V_d\le1+3^d\sqrt{W_{2d}}$.

For $d\sim c\log n/\log\log n$ with fixed $c>0$, Stirling's formula in either model gives
\[
 \log W_d=d\log(L/d)+O(d+\log d)=(c\gamma+o(1))\log n .
\]
The same estimate at $2d$ replaces $c$ by $2c$. At the rounded lower and upper degrees,
\[
 n\rho^2 W_d=n^{\pm2\ep\delta+o(1)},\qquad
 \rho V_d\le n^{-1/2+\ep\pm2\ep\delta+o(1)}
\]
with the same choice of sign in both expressions. Theorem~\ref{th:rows} applies since $\ep<1/2$. Use monotonicity for the remaining degrees.
\end{proof}

\subsubsection{A distinction about computation}
For the Gaussian example the maximum observation is already a good test. The largest null observation is $O(\sqrt{\log n})$ with high probability by a union bound, whereas a signal observation has mean $\sqrt L\gg\sqrt{\log n}$ and signals occur with high probability. The degree comparison concerns a \emph{single} polynomial threshold. It places no constraint on unrestricted polynomial-time detection.

\needspace{6\baselineskip}
\subsection{Fourier mass on vertex sets}\label{sec:arrays}
Fix an integer $k\ge2$ and a family $\mathcal H\subseteq\binom{[n]}k$ of edges. The observation is $X=(X_e)_{e\in\mathcal H}\in\{\pm1\}^{\mathcal H}$. Under $Q$ the signs are independent and fair. Label $e$ by its $k$ vertices. Thus retaining a vertex set $A$ leaves precisely the coordinates in $R(A)=\{e\in\mathcal H:e\subseteq A\}$. The restriction estimate below exploits this geometry.

For $F\subseteq\mathcal H$ let $V(F)=\bigcup_{e\in F}e$, $v(F)=|V(F)|$ and $\chi_F(X)=\prod_{e\in F}X_e$. For any law $P$ on the array put $\mu_F=\E_P\chi_F$ and define
\[
 W_{\le d,t}(P)=
 \sum_{\substack{F\subseteq\mathcal H,\ 1\le|F|\le d\\v(F)=t}}\mu_F^2.
\]
This is the squared Fourier mass through degree $d$ on edge sets meeting exactly $t$ vertices.

\paragraph{The two entropy constants.}
Define $h(q)=-q\log q-(1-q)\log(1-q)$ on $[0,1]$, with $0\log0=0$, and let
\[
 I(q)=\log 2-h\!\left(\tfrac12-\sqrt{q(1-q)}\right).
\]
Write
\[
 \alpha=1-\frac1k,\qquad \wk(d)=\frac{d^\alpha}{(k!)^{1/k}},\qquad
 \cHq=\max_{0<q\le1/2}\frac{h(q)}{q^\alpha},\qquad
 \cIq=\max_{0<q\le1/2}\frac{I(q)}{q^\alpha}.
\]
Both maxima are attained since the ratios tend to zero at the origin. The constant $\cIq$ enters the restriction bound. The constant $\cHq$ counts the possible supports on a given set of vertices. Indeed, let $M_t(d)=\sum_{j=0}^d\binom{\binom tk}j$ count the sets of at most $d$ edges on $t$ given vertices, including the empty set. Then
\begin{equation}\label{eq:count}
 \log M_t(d)\le \cHq t\wk(d).
\end{equation}
For $\ell=\binom tk>0$ the binomial entropy bound gives $\log M_t(d)\le\ell h(\min\{d/\ell,1/2\})\le \cHq d^\alpha\ell^{1/k}$. Now use $\ell\le t^k/k!$. If $\ell=0$ the claim is immediate.

\shortbreak
\begin{proposition}[Restriction on a random induced array]\label{prop:main}
Let $\Delta_D(p)$ be the restriction quantity of Section~\ref{sec:transfer} for the null array above. For $p=n^{-a}$ with fixed $0<\xi<a<1$,
\[
 \cIq\wk(D)\le(a-\xi)\log n
 \quad\Longrightarrow\quad
 \Delta_D(p)\le n^{-\Omega_{k,a,\xi}(1)}.
\]
\end{proposition}
The proof is in Appendices~\ref{sec:relative}--\ref{sec:assemble}. For graphs this proposition reaches degree proportional to $\log^2 n$. The block proof would stop at order $\log n$.

\shortbreak
\begin{mainthm}[Fourier criterion for arrays]\label{th:array}
Suppose $P=\mathcal N_p(Z)$ under vertex thinning with $p=n^{-a}$, $0<a<1$ fixed, and $\cIq\wk(D)\le(a-\xi)\log n$ for some fixed $\xi>0$. If
\begin{equation}\label{eq:array}
 \sum_{t=k}^{2kD}(18kD)^{t/2}
       \sqrt{M_t(2D)\,p^{-t}\, W_{\le2D,t}(P)}\ \le n^{o(1)},
\end{equation}
then $A_D,B_D=o(1)$. In particular, suppose $W_{\le 2D,t}(P)\le n^{-2bt}$ for every $k\le t\le2kD$ and some fixed $b>0$. It suffices that
\[
 \cIq\wk(D)<a\log n,\qquad
 \cHq\wk(2D)<(2b-a)\log n
\]
with both gaps at least $\xi\log n$ for some fixed $\xi>0$. This allows $D$ of order $(\log n)^{k/(k-1)}$ for $0<a<\min(1,2b)$.
\end{mainthm}

\begin{proof}
Fix $A$. For a polynomial $g=\sum_{|E|\le D}a_E\chi_E$ on $R(A)$ with $\|g\|_{L^2(Q_A)}=1$, the coefficient of $g^2$ at an edge set $H$ is
\[
 c_H=\sum_E a_Ea_{E\triangle H},
\]
where $a_E=0$ for $|E|>D$. Only $H$ with $|H|\le2D$ contribute. We claim that
\begin{equation}\label{eq:conv}
 \sum_{v(H)=t} c_H^2\le M_t(2D)(18kD)^t.
\end{equation}
To see this, let $z_U=\sum_{E:U\subseteq V(E)}a_E^2$. For fixed $H$ with endpoints $T$, split the sum by
$U=V(E\cap H)$ and $V=V(H\setminus E)$, so $U\cup V=T$. The contribution for a pair $(U,V)$ has absolute value at most $\sqrt{z_Uz_V}$ by Cauchy--Schwarz, since $E\mapsto E\triangle H$ is injective. There are at most $3^t$ pairs. Hence
\[
 \sum_{v(H)=t}c_H^2
 \le M_t(2D)\,3^t\!\!\sum_{|U\cup V|=t}z_Uz_V .
\]
For a fixed pair of monomials $E,E'$, the number of pairs $U\subseteq V(E)$, $V\subseteq V(E')$ with union size $t$ is at most $3^t\binom{2kD}{t}$. Thus, summing against $a_E^2a_{E'}^2$, the last display is at most
\[
 M_t(2D)\,9^t\binom{2kD}{t}
 \le M_t(2D)(18kD)^t .
\]
This proves \eqref{eq:conv}. The vertex grouping matters because a single set of $t$ vertices can contain many different edge sets. The proof spends one factor of $M_t(2D)$ in the squared estimate and avoids a second exponential factor from splitting each of those edge sets.
For any law $R$ on the interior, extend $R$ by independent null signs outside $R(A)$. Since $c_\varnothing=1$, Cauchy--Schwarz at each vertex count gives
\[
 \E_R g^2\le 1+\sum_{t=k}^{2kD}(18kD)^{t/2}
     \sqrt{M_t(2D) W_{\le2D,t}(R)} .
\]
Apply this bound with $R=P_A$ and take the supremum over centered $g$. Under thinning,
$\E_A W_{\le2D,t}(P_A)=p^{-t}W_{\le2D,t}(P)$, so Jensen's inequality and \eqref{eq:array} yield $\E_A\Lambda_D(A)\le 1+n^{o(1)}$. By Proposition~\ref{prop:main}, $\Delta_D(p)\le n^{-c}$ for some $c>0$. Markov's inequality with $K=n^{c/2}$ and Theorem~\ref{th:transfer} give $B_D=o(1)$. Also $A_D\le p^{k/2}n^{o(1)}$ directly from \eqref{eq:array}. The final sufficient condition follows from \eqref{eq:count} and $\log D=o(\log n)$.
\end{proof}

For the general model of Definition~\ref{def:plant}, the same proof gives $B_D=o(1)$ if we replace $p^{-t}W_{\le2D,t}(P)$ in \eqref{eq:array} by $\E_A W_{\le2D,t}(P_A)$.

\subsubsection{A sharper bound for a coefficient envelope}\label{sec:envelope}
For sparse planting we can replace the sum over edge sets by a bound on each individual coefficient. This lets us use $\wk(D)$ in the counting bound in place of $\wk(2D)$.

\shortbreak
\begin{theorem}[Pointwise Fourier bounds]\label{th:env}
Fix $0<\ep<1/2$, $0<a<2\ep$ and set $\rho=n^{-1/2-\ep}$, $p=n^{-a}$. Suppose $P$ satisfies Definition~\ref{def:plant} at rate $p$. Assume that uniformly over $A$ with $np/2\le |A|\le2np$ and $F\subseteq R(A)$ with $1\le|F|\le2D$,
\begin{equation}\label{eq:env}
 \left|\E_{P_A}\chi_F\right|\le n^{o(1)}(\rho/p)^{v(F)} .
\end{equation}
If for some fixed $\xi>0$
\[
 \cIq\wk(D)\le(a-\xi)\log n,\qquad
 \cHq\wk(D)\le(2\ep-a-\xi)\log n,
\]
then $B_D\le n^{-\Omega(1)}$.

Separately, if $|\mu_F|\le n^{o(1)}\rho^{v(F)}$ uniformly for $1\le |F|\le D$, then $A_D=o(1)$ whenever $\cHq\wk(D)\le(2\ep-\xi)\log n$ for fixed $\xi>0$.
\end{theorem}
Under thinning $P=\mathcal N_p(Z)$, the unconditional bound through degree $2D$ implies \eqref{eq:env} because $\E_{P_A}\chi_F=p^{-v(F)}\mu_F$ for $F\subseteq R(A)$.

\begin{proof}
Fix $A$ with $s=|A|\in[np/2,2np]$. Set $\pi=\rho/p$ and choose a random subset of $A$ by including each vertex independently with probability $\pi$. Force the signs on edges inside this subset to $+1$ and sample all other signs independently and uniformly. On characters of degree at most $D$ the moment matrix of this auxiliary law has entries
\[
 G_{F,H}=\pi^{v(F\triangle H)}.
\]
By \eqref{eq:env}, $|\E_{P_A}[\chi_F\chi_H]|\le n^{o(1)}G_{F,H}$, including on the diagonal. Replacing each coefficient in the quadratic form by its absolute value yields $\Lambda_D(A)\le n^{o(1)}\|G\|_{\rm op}$.

To bound $\|G\|_{\rm op}$, take $g=\sum_{|E|\le D}b_E\chi_E$ on the interior and extend $b_E$ by zero for $|E|>D$. Let $J$ denote the random set of forced edges. Conditional on $J$, the coefficient of $\chi_U$ after forcing is
\[
 \1_{\{U\cap J=\varnothing\}}\sum_{F\subseteq J}b_{U\cup F}.
\]
The term $F=\varnothing$ contributes at most $\|g\|_{L^2(Q_A)}$ to the $L^2$ norm over the random planting and the remaining null signs. Group the other terms by $t=v(F)$. Whenever the indicator is one and $F\subseteq J$, necessarily $U\cap\binom{V(F)}k=\varnothing$. Impose this constraint inside the sum. After squaring we can upper bound the indicator by one. For fixed $U,t$ the resulting quadratic form after averaging over $J$ has entries $\Pr[F\cup F'\subseteq J]=\pi^{|V(F)\cup V(F')|}$. Grouping $F'$ by $j=|V(F)\cap V(F')|$, each row sum is at most
\[
 M_t(D)\sum_{j=0}^t\binom tj s^{t-j}\pi^{2t-j}
 = (1+o(1))M_t(D)(s\pi^2)^t,
\]
since $t\le kD\ll s\pi$. Each $b_E^2$ occurs for at most $\binom{kD}t$ choices when summing over $U$, since $F$ is forced to be induced on its endpoints in $E$. By Parseval and the triangle inequality the resulting $L^2$ norm is bounded by
\[
 \left[1+(1+o(1))\sum_{t=k}^{kD}
 \sqrt{\binom{kD}t M_t(D)(s\pi^2)^t}\right]\|g\|_2=(1+o(1))\|g\|_2.
\]
Here $\|g\|_2$ denotes the null norm, and the last equality follows from \eqref{eq:count}, $s\pi^2\le2n^{a-2\ep}$ and the second degree bound. Thus $\|G\|_{\rm op}\le1+o(1)$ and $\Lambda_D(A)\le n^{o(1)}$. Proposition~\ref{prop:main} and Theorem~\ref{th:transfer} give the asserted bound on $B_D$, since $s\notin[np/2,2np]$ has probability $\exp(-\Omega(np))$.

For the last assertion, the unconditional coefficient bound gives
\[
 A_D^2\le n^{o(1)}\sum_{t=k}^{kD}\binom nt \rho^{2t}M_t(D)
 \le n^{o(1)}\sum_{t=k}^{kD}n^{-\xi t}=o(1),
\]
where we used \eqref{eq:count} in the last inequality.
\end{proof}

\needspace{6\baselineskip}
\subsection{Planted subgraphs and hypergraphs}\label{sec:examples}
For graphs, Yu, Zadik and Zhang~\cite{YZZ} study mean separation by constant-degree polynomials. For hypergraphs, Dhawan, Mao and Wein~\cite{DMW} analyze low-degree detection of a denser subhypergraph in a sparse null model. Here we take a fair-sign null and allow dependence among the planted edges.

\shortbreak
\begin{definition}[Planting on a hidden vertex set]\label{def:hidden-vertices}
Fix $k\ge2$, $0<\ep<1/2$ and $\rho=n^{-1/2-\ep}$. We observe the signs on $\mathcal H=\binom{[n]}k$. Under $Q$ the signs are independent and fair. Write $X[U]=(X_e)_{e\in\binom Uk}$ for the signs internal to $U$. To draw from $P$, first sample a hidden vertex set $S$ in one of two ways.
\begin{enumerate}[label=(\roman*),leftmargin=1.65em,itemsep=2pt,topsep=2pt]
 \item \emph{Independent membership.} Include each vertex independently with probability $\rho$.
 \item \emph{Fixed size.} Choose $S$ uniformly among the $K$-subsets of $[n]$.
\end{enumerate}
Conditional on $S$, sample $X[S]$ from a specified joint law that may depend on $S$. Independently sample the remaining signs from the null. Only $X$ is observed.
\end{definition}

For instance, to plant a fixed $k$-uniform hypergraph on $K$ vertices, choose a uniform bijection of its vertices onto $S$ in model (ii), force the signs on its image edges to $+1$, and leave the other signs fair and independent.

\paragraph{Degree lower bounds.}
In either model of Definition~\ref{def:hidden-vertices}, assuming $K\le Cn\rho$ for a fixed $C\ge1$ in model (ii), we claim that $B_D\le n^{-\Omega(1)}$ and $A_D=o(1)$ whenever
\begin{equation}\label{eq:deg}
 D\le(1-\delta)
 \left(\frac{(k!)^{1/k}2\ep\log n}{\cHq+\cIq}\right)^{1/\alpha}
\end{equation}
for fixed $0<\delta<1$. These bounds hold uniformly over the internal law.

\begin{proof}
Choose $a=2\ep\cIq/(\cHq+\cIq)$ and $p=n^{-a}$. Since $\cHq,\cIq>0$, we have $0<a<2\ep<1$, and \eqref{eq:deg} gives both degree bounds of Theorem~\ref{th:env} with a fixed positive margin $\xi$.

\emph{Independent membership.} First retain vertices at rate $p$ to obtain $A$, then include each vertex of $A$ independently in $S$ with probability $\rho/p$. The exterior of $A$ consists of fresh null signs. Conditional on $A,S$, the mean of $\chi_F$ vanishes unless $V(F)\subseteq S$, since any edge outside $S$ contributes an independent fair sign. For $F\subseteq R(A)$ this gives
\[
 |\E_{P_A}\chi_F|\le\Pr[V(F)\subseteq S\mid A]=(\rho/p)^{v(F)}.
\]
Likewise $|\mu_F|\le\rho^{v(F)}$, so Theorem~\ref{th:env} applies.

\emph{Fixed size.} Retain vertices at rate $p$ as before. If $s=|A|\ge K$, choose $S$ uniformly among the $K$-subsets of $A$ and plant on $S$. Otherwise output a null sample. Conditional on success, $S$ is uniform by symmetry. Failure has probability at most $\exp(-\Omega(np))$ since $K/(np)\le C\rho/p=o(1)$. For $np/2\le s\le2np$, a nonempty interior character with $v$ endpoints has conditional mean bounded in absolute value by
\[
 \frac{(K)_v}{(s)_v}\le (K/s)^v\le(2C\rho/p)^v ,
\]
where $(m)_v=m(m-1)\cdots(m-v+1)$. In the proof of Theorem~\ref{th:env} take $\pi=2C\rho/p$. Then $s\pi^2\le8C^2n^{a-2\ep}$. For mean separation under the original fixed-size law use $(K)_v/(n)_v\le(C\rho)^v$. In both estimates the fixed factors cost only $O_C(1)$ per vertex in the logarithm, which the margins of order $\log n$ absorb. The failure event changes the threshold advantage by at most $\exp(-\Omega(np))$.
\end{proof}

\subsubsection{A local sufficient condition for detection}
We now give a condition for a matching upper bound in the independent-membership model of Definition~\ref{def:hidden-vertices}. Fix $\kappa>0$ and $0<\delta<1$. Let $t$ be the least integer at least $k$ such that
\[
 \kappa\binom tk/t\ge (1+\delta)2\ep\log n .
\]
For each $T\in\binom{[n]}t$ let $K_T=K_T(X[T])$ take values in $\{0,1\}$. Set $m_j=\binom tk-\binom{t-j}k$ for $0\le j\le t$. This is the number of edges in $T$ meeting a given $j$-subset of $T$. We impose two conditions.
\begin{enumerate}[label=(\roman*),leftmargin=1.55em]
\item For every $T$, every $U\subseteq T$ of size $t-j$ and every assignment to $X[U]$,
\begin{equation}\label{eq:loc}
 \E_Q[K_T\mid X[U]]\le \exp(-\kappa m_j).
\end{equation}
\item Under the joint planted law of $(S,X)$,
\[
 \frac{1}{\binom{|S|}t}\sum_{T\in\binom St} K_T \ \longrightarrow\ 1
 \quad\text{in probability},
\]
where the average is zero if $|S|<t$.
\end{enumerate}
Condition (i) is a bound on partial assignments. It can also be checked by retaining only the Fourier coefficients of $K_T$ supported on $U$ and taking the maximum value of the resulting polynomial. For (ii) it suffices that each planted $t$-set fails with conditional probability $o(1)$ uniformly given $S$, by averaging.

\shortbreak
\begin{mainthm}[Correlated plants]\label{th:plants}
If (i) and (ii) hold, there is a polynomial $F$ of degree at most $\binom tk$ such that
\[
 \sqrt{\Var_Q F}+\sqrt{\Var_P F}=o\!\left(\E_P F-\E_Q F\right),
 \qquad \E_P F>\E_Q F.
\]
Consequently
\[
 d_{\rm LD},\ d_{\rm PTF}=\Theta_{k,\kappa}\big((\ep\log n)^{k/(k-1)}\big)
\]
for fixed $0<\ep<1/2$. In particular, for fixed $k,\kappa$ their ratio stays between positive constants independent of $\ep$.
\end{mainthm}

\begin{proof}
The degree lower bounds follow from \eqref{eq:deg}. Since $t=\Theta_{k,\kappa}((\ep\log n)^{1/(k-1)})$, the claimed degree of $F$ gives matching upper bounds by thresholding at the midpoint of its means.

For the construction, project $K_T$ onto the span of characters whose vertex set is exactly $T$. Explicitly, let
\[
 H_T=\sum_{U\subseteq T}(-1)^{t-|U|}\E_Q[K_T\mid X[U]],
 \qquad F=\sum_{|T|=t} H_T,\qquad B=\binom nt\rho^t .
\]
Inclusion-exclusion gives exactly this Fourier projection. Each term has degree at most $\binom tk$. Since $m_j\ge (j/t)\binom tk$, condition (i) gives
\[
 \|H_T-K_T\|_\infty\le\sum_{j=1}^t\binom tj e^{-\kappa m_j}=o(1).
\]
The projection eliminates the null mean and makes terms for distinct $T$ orthogonal. In particular $\E_Q F^2\le\binom nt e^{-\kappa m_t}$.

Under $P$, fix $S$ and its internal signs. If $W=T\setminus S$ has size $j>0$, every monomial in $H_T$ uses at least one exterior edge and the conditional mean is zero. Two such terms have zero conditional covariance unless their outside sets are equal. Indeed any surviving pair must use exactly the same exterior edges, and their outside endpoints are precisely the respective outside sets.

For $U\subseteq T$ let $K_{T,U}=\E_Q[K_T\mid X[U]]$. Its conditional mean after fixing the plant equals $K_{T,U\cap S}$ at the fixed signs. Thus it is at most $e^{-\kappa m_j}$, and its supremum is at most $e^{-\kappa m_{t-|U|}}$. By nonnegativity and the triangle inequality the conditional $L^2$ norm satisfies
\[
 \|H_T\|_{2\mid S,X[S]}
 \le e^{-\kappa m_j/2}\sum_{i=0}^t\binom ti e^{-\kappa m_i/2}
 =(1+o(1))e^{-\kappa m_j/2}.
\]
For $L=|S|$ and $0\le u\le t$, we have
$\E\binom Lu^2\le(1+o(1))(\binom nu\rho^u)^2$ uniformly. To see this, the ratio is $\E\rho^{-J}$ for the intersection size $J$ of two independent uniform $u$-sets. Expanding $(1+(\rho^{-1}-1))^J$ bounds it by $(1+u/(n\rho))^u=1+o(1)$.

Using conditional Cauchy--Schwarz and counting pairs with the same $W$ now gives
\[
 \frac{\E_P[(\sum_{T\not\subseteq S}H_T)^2]}{B^2}
 \le(1+o(1))\sum_{j=1}^t\binom nj
 \left(\frac{\binom n{t-j}}{\binom nt}\right)^2\rho^{-2j}e^{-\kappa m_j}=o(1).
\]
Indeed the summands are at most $n^{(-2\ep\delta+o(1))j}$, and $j=t$ also bounds the normalized null second moment. Finally $\binom Lt/B\to1$ in $L^2$. The average of $H_T$ over $T\subseteq S$ tends to one in probability by (ii) and is uniformly bounded, taking it to be zero when $L<t$. Its product with $\binom Lt/B$ tends to one in $L^2$ by adding and subtracting the average itself. Thus $F/B\to1$ in planted $L^2$ and $F/B\to0$ in null $L^2$.
\end{proof}

\needspace{6\baselineskip}
\subsection{Noisy latent signs on a hidden subset}\label{sec:noise}
Use the independent-membership model of Definition~\ref{def:hidden-vertices}. Conditional on $S$, draw vertex signs $(\sigma_i)_{i\in S}$ from any joint law. The signs may be correlated. Conditional on $S$ and $\sigma$, for every $e\in\binom Sk$ set
\[
 X_e=\zeta_e\prod_{i\in e}\sigma_i,\qquad
 \zeta_e\in\{-1,1\}\ \text{independent with mean }\theta,\quad 0<\theta\le1.
\]
For iid fair $\sigma_i$ every observation is individually unbiased. In that case the exact spectrum is
\[
 \mu_F=\rho^{v(F)}\theta^{|F|}\,\1_{\{\text{every vertex of }F\text{ has even degree}\}}.
\]
For $k=2$ the signal can first be seen in a triangle. Taking all $\sigma_i=1$ gives a noisy dense subarray, including the usual all-plus plant for $\theta=1$.

\shortbreak
\begin{corollary}[Noisy vertex signs]\label{cor:noisy}
Fix $k\ge2$, $0<\theta\le1$ and $0<\delta<1$. Let $t$ be as in Section~\ref{sec:examples} with $\kappa=\theta^2/16$. There exist indicators $K_T$ satisfying the two local conditions of Theorem~\ref{th:plants}. In particular, for any joint law of the vertex signs,
\[
 d_{\rm LD},\ d_{\rm PTF}=\Theta_{k,\theta}\big((\ep\log n)^{k/(k-1)}\big).
\]
\end{corollary}
\begin{proof}
For $T$ of size $t$, set $K_T=1$ if and only if there exists a labeling $s\in\{\pm1\}^T$ such that the adjusted signs $X_e\prod_{i\in e}s_i$ have average at least $\theta/2$ over every nonempty family of either type below, for all $W\subseteq T$.
\begin{itemize}[leftmargin=1.4em,topsep=2pt,itemsep=2pt]
\item All $e\in\binom Tk$ with $e\cap W\ne\varnothing$.
\item All $e\in\binom Tk$ with $|e\cap W|$ odd.
\end{itemize}
On a planted $T$ use $s=\sigma$. For any family of size $m$ the failure probability is at most $e^{-\theta^2 m/8}$ by Hoeffding. For the first type sum over $j=|W|$ using $m_j\ge (j/t)\binom tk$. For the second type and $1\le u=|W|\le t/2$ the family contains at least $u\binom{t-u}{k-1}\ge c_k u t^{k-1}$ edges for large $t$. For larger $u$ take the complement if $k$ is even, and use $\binom uk\ge c_k t^k$ if $k$ is odd. The total failure probability is $o(1)$, proving (ii).

To check (i), fix the signs on $U=T\setminus J$, $|J|=j\ge1$. If $j\le c t$ for a sufficiently small $c=c(k,\theta)>0$, any two potentially successful labelings agree on $U$ up to global reversal for even $k$, and agree exactly for odd $k$. Indeed let $W\subseteq U$ be their disagreement set there, taking the smaller of it and its complement in $U$ for even $k$. This preserves odd intersection on edges inside $U$. Put $u=|W|$ after this choice. If $u>0$, consider the odd family on $T$ for $W$. For $u\le t/2$ at most $u j t^{k-2}$ of its edges meet $J$, and for $u>t/2$ at most $j t^{k-1}$ do. In either case fewer than $\theta/2$ of the family are lost, as a fraction, by the preceding lower bounds. Both labelings would give strictly positive sums on the retained edges, but their adjusted signs there are opposites. This contradiction holds even if their completions differ.

Thus at most $2^{j+1}$ candidate labelings remain for small $j$. For $j>ct$ use $2^t\le 2^{j/c}$. For each labeling, the first test at $W=J$ involves $m_j$ fresh fair signs, so its conditional probability is at most $e^{-\theta^2m_j/8}$. The union bound costs $\exp(O_{k,\theta}(j))$, absorbed by half the exponent for large $t$. This proves \eqref{eq:loc}.
\end{proof}

\needspace{6\baselineskip}
\subsection{Planted clique and the sharp degree for mean separation}\label{sec:pcsharp}

Hopkins et al.~\cite[pp.~5--6]{HKPRSS} discussed the $\log^2 n$ degree scale for scalar polynomials. For an explicit bound, the counting argument of Kothari et al.~\cite[Proposition~4.9]{KVWX} gives $A_D=o(1)$ for $D=o((\log n/\log\log n)^2)$, as explained by Wein~\cite[Theorem~3.7]{Wein}. We now prove Theorem~\ref{th:intro-threshold}, including the leading constant for mean separation.

Take $k=2$ in Definition~\ref{def:hidden-vertices} and set $X_e=+1$ for every $e\in\binom S2$. Thus $Q=G(n,1/2)$. We write $P$ for independent membership with $\rho=n^{-1/2-\ep}$, $0<\ep<1/2$ fixed, and $P_K$ for a uniformly chosen clique of size $K$. With the constants from Section~\ref{sec:arrays}, put
\[
 c_{\rm pc}=\frac{8}{c_{h,2}^2},\qquad
 D_*=c_{\rm pc}(\ep\log n)^2,
 \qquad
 r_*=\left(\frac{c_{h,2}}{c_{h,2}+c_{I,2}}\right)^2 .
\]
The entropy constant $c_{h,2}$ arises on both sides of the mean
separation threshold. For a fixed number of vertices, choosing a pattern
density $q$ that maximizes $h(q)/\sqrt q$ balances the number of
available patterns against their degree.

\shortbreak
\begin{corollary}[Planted clique]\label{cor:pcsharp}
For either alternative $P$ or $P_K$ with $K\asymp n\rho$, and every fixed $\delta\in(0,1)$,
\[
 \begin{aligned}
  D\le (1-\delta)r_*D_* &\quad\Longrightarrow\quad B_D\le n^{-\Omega(1)},\\
  D\le (1-\delta)D_* &\quad\Longrightarrow\quad A_D=o(1),\\
  D\ge (1+\delta)D_* &\quad\Longrightarrow\quad A_D\to\infty,\quad B_D=1-o(1).
 \end{aligned}
\]
A single permutation-invariant polynomial witnesses both conclusions
in the last line. Its threshold has both errors $o(1)$. In particular,
\[
 d_{\rm LD}\sim D_*,
 \qquad (r_*-o(1))D_*\le d_{\rm PTF}\le(1+o(1))D_* .
\]
\end{corollary}

\begin{proof}
First consider $P$. We have $\mu_F=\rho^{v(F)}$ and $w_2(D)=\sqrt{D/2}$. The first bound
follows from \eqref{eq:deg}, and the second from
Theorem~\ref{th:env} since $c_{h,2}w_2(D_*)=2\ep\log n$.

Choose $q\in(0,1/2]$ attaining $c_{h,2}=h(q)/\sqrt q$, fix $\eta>0$
with $(1+\eta)^2<1+\delta$, and put
\[
 t=\left\lceil\frac{4(1+\eta)\ep\log n}{h(q)}\right\rceil,\qquad
 m_j=\binom t2-\binom{t-j}2,\qquad B=\binom nt\rho^t .
\]
For a $t$-set $T$, draw a graph $F$ on $T$ with independent edges
of probability $q$. Call $F$ good if for every nonempty $W\subseteq T$,
with $j=|W|$, the number of edges meeting $W$ differs from $qm_j$
by at most $t^{-1/4}m_j$. By Hoeffding's inequality and
$m_j\ge j(t-1)/2$, the failure probability is at most
\[
  2\sum_{j=1}^t\binom tj\exp(-2t^{-1/2}m_j)=o(1).
\]
Taking $j=1$ shows that good graphs have no isolated vertices for
large $n$. Taking $j=t$ bounds the degree of the deterministic polynomial
\[
 f(X)=\sum_{|T|=t}\E_F\!\left[\1_{\{F\ {\rm good}\}}\chi_F(X)\right]
\]
by $(q+t^{-1/4})\binom t2=((1+\eta)^2+o(1))D_*$. The average over
patterns makes $f$ invariant under every permutation of the vertices.

Given $S$, let $L=|S|$. A good pattern contributes to the conditional
mean precisely when $T\subseteq S$. Thus
$\E_P[f\mid S]=\Pr(F\text{ good})\binom Lt$.
Since $t=O(\log n)$ and $t^2=o(n\rho)$, the binomial second-moment
estimate in the proof of Theorem~\ref{th:plants} gives
$\binom Lt/B\to1$ in $L^2$.

For the conditional variance, two good patterns contribute only when
their edge sets remaining after deletion of all edges inside $S$ are
equal and nonempty, by orthogonality of the exterior signs. The outside
endpoints of these edges determine the common set $W=T\setminus S$.
Fix the first pattern and the second vertex set. If a required endpoint
is missing, equality is impossible. Otherwise the second pattern must
match all $m_j$ edge decisions meeting $W$. With $a$ of them present,
the probability of matching is
\[
 q^a(1-q)^{m_j-a}\le \exp\!\left(-(h(q)-o(1))m_j\right),
\]
uniformly in $j$, since $|a-qm_j|\le t^{-1/4}m_j$. Counting $W$ and
the two choices of inside vertices gives
\[
 \Var_P(f\mid S)\le
 \sum_{j=1}^t\binom{n-L}j\binom L{t-j}^{\!2}
       \exp\!\left(-(h(q)-o(1))m_j\right).
\]
Bound $\binom{n-L}j$ by $\binom nj$ and use the same binomial
second-moment estimate, uniformly for $0\le t-j\le t$. This gives
\[
 \frac{\E_P[\Var_P(f\mid S)]}{B^2}
 \le (1+o(1))\sum_{j=1}^t\binom nj
 \left(\frac{\binom n{t-j}}{\binom nt}\right)^2
 \rho^{-2j}\exp\!\left(-(h(q)-o(1))m_j\right)=o(1).
\]
Indeed, the factors preceding the exponential are bounded by
$(nt^2\rho^{-2}/(n-t)^2)^j=n^{(2\ep+o(1))j}$, while the exponential
is at most $n^{(-2(1+\eta)\ep+o(1))j}$. Under $Q$ the mean is zero,
and setting $S=\varnothing$ in the variance argument gives the same
normalized bound with only the $j=t$ term.

Consequently $f/B$ converges in $L^2$ to one under $P$ and to zero
under $Q$. This proves the mean bound and gives the test $f\ge B/2$.

\emph{Fixed clique size.} Now let the alternative be $P_K$ with $K\asymp n\rho$. The lower bounds follow from the fixed-subgraph argument in Section~\ref{sec:examples}. For the upper bound set $L=K$ and normalize by $B_K=\binom Kt$. The planted mean divided by $B_K$ is $\Pr(F\text{ good})=1-o(1)$. For $1\le j\le t$, the factor preceding the exponential in the normalized variance is at most
\[
 \binom nj\left(\frac{\binom K{t-j}}{\binom Kt}\right)^2
 \le \left(\frac{nt^2}{(K-t)^2}\right)^j
 = n^{(2\ep+o(1))j}.
\]
Changing $K$ by a fixed factor costs at most $\exp(O(j))$ here. The same exponential decay therefore suffices, including for the null variance at $j=t$. In this case the test is $f\ge B_K/2$.
\end{proof}

\paragraph{Size of the constant.}
To show $r_*^{-1}<3.61$ it suffices to check $c_{h,2}>1.124$ and $c_{I,2}<1.011$. The first follows from $c_{h,2}\ge 2h(1/4)$. For the second, set $z=2\sqrt{q(1-q)}$. For $0<q<1/2$ we have
\[
 I'(q)=2\frac{\sqrt{1-z^2}}{z}\operatorname{arctanh}(z)\le2,
\]
since $\operatorname{arctanh}(z)\le z/\sqrt{1-z^2}$ by comparing derivatives from zero. Thus $I(q)\le2q\le\sqrt q$ for $q\le1/4$. For $x=4q(1-q)$, the entropy series gives
\[
 I(q)=\sum_{i\ge1}\frac{x^i}{2i(2i-1)}
 \le P(x):=\sum_{i=1}^{128}\frac{x^i}{2i(2i-1)}+\frac{x^{129}}{512}.
\]
The tail bound follows from $1/(2i(2i-1))\le 1/(4i(i-1))$ for $i>1$. For $j=501,\ldots,1000$ put $q_j=j/2000$. Direct rational evaluation gives
$P(4q_j(1-q_j))^2<(1011/1000)^2 (j-1)/2000$.
To reproduce the check, start with $y=x/512$ and replace $y$ by $x(y+1/(2i(2i-1)))$ for $i=128,\ldots,1$ in descending order. Monotonicity of $I$ covers each grid interval. Thus $r_*^{-1}<(1+1011/1124)^2<3.61$.

\needspace{6\baselineskip}
\subsection{A threshold with unit coefficients}\label{sec:unit}
The polynomial in Corollary~\ref{cor:pcsharp} averages signed patterns with real weights. A change to the indicator basis can produce large coefficients. We now state Theorem~\ref{th:intro-unit} in terms of binary entropy.

Let $A_e=(1+X_e)/2$ denote the edge indicators. Write $L=\log_2 n$, $H_2(q)=h(q)/\log 2$ for binary entropy in bits and $C_*=\max_{0<q\le1/2}H_2(q)/\sqrt q$.

\shortbreak
\begin{theorem}[Unit coefficients]\label{upper}
There exist a multilinear polynomial $f$ in the indicators $(A_e)_{e\in\cE}$ with all coefficients in $\{-1,0,1\}$ and a real threshold $\tau$ such that
\[
 \Pr_Q[f\ge\tau]+\Pr_P[f<\tau]+\Pr_{P_{\lfloor n\rho\rfloor}}[f<\tau]=o(1).
\]
The degree of $f$ is at most
\[
 \frac{8\ep^2}{C_*^2} L^2+
 \frac{8\ep}{C_*^2} L\log_2 L+ O_\ep(L).
\]
\end{theorem}

Since $C_*=c_{h,2}/\log 2$, this bound equals $D_*+c_{\rm pc}\ep\log n\log\log n+O_\ep(\log n)$, with $D_*\approx 3.03751\ep^2(\log_2 n)^2$. The coefficient restriction applies to the observed polynomial. The decision threshold is a separate real number. The construction in Appendix~\ref{sec:unitproof} splits the vertices into two groups and need not be invariant.

\needspace{6\baselineskip}
\section{When mean separation and thresholds differ}\label{sec:separation}
Does agreement of all moments through degree $D$ rule out a successful threshold test of degree $o(D)$? We give two counterexamples. In the first, the null coordinates are independent but the planting fails the independence hypothesis of Theorem~\ref{th:transfer} for the row labels at every retention probability $p<1$. In the second, even the null coordinates are dependent.

Fix $m\ge3$. For a sign array $x=(x_{ij})_{i,j\in[m]}$, define the number of negative entries in row $i$ and its parity by
\[
 W_i(x)=\sum_{j=1}^m\frac{1-x_{ij}}2,\qquad
 Z_i(x)=\prod_{j=1}^m x_{ij}=(-1)^{W_i(x)} .
\]
Let $Q$ be uniform on $\{-1,1\}^{m\times m}$. Define two conditional laws
\[
 P=Q\big(\,\cdot\mid Z_1=\cdots=Z_m=1\big),\qquad
 Q'=Q\Big(\,\cdot\ \Big|\ \prod_{i=1}^m Z_i=1\Big).
\]
Under $P$ every row has even parity. Under $Q'$ only the parity of the entire array is fixed.

\shortbreak
\begin{proposition}[Separation by row parities]\label{prop:separation}
For either null law $Q_0\in\{Q,Q'\}$ and the alternative $P$ above, $P\ll Q_0$ and
\[
 d_{\rm LD}=m,\qquad d_{\rm PTF}=O(\sqrt{m\log m}).
\]
In fact, $P$ and $Q_0$ agree on expectations of all polynomials of degree less than $m$, and the same threshold of degree $O(\sqrt{m\log m})$ has both errors $o(1)$ for either null as $m\to\infty$.
\end{proposition}

\needspace{6\baselineskip}
\subsection{A product null with no independent thinning}\label{sec:parity}
\begin{proof}[Proof of Proposition~\ref{prop:separation} for $Q$]
Each row under $P$ is an independent uniform even-parity string. Any proper subset of its coordinates is uniform, since at least one sign remains free to enforce the parity constraint. A monomial of degree less than $m$ uses a proper subset of each row, so it has the same expectation under $P$ and $Q$. On the other hand, $\sum_i Z_i$ equals $m$ under $P$ and has mean zero and variance $m$ under $Q$. Its standardized mean shift is $\sqrt m$, giving $d_{\rm LD}=m$.

To construct the threshold, let
\[
 I_m=\{w\in\{0,\ldots,m\}: |w-m/2|\le\sqrt{m\log m}\}.
\]
Let $q$ be the polynomial of degree at most $|I_m|-1$ interpolating $q(w)=(-1)^w$ for $w\in I_m$. Since each $W_i$ is affine, the test
\[
 T(x)=\1_{\{\sum_{i=1}^m q(W_i(x))\ge m-1\}}
\]
is a PTF of degree $O(\sqrt{m\log m})$. Hoeffding's inequality gives $\Pr_Q[W_i\notin I_m]\le 2m^{-2}$. Conditioning a row to have even parity increases this bound by at most a factor of two. Thus under either law all counts lie in $I_m$ with probability $1-O(1/m)$. On this event the sum in the test equals $m$ minus twice the number of odd rows. Consequently
\[
 \Pr_P[T=0]=O(1/m),\qquad \Pr_Q[T=1]\le 2^{-m}+O(1/m).
\]
\end{proof}

\paragraph{Why the block criterion needs its planting hypothesis.}
Pad the array to $n=\lceil e^{m^2}\rceil$ rows by adding independent uniform rows under both laws. Take each row as one block and put $D=\lfloor m/4\rfloor$. Then $D=o(\log n)$ and the weighted mass in~\eqref{eq:weighted} is zero for every $0<p\le1$, since $2D<m$. Yet the test on the first $m$ rows succeeds at degree $o(D)$. Indeed, if each row were retained independently with probability $p<1$ and every other row refreshed from the null, its parity would have expectation of magnitude at most $p$. Under $P$ each of the first $m$ parities has expectation one.

\needspace{6\baselineskip}
\subsection{A dependent null}\label{sec:dependent}
\begin{proof}[Proof of Proposition~\ref{prop:separation} for $Q'$]
The law $Q'$ is nonproduct since each sign is fair and their product is fixed. Every proper subset of the signs is uniform under $Q'$, by the same completion argument. In particular, $Q'$ and $P$ agree on all moments of degree less than $m$. The parities $(Z_1,\ldots,Z_m)$ under $Q'$ are uniform subject to their product being one. For $m\ge3$ they are pairwise independent and unbiased. Thus their sum still has mean zero and variance $m$, giving $d_{\rm LD}=m$.

Each row has its original uniform marginal under $Q'$, so the union bound for $I_m$ still applies. The probability of all rows having even parity is now $2^{1-m}$. Hence $\Pr_{Q'}[T=1]\le 2^{1-m}+O(1/m)$, and the bound on $\Pr_P[T=0]$ is unchanged.
\end{proof}

\needspace{8\baselineskip}
\section{Detection from one exact polynomial value}\label{sec:general}
We return to the planted clique problem of Section~\ref{sec:pc}. Fix $0<\ep<1/2$, let $\rho=n^{-1/2-\ep}$ and write $N=\binom n2$. The null is $Q=G(n,1/2)$. Take the alternative $P^\star$ to be either $P$ (independent membership with probability $\rho$) or $P_K$ (a uniform set of $K\asymp n\rho$ vertices). We first restate the detection guarantees of Theorem~\ref{th:intro-exact} with explicit degrees.

Given a polynomial $f$ in the edge indicators of $G$, the observation is the exact real number $f(G)$. A decoder is any function from its range to $\{0,1\}$. The best decoder has advantage $\TV(\Law_{P^\star}(f),\Law_Q(f))$. Write $U_D$ for the supremum of this advantage over polynomials of degree at most $D$ satisfying $f(\sigma G)=f(G)$ for every permutation $\sigma$ of $[n]$. Only the polynomial is subject to the degree bound. We impose no time bound on evaluation or decoding.

\shortbreak
\begin{proposition}[Labeled graphs]\label{prop:linear}
Without the invariance requirement, degree one is necessary and sufficient to distinguish $Q$ from $P^\star$ with both errors $o(1)$.
\end{proposition}

\shortbreak
\begin{mainthm}[General post-processing for planted clique]\label{th:general}
Let $\ell_n=\log n/\log\log n$ and put
\[
 D_-=\lfloor\ell_n/84\rfloor,\qquad
 D_+=2\left\lceil\left(1+\frac{1}{\sqrt{\log\log n}}\right)\ell_n\right\rceil+10 .
\]
Then $U_{D_-}=o(1)$ and $U_{D_+}=1-o(1)$. A single explicit invariant integer polynomial of degree at most $D_+$ determines the entire graph up to isomorphism with probability $1-o(1)$ under either law. Its value uses at most $n^{2+o(1)}$ bits. In particular,
\[
 d_{\rm inv}=\Theta(\ell_n),\qquad
 d_{\rm LD},\,d_{\rm PTF}=\Theta\big((\ep\log n)^2\big).
\]
\end{mainthm}

Proposition~\ref{prop:encoding} shows that the exact counts of connected subgraphs through $D$ edges determine all invariant polynomials of degree at most $D$, and that one such polynomial encodes all these counts. This equivalence gives both detection and reconstruction bounds.

\begin{restate}{Theorem}{th:intro-reconstruct}
Under $Q$, reconstruction up to isomorphism from all invariant polynomials of degree at most $(2-\delta)\ell_n$ succeeds with probability $o(1)$ for each fixed $0<\delta<2$. Reconstruction with probability $1-o(1)$ requires at least $N-\log_2(n!)-o(1)$ bits. At degree $D_+$, a weighted sum of connected counts using $N+o(N)$ bits suffices under both $Q$ and $P^\star$.
\end{restate}
Appendix~\ref{sec:reconstruction} proves the algorithmic and induced-subgraph assertions of Theorem~\ref{th:intro-reconstruct}.

\begin{restate}{Theorem}{th:intro-oscillation}
If $\deg f\le D$ and the decoder changes its answer $s$ times along the increasing list of values of $f$, its advantage is at most $sB_D$. In particular, constant advantage at degree $D_+$ requires $n^{\Omega(1)}$ changes.
\end{restate}

\needspace{7\baselineskip}
\subsection{A linear observation of the labeled graph}
\begin{proof}[Proof of Proposition~\ref{prop:linear}]
Order the $N$ possible edges as $e_0,\ldots,e_{N-1}$. The binary digits of
\[
 F(G)=\sum_{i=0}^{N-1}2^i A_{e_i}
\]
recover every edge. Accept if the recovered graph contains a clique of size $b$, taking $b=\lfloor n\rho/2\rfloor$ for $P$ and $b=\lfloor K/2\rfloor$ for $P_K$. Under $Q$ a union bound gives acceptance probability at most $\binom nb 2^{-\binom b2}=o(1)$, since $b/\log n\to\infty$. Under $P^\star$ the planted set has size at least $b$ with probability $1-o(1)$. A constant observation has zero advantage, proving necessity.
\end{proof}

\needspace{10\baselineskip}
\subsection{Encoding connected counts in one number}
For an integer $D\ge1$, let $\mathcal H_D=\{H_0,\ldots,H_{m-1}\}$ contain one representative of each isomorphism class of connected simple graphs with at most $n$ vertices and between one and $D$ edges. Fix an order, for example by vertex count, edge count and lexicographically least adjacency string. For a graph $H$ without isolated vertices define its \emph{non-induced count} in $G$ by
\[
 N_H(G)=\sum_{\substack{F\subseteq\cE\\(V(F),F)\cong H}}\ \prod_{e\in F} A_e,
 \qquad \mathcal C_D(G)=(N_{H_j}(G))_{0\le j<m},
\]
where $\cE=\binom{[n]}2$ and $V(F)$ is the set of endpoints of $F$. Each copy is counted once. Edges outside the copy are unrestricted. We use this definition also for disconnected $H$.

\shortbreak
\begin{proposition}[One polynomial captures all the counts]\label{prop:encoding}
Set $w=\lceil\log_2(n^{D+1}+1)\rceil$ and $B=2^w$. The polynomial
\begin{equation}\label{eq:scalar}
 \mathcal P_D(G)=\sum_{j=0}^{m-1} B^j N_{H_j}(G)
\end{equation}
is invariant of degree at most $D$. Every invariant polynomial of degree at most $D$ is a function of $\mathcal P_D$ on graphs. For any two graph laws $P^\star,Q$,
\begin{equation}\label{eq:tvcounts}
 U_D=\TV\big(\Law_{P^\star}(\mathcal P_D),\Law_Q(\mathcal P_D)\big)
    =\TV\big(\Law_{P^\star}(\mathcal C_D),\Law_Q(\mathcal C_D)\big).
\end{equation}
\end{proposition}
\begin{proof}
Each connected type has at most $D+1$ vertices, so $0\le N_{H_j}\le n^{D+1}<B$. Invariance and the degree bound follow term by term. There are no carries, and the $j$th count is exactly
\[
 N_{H_j}(G)=\left\lfloor \mathcal P_D(G)/B^j\right\rfloor\bmod B.
\]

Multilinearize any invariant polynomial in the adjacency indicators. Uniqueness of the multilinear expansion implies that coefficients are constant on orbits of edge sets. Thus the polynomial is a linear combination of the constant and counts $N_H$ with at most $D$ edges, allowing disconnected $H$.

To recover a disconnected count, multiply the counts of its connected components, taking each component with its multiplicity. In the expansion, disjoint copies contribute $N_H\prod_K m_K!$, where $m_K$ is the multiplicity of component type $K$. Every other tuple has a union with fewer vertices and at most as many edges. The coefficient of its count depends only on the union type, since it is the number of ordered decompositions of a fixed union into the prescribed copies. Subtract these terms and divide by $\prod_K m_K!$. Induction on the vertex count completes the recovery. Isolated vertices, if needed in an injective embedding count, contribute a known falling factorial of the number of unused vertices.

Finally, taking a function cannot increase total variation, and on a finite range the optimum binary decision attains total variation. The digit formula and the preceding recovery prove both equalities.
\end{proof}

\begin{center}
\begin{minipage}{.17\linewidth}
\centering
\begin{tikzpicture}[scale=.72,line width=1pt]
\coordinate (a) at (0,.82);
\coordinate (b) at (0,-.82);
\coordinate (c) at (1.32,0);
\coordinate (d) at (2.8,0);
\draw[black!60,line width=.85pt] (a)--(c)--(b);
\draw[black,line width=2.25pt] (a)--(b) (c)--(d);
\foreach \pt in {a,b,c,d} \fill[black] (\pt) circle[radius=3pt];
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.79\linewidth}
\small
\textbf{Example at degree two.}
For $n=4$, the graph shown has four edges and five two-edge paths, including the three within the triangle. The two digits give $\mathcal P_2=4+128\cdot5=644$. The number of disjoint pairs is $\binom{4}{2}-5=1$, the pair drawn with thick lines.
\end{minipage}
\end{center}

\needspace{6\baselineskip}
\subsection{From the scalar to a test}
\begin{proof}[Proof of Theorem~\ref{th:general}]
For the lower bound, Theorem~\ref{th:countlower} gives total variation $o(1)$ for the entire vector $\mathcal C_{D_-}$ under $P$ and $Q$. For $P_K$, use the fixed-set statement of that theorem with $\ep/2$, since $K\le n^{1/2-\ep/2}$ for large $n$, and average over the planted set. Equation~\eqref{eq:tvcounts} now bounds every decision rule, even one that alternates between consecutive integer outputs.

For the upper bound, extract the digits of $\mathcal P_{D_+}$. By Theorem~\ref{th:recover} in Appendix~\ref{sec:reconstruction}, these counts determine the graph up to isomorphism with high probability under $Q$ and $P$. The same theorem covers $P_K$ for every $K\asymp n\rho$. Reject on decoder failure. Otherwise apply the clique test of Proposition~\ref{prop:linear} to the reconstructed graph. This test is independent of the labeling. Both errors remain $o(1)$ after adding the reconstruction error.

For the bit bound, the number of types satisfies, as $D\to\infty$,
\begin{equation}\label{eq:types}
 m\le (D+1)\sum_{j=1}^D\binom{\binom{D+1}{2}}{j}
 \le \exp\!\big(D\log D+O(D)\big).
\end{equation}
Indeed, for each possible vertex count there are at most $\binom{D+1}{2}$ possible edges. Bounding the sum by $D$ times its largest term gives the second inequality. At $D=D_+$ this yields $m\le n^{2+o(1)}$. Each digit takes $w=O(D\log n)$ bits, so $\mathcal P_{D_+}<2^{mw}$ gives the desired bound. The comparison with mean separation and threshold tests follows from Corollary~\ref{cor:pcsharp}.
\end{proof}

Reconstruction takes polynomial time given $n$ and the exact digits. This running time excludes evaluation of the polynomial and the search for a clique in the recovered graph.

\needspace{12\baselineskip}
\subsection{Precision and the sharp degree for reconstruction}
An observation with at most $2^b$ values allows a deterministic decoder to recover at most $2^b n!$ labeled graphs up to isomorphism. Under the uniform null, reconstruction with probability $1-o(1)$ therefore requires
\begin{equation}\label{eq:bits}
 b\ge \binom n2-\log_2(n!)-o(1).
\end{equation}
The same bound holds for randomized decoders by averaging over their randomness.

\shortbreak
\begin{corollary}\label{cor:reconsharp}
For every fixed $\delta\in(0,2)$, no collection of invariant polynomials of degree at most $(2-\delta)\ell_n$ permits reconstruction up to isomorphism under $Q$ with probability bounded away from zero. Thus the leading constant $2$ in Theorem~\ref{th:general} is sharp for reconstruction.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:encoding}, the entire collection is determined by $\mathcal P_D$. At $D=\lfloor(2-\delta)\ell_n\rfloor$, \eqref{eq:types} gives $mw\le n^{2-\delta+o(1)}=o(n^2)$. The success probability is at most $2^{mw-N}n!=o(1)$.
\end{proof}

\paragraph{An encoding with $N+o(N)$ bits.}
Fix $D=D_+$ and write $\mathcal C_D=(N_{H_j})_{0\le j<m}$. Choose independent weights $a_j$ uniformly in $\{0,\ldots,2^{N+\lceil\log_2 n\rceil}-1\}$ and observe $\sum_j a_j N_{H_j}$. For two distinct count vectors, fix a coordinate where they differ and condition on all weights except the one at this coordinate. At most one value of the remaining weight makes the two sums equal, an event of probability at most $2^{-N}/n$. There are at most $2^N$ realizable vectors. Thus for each input the probability of a collision with \emph{any} different vector is at most $1/n$.

Averaging over $Q$ and $P^\star$ gives fixed weights for which the sum of the two collision probabilities is at most $2/n$. Decode by searching for a unique realizable vector, then apply Theorem~\ref{th:recover} as in the proof of Theorem~\ref{th:general}. The weighted sum uses at most $N+\lceil\log_2 n\rceil+w+\lceil\log_2 m\rceil=N+o(N)$ bits. The explicit encoding~\eqref{eq:scalar} has the advantage that decoding its digits is immediate.

\needspace{9\baselineskip}
\subsection{How often must the decoder change its answer?}
\shortbreak
\begin{proposition}\label{prop:oscillation}
Let $f$ be any graph polynomial of degree at most $D$, and let $\phi$ be a binary function on its range. If $\phi$ changes value $s$ times along the increasing list of distinct values of $f$, then
\[
 \big|\E_{P^\star}\phi(f)-\E_Q\phi(f)\big|\le sB_D.
\]
\end{proposition}
\begin{proof}
Write the values as $u_1<\cdots<u_r$. Then
\[
 \phi(f)=\phi(u_1)+\sum_{j=2}^{r}
    \big(\phi(u_j)-\phi(u_{j-1})\big)\1_{\{f\ge u_j\}} .
\]
Exactly $s$ differences are nonzero. Take the difference of expectations and use the definition of $B_D$ on each term.
\end{proof}
In particular, $D_+=o(D_*)$ for fixed $\ep$. By Corollary~\ref{cor:pcsharp}, $B_{D_+}\le n^{-\Omega(1)}$. Thus any decoder achieving constant advantage on a polynomial of degree at most $D_+$ must change its output at least $n^{\Omega(1)}$ times. In particular this holds for $\mathcal P_{D_+}$ with every ordering of the digits in~\eqref{eq:scalar}.

\needspace{6\baselineskip}
\section{Limits of arbitrary post-processing}\label{sec:limits}
We give the subgraph count bound used in Theorem~\ref{th:general} and restate Theorems~\ref{th:intro-full} and~\ref{th:intro-residues} for the two planting laws. Fix $0<\ep<1/2$ and set $\rho=n^{-1/2-\ep}$. Write $\cE=\binom{[n]}2$, $\X=\{-1,1\}^{\cE}$ and $N=|\cE|$. Let $X\sim Q$ have independent fair edge signs. For $S\subseteq[n]$, let $Y_S$ agree with $X$ except that all signs on $\binom S2$ are set to $+1$.

For the full output and residue bounds, take $Y=Y_S\sim P^\star$ with $S$ independent of $X$. Here $P^\star$ denotes either $P$ (independent membership with probability $\rho$) or $P_{\lfloor n\rho\rfloor}$ (a uniform set of $\lfloor n\rho\rfloor$ vertices). For any observation $F$ put
\[
 \Adv(F)=\TV(\Law(F(Y)),\Law(F(X))),\qquad E_n=\frac{n^{-2\ep}}{2\sqrt\pi}.
\]
The first bound allows even a deterministic planted set. Recall that $\mathcal C_D$ records the non-induced counts of all connected simple graphs with one to $D$ edges. The next two bounds require no invariance of the polynomial. Both use Lemma~\ref{lem:edge-reduction}, which shows that the edge count controls the acceptance gap once the contribution of characters on many vertices is $o(n^{-2\ep})$.

\shortbreak
\begin{theorem}[Exact subgraph counts]\label{th:countlower}
Uniformly for $1\le D\le \log n/(84\log\log n)$,
\[
 \sup_{\substack{S\subseteq[n]\\ |S|\le n^{1/2-\ep}}}
 \TV\big(\Law(\mathcal C_D(Y_S)),\Law(\mathcal C_D(X))\big)=o(1).
\]
The same conclusion holds when $S$ is independent of $X$ and each vertex belongs to $S$ independently with common probability at most $n^{-1/2-\ep}$.
\end{theorem}

\shortbreak
\begin{theorem}[Full output]\label{full}
There exists a constant $c_\ep>0$ such that the following holds. Let $F$ be a real polynomial of degree at most $d$ on $\X$ with $R=|F(\X)|$. If
\[
 (2/\ep)^d\left(1+\frac{\log R}{\log n}\right)\le c_\ep\log n ,
\]
then $\Adv(F)\le(1+o(1))E_n$. The number of edges attains this bound to leading order.
\end{theorem}

\shortbreak
\begin{theorem}[Residues]\label{mod}
Fix $0<\delta<2\ep$. Let $b=b(n)\ge1$ be an integer. If $F$ has degree at most $d$ and integer coefficients in the indicators $A_e=(1+X_e)/2$, then
\[
 d+b-1\le(2\ep-\delta)\log_2 n
 \quad\Longrightarrow\quad
 \Adv(F\bmod 2^b)\le(1+o(1)) E_n .
\]
If $F$ has integer coefficients in the signs $X_e$, it suffices that $b\le(2\ep-\delta)\log_2 n$, with no restriction on $d$.
\end{theorem}

\needspace{6\baselineskip}
\subsection{Total variation for invariant polynomials}\label{sec:tv}
For $D\le\log n/(84\log\log n)$, Proposition~\ref{prop:encoding} and Theorem~\ref{th:countlower} give $U_D=o(1)$. Even observing an arbitrary family of invariant polynomials of degree at most $D$ gives advantage $o(1)$, since their joint output is a function of $\mathcal C_D$ and taking a function cannot increase total variation. The proof of Theorem~\ref{th:countlower} in Appendix~\ref{sec:tvproof} uses the lattice structure of the counts.

\needspace{6\baselineskip}
\subsection{Finite ranges and bounded integer coefficients}\label{sec:range}
Theorem~\ref{full} also applies to a vector of polynomials of degree at most $d$ with $R$ joint values. Indeed, a linear functional is injective on the range whenever its coefficient vector avoids the finitely many hyperplanes orthogonal to differences of distinct values. Such a projection preserves both the degree bound and the optimal advantage.

\paragraph{Integer coefficients.}
Suppose $F$ has integer coefficients of magnitude at most $n^C$ for fixed $C>0$, either in the indicators $A_e=(1+X_e)/2$ or in the signs $X_e$. In either basis each monomial has magnitude at most one, so
\[
 R\le 1+2n^C\binom{N+d}{d}.
\]
The binomial coefficient counts all monomials of degree at most $d$ in $N$ variables. Since it is at most $(N+1)^d$, the left side of the hypothesis of Theorem~\ref{full} is $O((2/\ep)^d(1+C+d))$. Thus constant advantage for one such polynomial requires
\begin{equation}\label{integer}
 d\ \ge\ \frac{\log\log n-\log\log\log n-O_{\ep,C}(1)}{\log(2/\ep)} .
\end{equation}
Indeed, for $d=O_\ep(\log\log n)$ the extra factor $1+C+d$ costs at most $\log\log\log n+O_{\ep,C}(1)$ after taking logarithms. Larger degrees already satisfy~\eqref{integer}.

For every fixed $0<\eta<1$, the conclusion $\Adv(F)\le(1+o(1))E_n$ holds uniformly when
\[
 d\le (1-\eta)\frac{\log\log n}{\log(2/\ep)} .
\]
The unit-coefficient construction of Theorem~\ref{upper} gives an upper bound of order $\log^2 n$ in the indicator basis.

\needspace{6\baselineskip}
\subsection{Observing only the low bits}\label{sec:residue}
Theorem~\ref{mod} imposes no size restriction on the integer coefficients of $F$. A test of the lowest $b$ bits of $F$ is a function on $\Z/2^b\Z$. Its Fourier expansion therefore uses only the phases $\exp(2\pi\ii a F/2^b)$, $0\le a<2^b$. Appendix~\ref{sec:modproof} shows why successive differences reduce these phases to constants after at most $d+b-1$ steps for indicator coefficients or $b-1$ steps for sign coefficients.

\paragraph{Comparison with polynomial-time tests.}
Building on Hirahara and Shimizu~\cite{HS24}, Nagda and Raghavendra~\cite[Corollary~1.5 and Remark~1.6]{NR} show that under the planted clique hypothesis, edge counting is optimal to leading order among randomized polynomial-time tests in the independent-membership model. Their advantage for $\{-1,1\}$-valued tests is twice our acceptance gap. For $k=n\rho$ their bound in our convention is $(1+o(1))k^2/(2\sqrt{\pi}\,n)=(1+o(1))E_n$. Theorems~\ref{full} and~\ref{mod} give this bound unconditionally for the specified observations, even with unlimited decoding time.

\needspace{9\baselineskip}
\subsection{A common reduction to polynomial phases}\label{sec:phase-reduction}
We prove the same intermediate statement for Theorems~\ref{full} and~\ref{mod}. For each test $H$ of the observation, we may discard all Fourier characters meeting more than $t$ vertices at a cost of $o(n^{-2\ep})$ in its planted expectation. We first show why this suffices.

For an edge set $J\subseteq\cE$, let $v(J)$ be its number of incident vertices and $\chi_J(x)=\prod_{e\in J}x_e$. For $H\colon\X\to\mathbb C$ define the orthogonal projection
\[
 (\Pi_t H)(x)=\sum_{J:\,v(J)\le t}\widehat H(J)\chi_J(x),
 \qquad \widehat H(J)=\E_Q[H(X)\chi_J(X)] .
\]
The cutoff counts vertices, so a retained monomial may have up to $\binom t2$ edges. Norms in this subsection are under $Q$. Recall that $P_k$ is the law of $Y_S$ for a uniform $k$-set $S$ independent of $X$.

\shortbreak
\begin{lemma}[Reduction to the edge count]\label{lem:edge-reduction}
Let $H\colon\X\to[0,1]$. Suppose that for some $2\le t\le c\log n$, with $c>0$ sufficiently small in terms of $\ep$,
\[
 \sup_{0\le k\le 2n\rho}\left|\E_{P_k}(H-\Pi_t H)\right|=o(n^{-2\ep}).
\]
Then for either choice of $P^\star$, writing $Z=\sum_{e\in\cE}X_e$,
\[
 \E_{P^\star} H-\E_Q H=\rho^2\E_Q[H(X)Z]+o(n^{-2\ep}).
\]
Consequently the absolute acceptance gap is at most $(1+o(1))E_n$. The estimate is uniform over any family of tests for which the hypothesis holds uniformly.
\end{lemma}

\begin{proof}
Write $L_k=dP_k/dQ$ and $(a)_v=a(a-1)\cdots(a-v+1)$, with $(a)_0=1$. For $v=v(J)$,
\[
 \widehat L_k(J)=\E_{P_k}\chi_J=(k)_v/(n)_v,
\]
since every endpoint of $J$ must be planted for the conditional mean to be nonzero. The constant term is one and the terms on two vertices are precisely the single edges. For $k\le2n\rho$ and $2\le t\le c\log n$,
\begin{equation}\label{leading}
 \begin{aligned}
 \Pi_t L_k&=1+\alpha_k Z+R_k,\qquad \alpha_k=\frac{(k)_2}{(n)_2},\\
 \|R_k\|_2^2&\le \sum_{v=3}^t 2^{\binom v2}(4n^{-2\ep})^v=O(n^{-6\ep}).
 \end{aligned}
\end{equation}
Indeed, for a given $v$ there are at most $n^v2^{\binom v2}$ characters, each with coefficient at most $(2\rho)^v$. Successive terms in the sum have ratio $2^v\cdot4n^{-2\ep}=o(1)$ for our choice of $c$.

By self-adjointness of $\Pi_t$ and the hypothesis,
\[
 \E_{P_k} H=\E_Q[H\Pi_t L_k]+o(n^{-2\ep})
 =\E_Q H+\alpha_k\E_Q[HZ]+o(n^{-2\ep}),
\]
where $|\E_Q[HR_k]|\le\|R_k\|_2$. For $k=\lfloor n\rho\rfloor$, we have $\alpha_k=(1+o(1))\rho^2$ and $|\E_Q[HZ]|\le\sqrt N=O(n)$. For independent membership, average over $K=|S|$, using $\E\alpha_K=\rho^2$. The tail $K>2n\rho$ is negligible because it has probability $e^{-\Omega(n\rho)}$ and $|Z|\le N$. This proves the displayed identity for both alternatives.

Since $\E_Q Z=0$ and $0\le H\le1$, the largest possible value of $|\E_Q[HZ]|$ is $\E_Q|Z|/2$, attained by $\1_{\{Z\ge0\}}$. The central limit theorem and the bounded second moment of $Z/\sqrt N$ give $\E_Q|Z|/2\sim n/(2\sqrt\pi)$. Multiplication by $\rho^2$ yields the claimed bound.
\end{proof}

\paragraph{Applying the reduction.}
For the full observation take $H=h(F)$, where $h$ is any binary decision rule. Appendix~\ref{sec:full} verifies the hypothesis of Lemma~\ref{lem:edge-reduction} by averaging the phases $\exp(\ii sF)$ over real $s$. This includes the edge count $F=(N+Z)/2$ with $d=1$ and $R=N+1$. Taking $H=\1_{\{Z\ge0\}}$ therefore proves the attainment claim in Theorem~\ref{full}. For $H=h(F\bmod 2^b)$, Appendix~\ref{sec:modproof} verifies the same hypothesis for the modular Fourier expansion described in Section~\ref{sec:residue}.

\paragraph{Other fixed clique sizes.}
Let $K\asymp n\rho$. For integer coefficients bounded by $n^C$ and $d\le c_{\ep,C}\log\log n$ with $c_{\ep,C}>0$ sufficiently small, we still have $\TV(\Law_{P_K}(F),\Law_Q(F))=o(1)$. Apply Proposition~\ref{phase} and the fixed-$k$ estimate in the proof of Lemma~\ref{lem:edge-reduction} with $\ep/2$, since $K\le n^{1/2-\ep/2}$ for large $n$. The sharp normalization $E_n$ refers to the two planting laws specified at the start of this section.

\needspace{6\baselineskip}
\subsection{Open questions}
Does a single threshold require degree $(1-o(1))D_*$ for planted clique? Can an arbitrary decision rule on one invariant polynomial detect a clique strictly below the reconstruction degree $(2+o(1))\ell_n$? For polynomially bounded integer coefficients, what is the correct degree between the lower bound in~\eqref{integer} and the construction of Theorem~\ref{upper}? Finally, which conditions on the observation law can replace thinning in Theorem~\ref{th:match}? Section~\ref{sec:separation} rules out a criterion based solely on matching low moments.

\clearpage
\appendix

\needspace{6\baselineskip}
\section{Relative changes on the cube}\label{sec:relative}
Let $X$ be uniform on $\{-1,1\}^m$ and let $I$ be uniform on $[m]$, independently of $X$. Write $X^{\oplus I}$ for $X$ with its $I$th sign reversed. We prove Lemma~\ref{lem:jump}, which bounds the change of a polynomial across this random edge relative to its value at $X$. To control changes of sign we use the following theorem.

\shortbreak
\begin{theorem}[Average sensitivity, OpenAI~{\cite[Theorem~1]{GL}}]\label{th:sens}
If $p$ is a real polynomial of degree at most $d$ and $T=\1_{\{p\ge0\}}$, then $\Pr[T(X^{\oplus I})\ne T(X)]\le 8d/\sqrt m$.
\end{theorem}
The preprint uses $\operatorname{sgn}(0)=1$. We also apply this result to blocks by conditioning on two independent values per block and using a single bit to choose between them.

\shortbreak
\begin{lemma}[Relative changes]\label{lem:jump}
Let $p$ be a real polynomial of degree at most $d$ that is nowhere zero on $\{-1,1\}^m$. For every $0<\lambda<1$,
\[
 \Pr\big[|p(X^{\oplus I})-p(X)|\ge\lambda |p(X)|\big]
 \le C(d+1)m^{-1/6}\lambda^{-2},
\]
where $C$ is an absolute constant.
\end{lemma}

\needspace{6\baselineskip}
\subsection{A projection that detects growth in one direction}
We first work on $\{-1,1\}^k$ for $k\ge2$. For $h\ge0$ let $V_h$ be the span of the characters $x\mapsto\prod_{i\in F}x_i$ with $|F|\le h$. Put $j=\lfloor k/2\rfloor$. For a positive function $w$ let $Q_w$ be the orthogonal projection onto $\{wv:v\in V_j\}$ in the counting inner product. Write $Z_i$ for multiplication by the $i$th sign and $\tau=2^{-k}\operatorname{tr}$ for normalized trace. We will compare a lower bound on a single bias $\tau(Z_iQ_w)$ to an upper bound on the sum of their squares.

\paragraph{Growth forces a bias.}
Write $x^+,x^-$ for the endpoints of an $i$-edge with the indicated $i$th signs. Suppose $w(x^+)\ge(1+\lambda)w(x^-)$ on all but a fraction $e_i$ of the $i$-edges. Then
\begin{equation}\label{eq:bias}
 \tau(Z_iQ_w)\ge c\lambda/\sqrt{k}-2e_i .
\end{equation}
Indeed, the trace is nondecreasing when individual weights on the plus side increase. Let $E$ project onto the plus side and vary one plus row by a factor $e^t$. For the resulting projection $Q$ differentiation of $U(U^\top U)^{-1}U^\top$, with $U$ a full column rank matrix for the rescaled subspace, gives
\[
 Q'=(I-Q)P_x Q+QP_x(I-Q),\qquad
 \operatorname{tr}(EQ')=2\sum_{y:\,y_i=-1}|Q_{xy}|^2\ge0,
\]
with $P_x$ the point projection at that row. Now $Z_i=2E-I$ and the rank is fixed. Altering $r$ arbitrary rows changes the projection by rank at most $2r$ and operator norm at most one, since the subspaces have a common subspace of codimension at most $r$ in each. We can repair the exceptional plus rows at cost at most $2e_i$ in normalized trace, then lower all plus weights to equality.

At equality write $w(x^-)=w_0(x_{-i})$ and $w(x^+)=(1+\lambda)w_0(x_{-i})$. The subspace splits orthogonally into two pieces. The first is the full two-dimensional $i$-coordinate space tensored with $w_0V_{j-1}$ on the remaining cube. Its trace against $Z_i$ is zero. The second is the line $(1+\lambda,1)$ tensored with $w_0V_j\ominus w_0V_{j-1}$ on that cube. Its normalized contribution is
\[
 2^{-k}\binom{k-1}{j}\frac{(1+\lambda)^2-1}{(1+\lambda)^2+1}\ge c\lambda/\sqrt k .
\]
This proves \eqref{eq:bias}, and interchanging the two sides reverses the bias.

\paragraph{Low degree limits the simultaneous biases.}
If $w=|q|$ for a nowhere-zero degree-$d$ polynomial $q$, conjugating $Q_w$ by its sign gives the projection $Q$ onto $qV_j$, leaving all the biases unchanged. Both $qV_j$ and $V_j$ have dimension $\dim V_j$ and lie in $V_{j+d}$. If $P$ projects onto $V_j$, then
\[
 \sum_{i=1}^k\tau(Z_iQ_w)^2\le \tau((Q-P)^2)
 \le 2^{1-k}(\dim V_{j+d}-\dim V_j)\le C d/\sqrt{k}.
\]
The first inequality uses Bessel's inequality for the orthonormal matrices $Z_i$ and $\tau(Z_iP)=0$. The second follows by intersecting the two subspaces. The last uses the maximal binomial mass.

\needspace{6\baselineskip}
\subsection{Finding a common orientation}
\begin{proof}[Proof of Lemma~\ref{lem:jump}]
For $m<8$ the conclusion follows by enlarging $C$. Otherwise put $k=\lfloor m^{1/3}\rfloor$. Choose a uniform $k$-subset $K$ of coordinates, take a uniform base point $X$, and consider the subcube on $K$ through $X$. For each $i\in K$, declare the base edge active if its larger absolute value is at least $1+\lambda$ times its smaller one. Orient the coordinate toward the larger endpoint in this case. Let $a$ be the fraction of active coordinates. For an active $i$, let $e_i$ be the fraction of parallel edges in this subcube failing the same oriented growth inequality. Set $e_i=0$ for inactive coordinates.

The two possible oriented comparisons for a fixed $i$ are thresholds of degree at most $2d$ on the other $m-1$ variables, obtained by comparing the squares of the two endpoint values. Conditional on $i$ being chosen uniformly from $K$, the remaining directions are a uniform sample without replacement. Moving from the base edge to a uniform parallel edge rerandomizes these $k-1$ signs. For either comparison the probability that this changes the outcome is $O(d\sqrt{k/m})$.

To see this, partition the $m-1$ other coordinates uniformly into $l=\lfloor(m-1)/(k-1)\rfloor$ full blocks of size $k-1$ and leftover coordinates. Choose a uniform full block to rerandomize. This gives the required distribution of the other directions. Generate two independent assignments per full block, and independent signs on leftover coordinates. One independent selector bit per block chooses the assignment on that block. For fixed assignments the comparison polynomial has degree at most $2d$ in the selectors, because each input is affine in its selector. Flipping a uniform selector and averaging over the assignments realizes the stated rerandomization. The average sensitivity bound gives $16d/\sqrt l$.

A union bound over both orientations now gives
\[
 \E\left[k^{-1}\sum_{i\in K}e_i\right]\le Cd\sqrt{k/m}.
\]

Apply the two projection estimates to the restriction of $p$ to this subcube. Each active coordinate either has $e_i\ge c\lambda/(4\sqrt k)$ or contributes at least $c^2\lambda^2/(4k)$ to the sum of squared biases. Thus
\[
 \E a\le C\left(\frac{d}{\lambda^2\sqrt k}
 +\frac{dk}{\lambda\sqrt m}\right).
\]
A uniformly chosen base edge is a uniform cube edge. Except on sign changes, any relative jump in the lemma implies activity, since $1/(1-\lambda)\ge1+\lambda$. The sign changes themselves cost at most $8d/\sqrt m$. Substituting $k$ proves the claim.
\end{proof}

\needspace{6\baselineskip}
\section{How much mass can shared classes carry?}\label{sec:classes}
Fix $k\ge2$ and partition the vertex set into classes. Under the null the signs on $k$-edges are independent and uniform. We may add unused fair signs for missing edges. A monomial $\chi_F$ is \emph{transversal} if no two distinct vertices in $V(F)$ lie in the same class. One vertex may belong to several edges of $F$. We call $g$ transversal if all monomials with nonzero coefficients are transversal.

Fix $0<\xi<a<1$. Our goal is Lemma~\ref{lem:trunc}. For a transversal $g$ of degree at most $D$ with $\E g^2=1$, we approximate the density $g^2$ in total variation by a density whose marginal on every $j$ classes is at most $2n^{(a-\xi/2)j}$. This holds under the degree condition $\cIq\wk(D)\le(a-\xi)\log n$ for the number of classes specified in the lemma. We first control moments using $\alpha=1-1/k$ and $\wk(D)=D^\alpha/(k!)^{1/k}$ as in Section~\ref{sec:arrays}.

\shortbreak
\begin{lemma}[Moment on $j$ classes]\label{lem:moment}
Let $g$ be a transversal polynomial of degree at most $D$ on $j$ classes. For $2<s\le4$, write $\theta_s=1/2-1/s$. Then
\begin{equation}\label{eq:moment}
 \|g\|_s\le 3^{j/4}\exp\!\left(\theta_s L_s j\right)\|g\|_2,
 \qquad L_s=\frac{s\log(s-1)}{2(s-2)}\,\cIq\wk(D).
\end{equation}
Alternatively, the same inequality holds with $L_s=\cHq\wk(D)$ by elementary counting.
\end{lemma}

\begin{proof}
Group the monomials according to their hypergraph $F$ on the classes, writing $g=\sum_F g_F$. For each unordered set of $k$ distinct classes independently multiply all edge signs spanning these classes by a common fair sign $z_e$. The edge law is unchanged, and the new polynomial is
\[
 \sum_{F}\chi_F(z)g_F(X).
\]
For fixed $X$, the latter is a polynomial on $\ell=\binom jk$ bits of degree at most $D$. Its $L^s(z)$ norm is bounded by $\exp(\theta_s L_s j)(\sum_F g_F(X)^2)^{1/2}$. For the counting version this follows by Cauchy--Schwarz with $M_j(D)$ terms at $s=\infty$ and interpolation with $s=2$. The refined version follows from Lemma~\ref{lem:cube} below, since $D^\alpha\ell^{1/k}\le j\wk(D)$. Fewer than $k$ classes give only constants.

For fixed $F$, write $g_F$ as a sum over the assignments of one vertex to each nonisolated class in $F$, with coefficients $a_{\mathbf v}$. We claim
\[
 \E g_F^4\le 3^j\left(\sum_{\mathbf v}a_{\mathbf v}^2\right)^2.
\]
To survive the fourth-moment expansion every physical edge must occur an even number of times. At each nonisolated class, inspect one incident edge of $F$. The four vertices chosen at this class must form two equal pairs, possibly all equal. There are at most three pairings per class. Fix the pairings, take absolute values, and drop all other constraints. Each summation variable now occurs in exactly two of the four coefficient arrays. Sum it out by Cauchy--Schwarz, replacing each affected array by the square root of the sum of its squares over this variable. Repeating for all variables bounds the contraction by $\|a\|_2^4$. This proves the claim, including the constant case.

Finally, Minkowski in $L^{s/2}(X)$ gives
$\|(\sum_F g_F^2)^{1/2}\|_s\le(\sum_F\|g_F\|_s^2)^{1/2}\le3^{j/4}\|g\|_2$.
\end{proof}

One may use the counting version throughout, replacing $\cIq$ by $\cHq$ in Proposition~\ref{prop:main} and omitting Lemma~\ref{lem:cube}. This gives the same order of degree.

\needspace{9\baselineskip}
\subsection{A moment estimate close to exponent two}
\shortbreak
\begin{lemma}[Moments on the cube]\label{lem:cube}
If $u$ has degree at most $D$ on the uniform $\ell$-cube and $2<s\le4$, then
\[
 \log\frac{\|u\|_s}{\|u\|_2}\le
 \theta_s\,\frac{s\log(s-1)}{2(s-2)}\,\cIq D^\alpha\ell^{1/k}\qquad(u\ne0).
\]
\end{lemma}
\begin{proof}
Write $\mathcal L\chi_E=|E|\chi_E$ for the positive cube Laplacian. Its quadratic form is the sum over coordinates of the expected squared half-differences. The function $I$ is increasing and concave on $[0,1/2]$. Indeed, for $0<q<1/2$ put $z=2\sqrt{q(1-q)}$. Differentiation gives
\[
 I'(q)=2(1-2q)\operatorname{arctanh}(z)/z,\qquad
 I''(q)=4(z-\operatorname{arctanh}(z))/z^3.
\]
The assertions extend to the closed interval by continuity of $I$. We use the nonlinear logarithmic Sobolev inequality of Samorodnitsky~\cite[Theorem~1.2]{Sam}, also given in~\cite[Theorem~6]{PS} at $p=2$. For any nonnegative nonzero function $v$ it reads
\begin{equation}\label{eq:log}
 \frac{\Ent(v^2)}{\E v^2}\le
 \ell I\!\left(\frac{\langle v,\mathcal Lv\rangle}{\ell\E v^2}\right),
 \qquad \Ent(W)=\E[W\log W]-\E[W]\log\E[W].
\end{equation}
On a single bit this is equality by substituting the two values. The input to $I$ is at most $1/2$ by nonnegativity. For the product bound, sum the conditional one-bit entropies and use Jensen weighted by the conditional second moments. The entropy tensorization used here follows by induction from the conditional entropy identity and convexity of $\Ent$ (the log-sum inequality).

Take $q=D/\ell$. For $q\ge 1/2$ use $\|u\|_s\le 2^{\ell\theta_s}\|u\|_2$ and $\cIq\ge2^\alpha\log 2$. Constants are immediate. Suppose $0<q<1/2$ and put
\[
 u_p=\exp\!\left[\frac{I'(q)}4\log\frac{s-1}{p-1}\,\mathcal L\right]u,\qquad 2\le p\le s.
\]
For $v=|u_p|^{p/2}$, Cauchy--Schwarz on the integral of the scalar derivative between the endpoints of each edge yields
\[
 \langle |u_p|^{p-2}u_p,\mathcal L u_p\rangle
 \ge\frac{4(p-1)}{p^2}\langle v,\mathcal L v\rangle .
\]
Indeed, the squared change of $|x|^{p/2}$ on $[a,b]$ is bounded by $(b-a)(p^2/4)\int_a^b |x|^{p-2}\,dx$. Differentiating and applying \eqref{eq:log} and the tangent line to $I$ at $q$ gives
\[
 \frac{d}{dp}\log\|u_p\|_p
 =\frac{\Ent(v^2)}{p^2\E v^2}
 -\frac{I'(q)\langle |u_p|^{p-2}u_p,\mathcal L u_p\rangle}{4(p-1)\E v^2}
 \le\frac{\ell(I(q)-qI'(q))}{p^2}.
\]
Integrate. The initial norm is at most $\|u\|_2\exp(DI'(q)\log(s-1)/4)$ by the degree bound. Since $0\le qI'(q)\le I(q)$ and $\log(s-1)/4\ge\theta_s$, the total log cost is at most $\ell I(q)\log(s-1)/4\le\cIq D^\alpha\ell^{1/k}\log(s-1)/4$, as required.
\end{proof}

\needspace{6\baselineskip}
\subsection{Densities on all subsets of classes}
For a set $T$ of $b$ classes write $R_T$ for the internal edges of their union, including within-class edges. Denote the uniform law on those signs by $Q_T$. We will use the square of a normalized transversal polynomial $g$ as a density relative to $Q_T$. Its integral is one. We first trim a small amount of mass so that every marginal density has a pointwise bound.

\shortbreak
\begin{lemma}[Simultaneous truncation]\label{lem:trunc}
Assume the hypothesis of Proposition~\ref{prop:main} with $0<\xi<a$. Choose a fixed $2<s\le4$ with $L_s\le(a-3\xi/4)\log n$, possible since $s\log(s-1)/(2(s-2))\to1$ as $s\downarrow2$. Put
\[
 \lambda=s/2,\quad \beta=(\lambda-1)\xi/64,\quad b=\lceil n^\beta\rceil,\quad M=n^{a-\xi/2}.
\]
For every transversal polynomial $g$ of degree at most $D$ on the $b$ classes in $T$ with $\|g\|_2=1$, there is a probability density $d_T$ satisfying
\[
 \TVd(d_T Q_T,g^2 Q_T)\le n^{-\Omega_{a,\xi}(1)},\qquad
 \big\|\E_{Q_T}[d_T\mid X_{R_J}]\big\|_\infty\le2M^{|J|}
 \quad (\varnothing\ne J\subseteq T).
\]
All errors are uniform in the classes and coefficients.
\end{lemma}
\begin{proof}
For $J\subseteq T$ of size $j\ge1$, write
\[
 D_J=\E_{Q_T}[g^2\mid X_{R_J}].
\]
Expanding $g$ in characters on $R_T\setminus R_J$ gives by Parseval $D_J=\sum_E g_E^2$, where each coefficient polynomial $g_E$ on $R_J$ is transversal and $\sum_E\|g_E\|_2^2=1$. Thus Minkowski and Lemma~\ref{lem:moment} imply
\[
 \E_{Q_T}D_J^\lambda
 \le \left(\sum_E\|g_E\|_s^2\right)^\lambda
 \le 3^{js/4}\exp((\lambda-1)L_s j).
\]
Under the law with density $g^2$, the probability of $\{D_J>M^j\}$ therefore satisfies
\[
 \E_{Q_T}\big[D_J\1_{\{D_J>M^j\}}\big]
 \le 3^{js/4}n^{-(\lambda-1)\xi j/4}.
\]
The union bound over $\binom bj$ choices and all $j\ge1$ is $O(n^{-14\beta})$. Delete this union and renormalize $g^2$ by a factor at most two. Each exceptional event for $J$ is measurable on $R_J$, so its deletion leaves the entire $J$-marginal bounded by $2M^j$.
\end{proof}

Truncation is performed separately for each fixed polynomial. Later the polynomial will depend on signs outside $R_T$. We first replace those signs on a larger random set by an independent sample. This lets us use the density bounds with the polynomial held fixed.

\needspace{6\baselineskip}
\section{A mixture of changes on disjoint groups}\label{sec:mix}
Index the vertex classes by $[N]$. For $T\subseteq[N]$, let $R_T$ be the edges whose vertices all lie in the union of the classes in $T$. Write $Q$ for the product of fair signs on all edges and $Q_T$ for its marginal on $R_T$. For each $b$-subset $T$, let $d_T$ be a probability density relative to $Q_T$ satisfying the bound of Lemma~\ref{lem:trunc},
\[
 \big\|\E_{Q_T}[d_T\mid X_{R_J}]\big\|_\infty\le 2M^{|J|}
 \qquad(\varnothing\ne J\subseteq T).
\]
We prove that changing the law on one hidden group costs $O(b\sqrt{M/N})$ in total variation. For $l$ disjoint groups the bound grows by at most a factor of $l$, even when one group and its signs are revealed as in Corollary~\ref{cor:many}.

\shortbreak
\begin{lemma}[Hiding a random group]\label{lem:mix}
Suppose $b^2M/N=o(1)$. Choose a uniform $b$-subset $T$ of $[N]$. Given $T$, draw the signs on $R_T$ from $d_T Q_T$ and independently draw the remaining signs from their joint null law. The resulting law, after forgetting $T$, is at total variation distance $O(b\sqrt{M/N})$ from the uniform law. The same holds for the density $(1+d_T)/2$.
\end{lemma}
\begin{proof}
Let $\bar d=\E_T d_T$ be the mixture density extended to all signs, and let $T'$ be an independent copy. For $J=T\cap T'$, the shared signs are exactly $R_J$. Conditional on them the remaining inputs to the two densities are independent. Thus
\[
 \E_Q[d_Td_{T'}]\le
 \begin{cases}
 1,&J=\varnothing,\\
 2M^{|J|},&J\ne\varnothing,
 \end{cases}
\]
using one marginal bound and the unit mean of the other. A union bound gives $\Pr(|J|=j)\le\binom bj(b/N)^j$. Therefore
\[
 \E_Q(\bar d-1)^2
 =\E_{T,T'}\E_Q[d_Td_{T'}]-1
 \le 2\sum_{j=1}^b\binom bj(bM/N)^j=O(b^2 M/N).
\]
Apply Cauchy--Schwarz. Mixing with the uniform law can only reduce the distance.
\end{proof}

\shortbreak
\begin{corollary}\label{cor:many}
Under the hypotheses of Lemma~\ref{lem:mix}, choose $l$ disjoint $b$-subsets uniformly in order, with $lb\le N/2$. Independently draw the signs on each selected group with its corresponding mixture density $(1+d_T)/2$. Independently draw all remaining signs from the null. The joint law of the signs, after forgetting the selected groups, is within $O(lb\sqrt{M/N})$ of uniform. Fix an index or choose it independently of the experiment. Conditional on the corresponding group and its sampled signs, the same bound holds for the signs outside that group.
\end{corollary}
\begin{proof}
Compare the experiments with the first $i$ groups changed and with only the first $i-1$ changed. Given the identities and signs of the first $i-1$, the next group is uniform among subsets of the remaining classes and all its candidate signs are fresh. Apply Lemma~\ref{lem:mix} with at least $N/2$ classes left and sum the distances. For the conditional version put the revealed group first by exchangeability and run the comparison on the remaining classes. Edges between distinct groups are never redrawn.
\end{proof}

The estimate depends on the densities only through the marginal bound. In particular, it holds conditionally on any auxiliary data used to choose them, provided the candidate signs are still independent and uniform conditional on those data.

\needspace{14\baselineskip}
\section{Proof of the random restriction bound}\label{sec:assemble}
\begin{restate}{Proposition}{prop:main}
Fix $k\ge2$, $0<\xi<a<1$ and $p=n^{-a}$. Let $X$ have independent fair signs on a family of $k$-subsets of $[n]$, called edges. Independently include each vertex in $A$ with probability $p$, and let $R(A)$ consist of the edges contained in $A$. For a polynomial $f$, the restriction $r_{A,X}$ is the function of the internal signs $u$ given by
\[
 r_{A,X}(u)=f(y),\qquad
 y_e=\begin{cases}u_e,&e\in R(A),\\ X_e,&e\notin R(A).\end{cases}
\]
If $\cIq\wk(D)\le(a-\xi)\log n$, then
\[
 \sup_{\deg f\le D}\E_{A,X}
 \frac{\Var_u(r_{A,X}(u))}{\E_u[r_{A,X}(u)^2]}
 \le n^{-\Omega_{k,a,\xi}(1)} .
\]
Both inner moments use fresh independent fair signs, with $0/0=0$.
\end{restate}

\paragraph{Reduction and random partition.}
We first prove the bound for nowhere-zero $f$. For general $f$, add constants tending to zero that avoid the finitely many forbidden values. The ratios converge even for identically zero restrictions, where they stay zero. Bounded convergence then gives the claim. Set
\[
 b=\lceil n^\beta\rceil,\quad m=\lfloor b/(2p)\rfloor,\quad
 N=\lfloor n^{a-\xi/4}\rfloor,\quad l=\lfloor n^{\xi/32}\rfloor,\quad M=n^{a-\xi/2}.
\]
Here $\beta$ is from Lemma~\ref{lem:trunc}, so $0<\beta\le\xi/64$. These choices ensure $b\ll N\ll m$, $lb\le N/2$ and $lb\sqrt{M/N}=o(1)$. Assign each vertex independently to class $i$ with probability $p/b$ for each $i\in[m]$, leaving it unassigned otherwise. A uniform $b$-subset $T$ of $[m]$ gives a union $A$ with iid membership of probability $p$. Conditional on $A,T$, its vertex labels are independent uniform elements of $T$.

\needspace{6\baselineskip}
\subsection{A change of sampling law measures the variance}
For the union $A$ of the classes in $T$, set $R_T=R(A)$, let $Q_T$ be the uniform law on its signs, and write $r_T=r_{A,X}$. Let $g_T$ be the $L^2(Q_T)$ projection of $r_T$ onto the span of the transversal monomials, \emph{including the constant}. Conditional on $A,T$ and the outside signs, $r_T$ does not depend on the labels within $A$. A monomial has at most $kD$ endpoints. By a union bound on label collisions and orthogonality,
\begin{equation}\label{eq:discard}
 \E\frac{\|r_T-g_T\|_2^2}{\|r_T\|_2^2}\le\binom{kD}2/b=o(1).
\end{equation}
Let $\nu_T$ have density $r_T^2/\|r_T\|_2^2$ relative to $Q_T$ when $r_T\not\equiv0$, and set $\nu_T=Q_T$ otherwise. Define
\[
 J(u,v)=\frac{(u-v)^2}{u^2+v^2}\quad ((u,v)\ne(0,0)),\qquad J(0,0)=0,\qquad 0\le J\le2.
\]
For $U\sim Q_T$, $V\sim\nu_T$ independent, symmetry gives the exact identity
\begin{equation}\label{eq:square}
 \E J(r_T(U),r_T(V))
 =\frac{\E_{U,V\sim Q_T}[(r_T(U)-r_T(V))^2]}{2\|r_T\|_2^2}
 =\frac{\Var(r_T)}{\|r_T\|_2^2}.
\end{equation}
Here the expectation in the middle uses two independent uniform samples. This identity accounts even for assignments whose probability under the uniform law is extremely small.

\needspace{6\baselineskip}
\subsection{Making the sampling laws independent of the candidate signs}
Choose a uniform $N$-subset $K\subseteq[m]$, then choose $T$ uniformly in $K$ with $|T|=b$. Equivalently, choose $T$ first and add $N-b$ uniformly chosen other classes. Let $\widetilde X$ agree with $X$ outside $R_K$ and have independent fresh signs throughout $R_K$. For each $T\subseteq K$ of size $b$ construct $\widetilde r_T$ and $\widetilde g_T$ with $\widetilde X$ as the outside assignment. Given the classes, $K$ and $\widetilde X$, the true signs on $R_K$ are still independent and uniform.

We claim
\begin{equation}\label{eq:freeze}
 \E\TVd\left(\nu_T,\frac{\widetilde r_T^2}{\|\widetilde r_T\|_2^2}Q_T\right)
 \lesssim D\sqrt{N/m}=o(1).
\end{equation}
View $r_T$ as a polynomial vector in the outside signs with the $L^2(Q_T)$ inner product. It is nowhere zero. Two unit vectors $u,v$ in this space have squared densities at total variation distance at most $\|u-v\|_2$ by Cauchy--Schwarz, hence at most their angle. It suffices to control the expected angle between the two restrictions.

Fix the classes and $T$. Partition the other $m-b$ classes uniformly into $h_0=\lfloor(m-b)/(N-b)\rfloor$ groups $W_i$ of size $N-b$ and a remainder. The sets $R_{T\cup W_i}\setminus R_T$ are disjoint. Draw two independent uniform assignments on each of these edge sets and use one fair selector per set to choose its assignment. Flipping a uniform selector realizes exactly the joint law of the two restrictions, since $K\setminus T$ is uniform. A fixed linear functional of the vector is a polynomial of degree at most $D$ in selectors. Theorem~\ref{th:sens} bounds its sign-change probability by $8D/\sqrt{h_0}$. Averaging over an independent standard Gaussian functional gives the angle divided by $\pi$ and proves \eqref{eq:freeze}.

Apply \eqref{eq:discard} also to $\widetilde r_T$. Normalizing two vectors $u,v\ne0$ gives distance at most $2\|u-v\|_2/\|u\|_2$. Thus the replacement of $\widetilde r_T$ by $\widetilde g_T$ in the squared density costs $o(1)$ in expected total variation. If $\widetilde g_T=0$ use density one, an event of probability $o(1)$ by \eqref{eq:discard}. Apply Lemma~\ref{lem:trunc} to the normalized $\widetilde g_T$ for each candidate $T$. We obtain densities $d_T$ determined by the classes, $K$ and $\widetilde X$ alone, with
\begin{equation}\label{eq:tv}
 \E\TVd(\nu_T,d_T Q_T)=o(1).
\end{equation}
Only the average over a uniform candidate is needed here. The marginal bound holds for every candidate.

\needspace{6\baselineskip}
\subsection{The final experiment}
Condition on these same data. Choose $l$ disjoint $b$-subsets $T_1,\ldots,T_l$ of $K$ uniformly in order. On $R_{T_i}$ draw independent alternatives $U_i\sim Q_{T_i}$ and $V_i\sim d_{T_i}Q_{T_i}$ independently across $i$. Use independent fair selector bits to choose the assignments. The other signs inside $R_K$ are uniform, independently of these choices. Off $R_K$ keep $X=\widetilde X$.

Let $Z$ denote this array and $Z'$ the array with one uniformly selected bit flipped. Given the sampled alternatives and remaining signs, $f(Z)$ is a nowhere-zero polynomial of degree at most $D$ in $l$ selectors. Consequently
\begin{equation}\label{eq:final}
 \E J(f(Z),f(Z'))=o(1).
\end{equation}
Indeed Lemma~\ref{lem:jump} bounds the probability of a relative change $\eta\in(0,1)$ by $O((D+1)l^{-1/6}\eta^{-2})=o(1)$. On the complementary event $J\le\eta^2$. Taking $\eta=l^{-1/24}$ gives $O((D+1)l^{-1/12})$.

\needspace{6\baselineskip}
\subsection{Returning to the original restriction}
By exchangeability take the flipped group to be $T_1=T$. Conditional on $T$ and the data used to construct the densities, the other selected groups, averaged over their identities and bits, give a law on $R_K\setminus R_T$ at total variation distance $o(1)$ from independent uniform signs by Corollary~\ref{cor:many}. Their law is independent of $(U_1,V_1)$ under this conditioning. Since $J$ is symmetric and bounded by two, we can replace the signs outside the flipped group inside $R_K$ by fresh uniform signs at cost $o(1)$ in \eqref{eq:final}.

After this replacement, the outside signs have exactly the joint law with $\widetilde X$ used in \eqref{eq:tv}. We can therefore replace $V_1$ by an independent draw from $\nu_T$ given the actual outside signs, at another $o(1)$ cost. Equation~\eqref{eq:square} now identifies the expectation in \eqref{eq:final}, up to $o(1)$, with
\[
 \E_{A,X}\frac{\Var(r_T)}{\|r_T\|_2^2}.
\]
All errors decay polynomially. In order, the projection, freezing, truncation, mixture and selector errors are bounded up to constants by
\[
 D/\sqrt b,\quad D\sqrt{N/m},\quad n^{-14\beta},\quad lb\sqrt{M/N},\quad (D+1)l^{-1/12}.
\]
Each bound is uniform over $f$. This proves Proposition~\ref{prop:main}. \hfill$\square$

\needspace{14\baselineskip}
\section{A construction in the indicator basis}\label{sec:unitproof}
\begin{restate}{Theorem}{upper}
Fix $0<\ep<1/2$ and set $\rho=n^{-1/2-\ep}$, $L=\log_2 n$. Write $H_2$ for binary entropy in bits and $C_*=\max_{0<q\le1/2}H_2(q)/\sqrt q$. For the indicators $x_e=(1+X_e)/2$, there is a polynomial with coefficients in $\{-1,0,1\}$ of degree at most
\[
 \frac{8\ep^2}{C_*^2}L^2+
 \frac{8\ep}{C_*^2}L\log_2 L+O_\ep(L)
\]
whose threshold distinguishes $Q$ from either $P$ or $P_{\lfloor n\rho\rfloor}$ with both errors $o(1)$.
\end{restate}

Write $x_I=\prod_{e\in I}x_e$. We first construct a homogeneous polynomial of signs on half the vertices. We use the other half to remove the large coefficients created by the change to indicators.

\paragraph{Pattern size.}
Let $q$ attain the maximum defining $C_*$ and write $H=H_2(q)$, $h=H'_2(q)$ and $a=2\ep L$. The maximum is interior since the objective tends to zero at zero and has negative derivative at $1/2$. In particular $qh=H/2$. Set
\[
 t_0=2a/H,\qquad t=\lceil t_0\rceil,\qquad J=\binom t2,\qquad
 D=\left\lceil q t_0^2/2+(t_0/h)\log_2 L+C_0 L\right\rceil .
\]
Here $C_0$ is a sufficiently large constant depending only on $\ep$. We have $q t_0^2/2=8\ep^2 L^2/C_*^2$ and $t_0/h=8\ep L/C_*^2$.

Call a $D$-edge pattern on a given $t$-set good if every set of $j\ge1$ vertices meets $(p\pm t^{-1/4})M_j$ edges, where $p=D/J$ and $M_j=J-\binom{t-j}2$. In particular it has no isolates. The number $N$ of good patterns on this set satisfies $N\sim\binom JD$. Indeed in $G(t,p)$ the failure probability is at most $\sum_{j=1}^t\binom tj 2\exp(-2t^{-1/2}M_j)=o(t^{-1})$ by Hoeffding, since $M_j\ge j(t-1)/2$. Conditioning on exactly $D$ edges costs $O(t)$ by Stirling as $p\to q$.

On $m=\lfloor n/2\rfloor$ main vertices take $F$ to be the sum of $\chi_G$ over all good patterns on all $t$-sets. Each edge set appears once. In this section let $k$ denote the number of planted vertices in this half and let $k_0=\lfloor m\rho\rfloor$. With probability tending to one, $|k-k_0|\le k_0^{3/4}$ under either planting law by the binomial or hypergeometric variance bound. Conditional on the planted set the mean is $\mu_k=N\binom kt\sim\mu_{k_0}$ uniformly in this interval. Under $Q$ the mean is zero and the variance is $N\binom mt$.

\paragraph{The null variance.}
We need $R_k=\binom mt/(N\binom kt^2)=o(1)$. Taylor expansion around $q$ and Stirling give
\[
 \begin{aligned}
 \log_2 N
 &=HJ+h(D-qJ)+O_\ep(\log^2 L)\\
 &=a t +t_0\log_2 L+hC_0L+O_\ep(L)+O_{\ep,C_0}(\log^2 L).
 \end{aligned}
\]
In the first line the asymptotic threshold for $L$ may depend on the fixed $C_0$. The linear error in the second line is independent of $C_0$. Also $\log_2(m/k^2)=a+O(1)$ and $\log_2(t!)=t_0\log_2 L+O_\ep(L)$. Thus
$\log_2 R_k=t\log_2(m/k^2)+\log_2(t!)-\log_2 N+o(1)$ tends to $-\infty$ for large enough $C_0$.

\paragraph{The planted variance.}
After planting, a pattern contributes a character on its surviving edges. For a covariance to be nonzero, both residual edge sets must be identical and nonempty. Since good patterns have no isolates, this determines a common set of $j\ge1$ outside vertices. Put $s=t-j$. The contribution for this $j$ to the conditional variance divided by $\mu_k^2$ is at most
\begin{equation}\label{cov}
 \binom{m-k}j
 \left(\frac{\binom ks}{\binom kt}\right)^2
 \times\Pr[\text{agreement on the residual edges}],
\end{equation}
using the maximum probability over the two vertex sets with the given outside set and independent uniform good patterns.

If $s\le a$, fixing the first pattern leaves at most $2^{\binom s2}$ possibilities for the second. Bound the probability by $2^{\binom s2}/N$. Since $\binom{m-k}{t-s}/\binom mt\le(t/(m-t))^s$, the resulting bound is
\[
 R_k\left(\frac{tk^2}{m-t}\right)^s 2^{\binom s2}.
\]
The $s=0$ term is at most $R_k$, and for $1\le s\le a$ the multiplier is $2^{-\Omega(as)}$. If $s>a$, draw the second pattern first under independent sampling at density $p$. To match a good first pattern it must agree on all $M_j$ edge decisions meeting the outside vertices. A missing required endpoint makes agreement impossible. Otherwise goodness gives a probability at most $2^{-(H-o(1))M_j}$. Conditioning on a good $D$-edge pattern costs $O(t)$. The combinatorial factor in \eqref{cov} is at most $(mt^2/(k-t)^2)^j=2^{(a+O(\log t))j}$. Since $M_j=j(t+s-1)/2$, $Ht/2=a+O(1)$ and $s>a$, the sum over this range is $o(1)$. Chebyshev now gives separation with a gap of order $\mu_{k_0}$ between typical values.

\paragraph{Rounding the coefficients.}
Expand $F=\sum_I c_I x_I$ in indicator monomials on the main graph. Set $B=\sum_I |c_I|\le\binom mt N\,3^D=2^{O_\ep(L^2)}$. In the auxiliary half take its $m'$ possible edges and let $Z$ be their observed count. For each $I$ and each $s'$-set $J'$ of auxiliary edges, independently give the monomial $x_I x_{J'}$ coefficient $\operatorname{sgn}(c_I)$ with probability $|c_I|/B$ and zero otherwise. Here $s'=\lceil C_1 L\rceil$ for a large constant $C_1$. All monomials are distinct.

Conditional on the graph the resulting polynomial has mean $\binom Z{s'}F/B$ and variance at most $\binom Z{s'}$. Under either law, $|Z-m'/2|\le n\log n$ with probability tending to one, by the null variance and the $O(n^{1-2\ep})$ forced edges on typical sizes. Hence $\binom Z{s'}\sim H_0=\binom{\lfloor m'/2\rfloor}{s'}$ there. Choose $C_1$ so $H_0/B^2\to\infty$. After scaling by $B/H_0$ the random rounding error is $o_{\Pr}(1)$ and the mean is $(1+o(1))F$ on this event. Threshold at $H_0\mu_{k_0}/(2B)$ in the original units. The sum of the null error and the two planted errors averages to $o(1)$ over the rounding. Thus one deterministic choice works under both planting laws. The overhead is $s'=O_\ep(L)$, as claimed.\hfill$\square$

\needspace{12\baselineskip}
\section{Reconstruction from exact counts}\label{sec:reconstruction}

Let $\mathcal C_D(G)$ record the number of copies in $G$ of each connected graph with one to $D$ edges. We count each edge set once and allow additional edges between the same vertices. We prove the reconstruction assertion of Theorem~\ref{th:general}. We also show in Corollary~\ref{cor:deck} that the multiset of induced subgraphs on $(2+o(1))\sqrt{2\log_2 n}$ vertices suffices under the same laws.

\shortbreak
\begin{theorem}[Reconstruction]\label{th:recover}
Put $L=\log n$, $a=\log\log n$ and
\[
 s=\left\lceil(1+a^{-1/2})L/a\right\rceil,
 \qquad D_+=2s+10=(2+o(1))\frac{\log n}{\log\log n}.
\]
With probability $1-o(1)$, the vector $\mathcal C_{D_+}$ determines the graph up to isomorphism among all $n$-vertex graphs. Fix $0<\ep<1/2$ and let $\rho=n^{-1/2-\ep}$. This holds under $Q=G(n,1/2)$, under $P$ with independent membership probability $\rho$, and under $P_K$ with $K\asymp n\rho$. A deterministic decoder runs in polynomial time given $n$ and the exact counts.
\end{theorem}

The decoder builds a basis of functions on the vertices from rooted subgraph statistics. A second statistic assigns distinct integer tags to the vertices. Three matrices of invariant polynomials then recover the adjacency matrix up to a permutation.

We prove the result uniformly for an arbitrary fixed set $U$ of at most $n^{1/2-\kappa}$ vertices, $0<\kappa<1/2$ fixed, with arbitrary prescribed signs on $\binom U2$ and independent fair signs elsewhere. Take $U=\varnothing$ for the null. Under planting, condition on $U=S$ and take $\kappa=\ep/2$. Then $|S|\le n^{1/2-\ep/2}$ with high probability under $P$ and deterministically for large $n$ under $P_K$.

\needspace{6\baselineskip}
\subsection{Three matrices suffice}
Let $A$ be the ordinary adjacency matrix. Suppose $Z=Z(A)$ is an $n\times M$ matrix of polynomials of degree at most $s$ and $z=z(A)$ an $n$-vector of polynomials of degree at most ten. Assume both are equivariant, meaning that for each permutation matrix $P$,
\[
 Z(PAP^\top)=PZ(A),\qquad z(PAP^\top)=Pz(A).
\] By Proposition~\ref{prop:encoding}, the count vector determines the three matrices
\begin{equation}\label{eq:recgrams}
 Z^\top Z,\qquad Z^\top A Z,\qquad Z^\top\operatorname{diag}(z)Z .
\end{equation}
Indeed their entries are invariant polynomials of degree at most $2s+10$. If $Z$ has full row rank, choose $n$ independent columns using the first matrix and denote the corresponding square block of $Z$ by $H$. Left multiplication of the corresponding blocks of the other matrices by $(H^\top H)^{-1}$ gives
\[
 H^{-1}AH,\qquad H^{-1}\operatorname{diag}(z)H.
\]
If the entries of $z$ are distinct, an eigenbasis of the second matrix has the form $H^{-1}P\Lambda$ for a permutation matrix $P$ and an invertible diagonal matrix $\Lambda$. In this basis the first matrix becomes $\Lambda^{-1}P^\top A P\Lambda$. Its zero pattern recovers the graph. The rank and distinctness conditions can be checked from \eqref{eq:recgrams}, so the conclusion holds for every graph with the same counts.

\needspace{6\baselineskip}
\subsection{Distinguishing the vertices}
For $0\le j\le9$ let $z_j(i)=\sum_{u\sim i}\deg(u)^j$ and set $z=\sum_{j=0}^9 n^{11j}z_j$. Each digit is an integer below $n^{11}$. To compare $i\ne i'$, expose their mutual edge, the graph off the pair, their edges to $U\setminus\{i,i'\}$, and for each $u\notin U\cup\{i,i'\}$ the number of its edges to the pair. Call such a vertex split if that number is one. The degrees of all vertices off the pair are known. The choices of side for split vertices are independent fair signs.

Except with probability $o(n^{-2})$, there are ten distinct degree classes of split vertices having at least $\sqrt n/\log n$ members each. Indeed, except with this error there are at least $n/3$ split vertices, and degrees outside $U\cup\{i,i'\}$ lie in an interval of width $O(\sqrt{n\log n})$, by binomial tails. No degree occurs more than $C\sqrt n$ times among these vertices for sufficiently large $C$, except with probability $e^{-\Omega(\sqrt n)}$. To see this, divide the vertices outside $U\cup\{i,i'\}$ into two nearly equal halves and condition on all edges except those between the halves. Within either half the degrees are independent translates of binomials of maximum point mass $O(n^{-1/2})$. Apply a Chernoff bound and sum over degrees and halves. The small classes together hold $o(n)$ split vertices, and nine large classes hold only $O(\sqrt n)$.

Select ten large classes from the original exposure and reveal all other split signs. Agreement of the tags forces equality of the two degrees by the digit $z_0$, so the mutual edge cancels in every difference. We use this implication without conditioning on equal degrees. Thus equality of the ten digits requires the ten remaining sign sums to take prescribed values, by invertibility of the Vandermonde matrix on their degrees. Independence and the binomial point mass bound give conditional probability $O(n^{-5/2}\log^5 n)$. A union bound proves that all tags are distinct with high probability.

\needspace{6\baselineskip}
\subsection{A supply of rooted patterns}
Put $\lambda=\min(\kappa,1/6)$ and $g=\lceil3/\lambda\rceil$. For
\[
 v=\left\lfloor s/(\log s)^2\right\rfloor,\qquad M=\left\lceil n^{1+1/(2\sqrt a)}\right\rceil,
\]
we can choose $M$ simple graphs on $v$ vertices with $s$ edges, each given a single root, with the following properties.
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item Deleting at most $g$ vertices from any chosen graph leaves it connected.
\item If two embeddings of chosen graphs onto the same vertex set agree on all edges except possibly those internal to a set of at most $g$ vertices, they are the same graph with identical embeddings. Here the comparison of edges ignores the roots.
\end{enumerate}

To prove this, first draw a labeled graph from $G(v,p)$ with $J=\binom v2$ and $p=s/J$. Then $pv\asymp(\log v)^2$ and $p=o(1)$. A failure of the first property has probability at most
\[
 (g+1)v^g\sum_{u=1}^{\lfloor v/2\rfloor}\binom vu \exp(-pu(v-g-u))
 \le \exp(-\Omega((\log v)^2)),
\]
by choosing the deleted vertices and a smaller side of a cut.

For the second property within one graph, a permutation moving $u\ge2$ vertices moves at least $u(v-2)/2$ unordered pairs, since at most $u/2$ pairs among the moved vertices are fixed. For a fixed exceptional set of at most $g$ vertices, discard the comparisons of pairs with their images whose starting pair is internal to the set. At least $u(v-2)/2-\binom g2$ nontrivial comparisons remain. Along the cycles of the permutation on unordered pairs, greedily selecting a comparison removes at most three comparisons sharing either of its pairs, including itself. Thus at least $cuv$ comparisons can be made on disjoint pairs of edge variables for an absolute $c>0$ and all large $v$. They all agree with probability at most $(1-2p(1-p))^{cuv}$. Summing over the at most $v^u$ permutations, all $u$, and at most $(g+1)v^g$ exceptional sets gives $\exp(-\Omega((\log v)^2))$.

Conditioning on exactly $s$ edges costs only $O(\sqrt s)$ by Stirling's formula. Hence $(1-o(1))\binom Js$ labeled graphs pass both tests. Choose one, discard all graphs differing from any relabeling of it only inside a set of size at most $g$, and repeat. Each step costs at most $v!(g+1)v^g2^{\binom g2}$ graphs. The log of the resulting family size is at least
\[
 \log\binom Js-\log(v!)-O_g(\log v)
 \ge s(\log s-4\log\log s-O(1))
 = L+(1+o(1))L/\sqrt a .
\]
Here $\log s=a-\log a+o(1)$ and $\log a=o(\sqrt a)$. This suffices for $M$ patterns. Choose a root in each.

\needspace{6\baselineskip}
\subsection{Full row rank}
For an observed sign array $X$ and a chosen pattern $F$ with root $r_F$, use the column
\[
 Z_{iF}=\frac{1}{\sqrt{N_v}}
 \sum_{\substack{\phi:V(F)\hookrightarrow[n]\\\phi(r_F)=i}}
 \prod_{e\in E(F)}X_{\phi(e)},\qquad N_v=(n-1)_{v-1},
\]
where $(x)_j$ is the falling factorial. We use the normalization only in the proof. Set $B=ZZ^\top/M-I$ and $m=2\lceil 4\sqrt a\rceil$. We will show
\begin{equation}\label{eq:rectrace}
 \E\operatorname{tr}(B^m)
 \le \exp(O(m\log m))\,n(n/M)^{m/2}+n^{-3+o(1)}=o(1).
\end{equation}
Indeed $(m/2)\log(M/n)\ge2L$ and $m\log m=o(L)$. Rank deficiency forces an eigenvalue $-1$ of $B$, so the even moment bound will suffice.

Expand the trace cyclically over $i_1,\ldots,i_m$ with $i_{m+1}=i_1$. Factor $\ell$ selects a pattern $F_\ell$ and two embeddings rooted at $i_\ell$ and $i_{\ell+1}$, with normalization $(MN_v)^{-1}$. When the roots agree, the $MN_v$ choices with identical embeddings each contribute one before normalization. When they differ there is no such choice. Thus subtracting the identity removes precisely the choices with identical embeddings within a factor. Independence makes a term vanish unless every edge outside $\binom U2$ occurs evenly. We bound the remaining expectations in absolute value by one.

\paragraph{Canceling pairs.}
Among the $2m$ copies cancel pairs with identical patterns and embeddings until none remain. Write $2j$ for the number left. Parity off $\binom U2$ is unchanged. In these remaining copies mark a vertex label if it lies in $U$ or occurs at least three times. Every unmarked label occurs exactly twice, since an incident edge must occur again.

Each remaining copy has more than $g$ marked vertices. Otherwise deleting its marked vertices leaves a connected graph on at least two vertices. Adjacent unmarked vertices must have the same second copy by edge parity. Thus a single partner contains all the unmarked vertices of this copy. The connectivity condition implies minimum degree at least $g+1$, so every marked vertex in the copy has an unmarked neighbor and must also occur in the partner. The two copies now occupy the same vertex set. Each unmarked label occurs in just these two copies, so parity forces all its incident edges to agree in both directions. The second property of the family forces identical patterns and embeddings, a contradiction.

\paragraph{Residual labels.}
Partition the $2jv$ remaining vertex slots by equality of their labels and specify which classes lie in $U$. This costs at most $(4jv)^{2jv}$ choices for $j>0$. A class of multiplicity $d$ outside $U$ has at most $n$ choices. Compared with $n^{d/2}$ this saves an exponent $d/2-1\ge d/6$ if $d\ge3$. A class inside $U$ has at most $n^{1/2-\kappa}$ choices, saving $d/2-(1/2-\kappa)\ge\kappa d$. There are at least $2jg$ marked slots. Thus the number of assignments is bounded by
\[
 (4jv)^{2jv}n^{jv-2jg\lambda}
\]
with value one for $j=0$. Allowing already assigned roots to be assigned again only increases the bound.

\paragraph{The cyclic incidence count.}
Let $h$ be the number of distinct patterns and $r$ the number of distinct root labels in the full expansion. The bipartite walk $i_1,F_1,i_2,F_2,\ldots,i_m,F_m,i_1$ is connected. Each canceled pair has the same root and pattern, so it accounts for at most one distinct incidence. Each remaining copy also uses at most one. It follows that
\[
 r+h\le(m-j)+2j+1=m+j+1.
\]
For $j=0$ each pattern must occur in at least two factors, since the two copies of any single factor are distinct. Thus $h\le m/2$ in this case.

There are $\exp(O(m\log m))$ choices for the cancellation scheme and the equality patterns of roots and graph indices. Fix them. Assign roots and patterns in at most $n^r M^h$ ways and choose one embedding per canceled pair in at most $N_v^{m-j}$ ways. Multiplying by the residual bound and normalizing yields at most
\[
 \frac{n^rM^h N_v^{m-j}(4jv)^{2jv}n^{jv-2jg\lambda}}{(MN_v)^m}
 \le(1+o(1))(4jv)^{2jv}n^{1+2j-2jg\lambda}(n/M)^{m-h}.
\]
Here $N_v^m=(1+o(1))n^{m(v-1)}$ since $mv^2=o(n)$. For $j=0$ this gives the first term in \eqref{eq:rectrace}. For $j\ge1$ use $g\lambda\ge3$, $h\le m$, $M\ge n$, and $(4jv)^{2jv}=n^{o(j)}$ uniformly since $v\log(mv)=o(L)$. Summing $n^{1-4j+o(j)}$ over $j\ge1$ and including the $\exp(O(m\log m))$ choices proves \eqref{eq:rectrace}.

\needspace{6\baselineskip}
\subsection{Implementing the decoder}
Use all unnormalized rooted connected signed counts with one to $s$ edges as columns, so there is no need to find the packed family. These columns contain the family up to scaling, hence have full row rank with high probability. Enumerate the patterns by edge lists on at most $D_++1$ labels and test equivalence by permutations. To form \eqref{eq:recgrams}, expand the signs as $2A_{ij}-1$ and enumerate partitions of the $O(D_+)$ vertex slots in each product, respecting injectivity within copies. Evaluate disconnected injective counts once per type by the component recursion in Proposition~\ref{prop:encoding}. All the lists of patterns, products, relabelings and partitions have size $D_+^{O(D_+)}=n^{O(1)}$.

Each unnormalized matrix entry has $O(D_+\log n)$ bits by the embedding count and the tag bound. The same bound covers intermediate counts and sums over partitions. Select columns by exact elimination. Minors of order at most $n$ have $O(n(D_+\log n+\log n))$ bits by Hadamard's inequality. After clearing a common determinant, the conjugated matrices also have polynomial bit length. The integer tags lie in $[0,n^{110})$, so even testing each integer in this range for being an eigenvalue, followed by rational elimination for its eigenvector, takes polynomial time. Report failure if rank or distinctness fails. This proves Theorem~\ref{th:recover} given the counts. \hfill$\square$

\needspace{12\baselineskip}
\subsection{A consequence for vertex decks}
The $d$-deck is the multiset of induced $d$-vertex subgraphs up to isomorphism. Demidovich, Panichkin and Zhukovskii~\cite{DPZ} consider this reconstruction problem for random graphs. The same matrix argument gives a bound in terms of vertices.

\shortbreak
\begin{corollary}\label{cor:deck}
Under each law of Theorem~\ref{th:recover}, a deck of order $(2+o(1))\sqrt{2\log_2 n}$ suffices for reconstruction with probability $1-o(1)$.
\end{corollary}
\begin{proof}
Take rooted patterns on $v=\lceil(1+a^{-1/2})\sqrt{2\log_2 n}\rceil$ vertices, with no edge budget, and use $G(v,1/2)$ in the pattern construction. The cut and permutation bounds still give failure probability $o(1)$, now without conditioning on edge count. Packing yields at least $2^{\binom v2}/(2v!(g+1)v^g2^{\binom g2})$ patterns. The logarithm of this lower bound is $L+(2+o(1))L/\sqrt a$, enough for $M$. The rank argument uses only the two pattern properties, their common vertex count and $v\log(mv)=o(L)$, so it applies unchanged. Each entry in~\eqref{eq:recgrams} is a sum over tuples using at most $2v+9$ vertices. In the third matrix the patterns share a root $i$. Expand $\deg(u)^j$ as a sum over ordered $j$-tuples of neighbors of $u$, allowing repetitions. The tag adds $u\sim i$ and at most $j\le9$ neighbors, so the total is at most $2v-1+10$. On every card use the original weights $n^{11j}$. For each $h$, sum the terms using exactly $h$ distinct vertices over all cards of the $d$-deck, with $d=2v+9$. Divide by $\binom{n-h}{d-h}$, the multiplicity of each such tuple, and sum over $h$. This recovers the three matrices, so the same diagonalization recovers the graph.
\end{proof}

\needspace{14\baselineskip}
\section{Proof of the total variation bound for subgraph counts}\label{sec:tvproof}
\begin{restate}{Theorem}{th:countlower}
Fix $0<\ep<1/2$. Let $X$ have independent fair edge signs, and let $Y_S$ be obtained by forcing all edges inside $S$ to be present. Write $\mathcal C_D$ for the vector of connected non-induced subgraph counts through $D$ edges. Uniformly for $1\le D\le\log n/(84\log\log n)$,
\[
 \sup_{|S|\le n^{1/2-\ep}}
 \TV\big(\Law(\mathcal C_D(Y_S)),\Law(\mathcal C_D(X))\big)=o(1).
\]
The same conclusion holds if $S$ is independent of $X$ and includes each vertex independently with a common probability at most $n^{-1/2-\ep}$.
\end{restate}

A test of exact counts can oscillate at the lattice spacing. Lemma~\ref{th:smooth} replaces any such test by a smooth function of normalized signed counts, with error in expectation at most $e^{-4\log^2 n}$ simultaneously for all $|S|\le\sqrt n$. To prove it, Lemma~\ref{tv:high} controls the characteristic function away from the origin. We then couple the signed counts under planting and under the null. The coupling leaves a small random error and a deterministic shift. For small fixed $\ep$ a supremum bound on the gradient is too costly, so we use discrete integration by parts to control the \emph{expected} gradient.

The smoothing argument develops the Fourier decoupling method of Sah, Sawhney and Zhu~\cite[Sections 2 and 5]{SSZ} for joint local limits of fixed families of subgraph counts. To handle a growing family and forced edges, we use a triangular description of the lattice, choose a separate exceptional event for each frequency region, and take high moments only in selected signs. The cost of those moments depends on the number of vertices incident to the selected signs.

\needspace{6\baselineskip}
\subsection{Coordinates and quantitative bounds}

Let $\mathcal H$ be the connected graph types with $1$ to $D$ edges. Write $v_H,e_H$ for their orders and sizes. For an edge set $F$ put $\chi_F(x)=\prod_{e\in F}x_e$, and set
\[
 \gamma_H=\sum_{F\cong H}\chi_F,\qquad
 d_H=2^{e_H},\quad \sigma_H=n^{v_H/2},\qquad T_H=\gamma_H/\sigma_H .
\]
Each edge set occurs once. In particular $\|T_H(X)\|_2\le1$.

Order the types by increasing $v_H$, then increasing $e_H$, breaking ties arbitrarily. Expanding each sign as twice an indicator minus one gives $\gamma_H=d_H N_H$ plus a function of earlier counts, where $N_H$ denotes the ordinary non-induced unlabeled count. Indeed proper subgraphs without isolates have fewer vertices or fewer edges, and a disconnected count is obtained by multiplying its component counts, subtracting all identifications and dividing by the product of factorials of component multiplicities. Identifications reduce the vertex count. Thus $\gamma=(\gamma_H)$ and $\mathcal C_D$ determine one another.

Let $\mathcal Z$ be the finite support of $\gamma(X)$. For fixed earlier coordinates, the possible next coordinates lie in one translate of $d_H\mathbb Z$.

For $D$ in the range of Theorem~\ref{th:countlower}, set
\begin{equation}\label{tv:scales}
  R=\exp\big(\sqrt{\log n}+D\log\log n\big),\qquad
  W=R^{18},\quad M=r+1 ,
\end{equation}
where $r=|\mathcal H|$. The parameter $R$ accounts for all losses that grow with $D$. In particular, $n\ge R^{75}$ for all sufficiently large $n$. Uniformly in this range,
\[
  2^{O(D)}(\log n)^{O(1)}=R^{o(1)},\qquad
  (C D)^{D+O(1)}\le R^{1+o(1)},\qquad r\le R^{1+o(1)}
\]
for each fixed $C>0$. For the last estimate, list the edge sets on at most $D+1$ labels. For $1\le j\le D$, $\binom{(D+1)^2}{j}\le (e(D+1)^2/j)^j\le(e(D+1)^2/D)^D$. All $o(1)$ terms in exponents of $R$ tend to zero uniformly, including for bounded $D$.

We use the hypercontractive inequality for polynomials $u$ of degree at most $d$ in independent fair signs~\cite[Chapter~9]{OD},
\[
 \|u\|_q\le (q-1)^{d/2}\|u\|_2,\qquad q\ge2.
\]

\shortbreak
\begin{lemma}[Simultaneous smoothing]\label{th:smooth}
For every $h:\mathcal Z\to[-1,1]$ there is a smooth function $g:\mathbb R^r\to\mathbb R$ with $\|g\|_\infty\le e^2$ and
\[
 \|\partial_{H_1}\cdots\partial_{H_j}g\|_\infty
 \le (C M W)^j\le R^{(19+o(1))j}\qquad(j\ge1)
\]
for an absolute $C$, allowing repeated coordinates. The same $g$ satisfies
\[
 \left|\E h(\gamma(Y_S))-\E g(T(Y_S))\right|
 \le \exp(-4\log^2 n)
 \qquad\text{for every }|S|\le\sqrt n .
\]
\end{lemma}

\needspace{6\baselineskip}
\subsection{From smoothing to indistinguishability}

\begin{proof}[Proof of Theorem~\ref{th:countlower} given Lemma~\ref{th:smooth}]
Fix $S$ with $k=|S|\le n^{1/2-\ep}$. Write $T=T(X)$ and let $(a)_v$ denote the falling factorial. Orthogonality under the null and the contribution of copies wholly inside $S$ give
\[
 V_H=\E T_H^2=\frac{(n)_{v_H}}{|\operatorname{Aut}H|\,n^{v_H}},
 \qquad
 \mu_H=\E T_H(Y_S)=\frac{(k)_{v_H}}{|\operatorname{Aut}H|\,n^{v_H/2}} .
\]

\paragraph{Coupling the fluctuations.}
We claim that
\begin{equation}\label{tv:coupling}
 \|T_H(Y_S)-T_H-\mu_H\|_2\le n^{-1/4}R^{1/2+o(1)} .
\end{equation}
Only copies with at least one edge internal to $S$ change. The normalized sum of their original characters has squared norm $O(D(k/n)^2)$ by orthogonality. In their new characters, delete the forced edges. Empty residual supports contribute exactly $\mu_H$.

For a nonempty residual support, let $v=v_H$ and let $z$ be the number of vertices that disappear. A crossing edge survives by connectedness, so at least $z+1$ vertices of the original copy lie in $S$. There are at most $2^v k^{z+1}n^{v-z-1}$ such copies, by choosing $z+1$ slots in a labeled representative. The multiplicity of each residual support is at most $v!k^z$, by assigning its visible labels to slots and filling the rest. The sum of squared multiplicities is at most the number of copies times this maximum. Thus the contribution for a fixed $z$ has normalized squared norm at most
\[
 2^v v!\,(k/n)(k^2/n)^z\le n^{-1/2}R^{1+o(1)} .
\]
Summing the norms over $z$ proves \eqref{tv:coupling}.

For any $|h|\le1$ on $\mathcal Z$, apply Lemma~\ref{th:smooth} with $S$ and with the empty set, using the same $g$. By \eqref{tv:coupling} and the first derivative bound,
\begin{equation}\label{tv:reduce}
 \E h(\gamma(Y_S))-\E h(\gamma(X))
 =\E[g(T+\mu)-g(T)]+O\big(n^{-1/4}R^{41/2+o(1)}\big).
\end{equation}
The exponent accounts for $r$ coordinates, one derivative and the factor $R^{1/2+o(1)}$ in the coupling. By \eqref{tv:scales}, $R\le n^{1/84+o(1)}$, so the error is at most $n^{-1/4+41/168+o(1)}=n^{-1/168+o(1)}$.

\paragraph{Controlling the expected gradient.}
Write $\partial_e$ for multilinear differentiation in an input sign and $\partial_H$ for differentiation in a count coordinate. Set
$\Gamma_{HJ}=\sum_e \partial_e T_H\,\partial_e T_J$.
Then
\begin{equation}\label{tv:gamma}
 \E\Gamma_{HJ}=e_H V_H\1_{\{H=J\}},\qquad
 \Var(\Gamma_{HJ})\le n^{-1}R^{4+o(1)}.
\end{equation}
The first identity follows by orthogonality. For the variance, expand the covariance between two pairs of connected copies. The two copies in each pair share their differentiated edge. Each remaining edge must occur at least twice, and some remaining edge must occur across pairs, or the covariance vanishes. Reinsert the two differentiated edges in each pair. Every label occurs at least twice. If every label occurred exactly twice, adjacent vertices in any one copy would have their other occurrence in the same copy as one another. Connectivity would identify a unique partner, and the differentiated edge would force that partner to belong to the same pair. This precludes an edge shared across pairs. Hence at most $v_H+v_J-1$ labels occur. There are at most $(4D+4)^{4D+4}$ partitions of the slots and $D^4$ choices of distinguished edges. Dividing by $n^{v_H+v_J}$ proves the estimate.

For $0\le s\le1$ write $f(x)=g(x+s\mu)$. Homogeneity gives $e_HT_H=\sum_e X_e\partial_e T_H$. Condition on all signs other than $X_e$ and write $T=a+X_e b$, with $b=\partial_e T$. Then
\[
 \E_{X_e}[X_e f(T)]=\tfrac12\big(f(a+b)-f(a-b)\big)
 =\tfrac12\int_{-1}^1\langle\nabla f(a+u b),b\rangle\,du .
\]
The second derivative bound shows that replacing the integral average by the average at its two endpoints costs at most $O(R^{38+o(1)})(\sum_J |b_J|)^2$. By symmetry $\|\partial_e T_J\|_2^2=e_J V_J/\binom n2$, so hypercontractivity gives $\|\partial_e T_J\|_3\le n^{-1}R^{o(1)}$. Multiply the error by $|\partial_e T_H|$, apply H\"older and sum over $e$. This gives
\[
 e_H\E[T_H f(T)]=\sum_J\E[\Gamma_{HJ}\partial_J f(T)]
       +O(n^{-1}R^{40+o(1)}) .
\]
Replacing $\Gamma_{HJ}$ by its mean costs at most $n^{-1/2}R^{22+o(1)}$ after summing over $J$, by \eqref{tv:gamma} and the gradient bound. Since $n\ge R^{75}$, division by $e_H\ge1$ yields
\[
 V_H\E[\partial_H f(T)]=\E[T_H f(T)]+O(n^{-1/2}R^{22+o(1)}) .
\]
In particular $|V_H\E[\partial_H f(T)]|\le e^2+o(1)$ uniformly in $s$ and $H$.

\paragraph{Summing the shift.}
For $v_H=t$, we have $\mu_H/V_H=(k)_t n^{t/2}/(n)_t\le (1+o(1))n^{-\ep t}$. The number of types on $t$ vertices is at most $(1+t^2)^{\min(D,t^2)}=n^{o(t)}$, by listing edges and using $\min(D,t^2)\le t\sqrt D$ and $t\le D+1$. Hence
\[
 |\E[g(T+\mu)-g(T)]|
 \le \int_0^1\sum_H\mu_H\,|\E[\partial_H g(T+s\mu)]|\,ds
 \le (e^2+o(1))\sum_H\frac{\mu_H}{V_H}
 \le n^{-2\ep+o(1)} .
\]
Together with \eqref{tv:reduce} this proves the uniform bound, since $h$ was arbitrary and the two count vectors determine one another. In the independent planting model, Markov's inequality gives $\Pr(|S|>n^{1/2-\ep/2})\le n^{-\ep/2}$. Apply the fixed-set conclusion with $\ep/2$ and average.
\end{proof}

\needspace{6\baselineskip}
\subsection{Inversion and a decomposition by frequency}

We now prove Lemma~\ref{th:smooth}. On the frequency box
\[
 \mathcal B=\prod_H[-\pi/d_H,\pi/d_H],\qquad
 d\omega(t)=\prod_H \frac{d_H}{2\pi}\,dt_H,
\]
the triangular lattice property gives
$\int_{\mathcal B} e^{i\langle t,y-z\rangle}d\omega(t)=\1_{\{y=z\}}$
for $y,z\in\mathcal Z$. At the earliest mismatch the coordinate integral vanishes.

\paragraph{Kernels.}
For $a>0$, let $P_a(t)=(1-|t|/a)_+$ and
$Q_a=(M P_{Ma}-P_a)/(M-1)$.
This equals one on $[-a,a]$, vanishes outside $[-Ma,Ma]$ and lies in $[0,1]$.
For coordinate $H$ take $Ma<\pi/d_H$. With the normalization of $d\omega$ its inverse transform is
\[
 K_{H,a}(x)=d_H\frac{M K_{Ma}(x)-K_a(x)}{M-1},\qquad
 K_a(x)=\frac a{2\pi}\left(\frac{\sin(ax/2)}{ax/2}\right)^2.
\]
On any translate of $d_H\mathbb Z$ the sum of $d_H K_a$ equals one by Poisson summation. The same holds at $Ma$. Hence the sum of absolute values of $K_{H,a}$ on this grid is at most $(M+1)/(M-1)$. For any integer $j\ge1$,
\[
 |K_a^{(j)}(x)|\le \frac{C_0(j+1)^2a^{j+1}}{1+a^2x^2}.
\]
Indeed scale to $a=1$ and use the Fourier integral directly for $|x|\le1$. For $|x|>1$ integrate by parts twice, using that the first derivative of $(it)^j(1-|t|)_+$ has total variation $O((j+1)^2)$. Summing on the grid gives an upper bound $(C_1Ma)^j$ for the sum of $|K_{H,a}^{(j)}|$, since $d_H Ma\le\pi$.

For products of such kernels, sum over $z\in\mathcal Z$ in reverse coordinate order. The grid estimate holds for each fixed prefix and for any translation of the argument. The total absolute mass for undifferentiated factors is at most
\[
 \left(\frac{M+1}{M-1}\right)^r=(1+2/r)^r\le e^2 .
\]
For arguments $y-z$ with $y\in\mathcal Z$, this also holds when an initial segment of coordinates has multiplier one. The prefix must match $y$ exactly, by the first-mismatch argument.

\paragraph{Regions.}
For $2\le u\le D+1$ define the block multiplier
$Q_{u,b}^*=\prod_{v_H=u}Q_{b/\sigma_H}(t_H)$.
Use the scales $b=W,2W,4W,\ldots$ through the last one with $Mb\le n^{u/2}2^{-D}$. This list is nonempty by \eqref{tv:scales}. In decreasing order of $u$, expand the identity into the sum of
\[
 Q_{u,W}^*,\qquad Q_{u,2b}^*-Q_{u,b}^*\ \text{for successive scales},\qquad
 1-Q_{u,b_{\rm last}}^*.
\]
Call the first choice low and the last saturated. When a saturated factor is selected at $u=h_0$, stop expanding and leave all smaller indices unrestricted. In the absence of saturation set $h_0=2$. Each resulting product is called a region multiplier $\Psi$. They sum to one and satisfy $0\le\Psi\le1$. There are at most $(O(D\log n))^D\le R^{2+o(1)}$ such products. Expanding differences in any single one costs at most $2^D$ terms. Each term has only an initial segment of unrestricted coordinates, hence
\begin{equation}\label{tv:l1}
 \sup_{y\in\mathcal Z}\sum_{z\in\mathcal Z}
 \left|\int_{\mathcal B}\Psi(t)e^{i\langle t,y-z\rangle}\,d\omega(t)\right|\le 2^D e^2 .
\end{equation}

The central multiplier is $\prod_u Q_{u,W}^*$. In any other product, let $b_u$ for $u\ge h_0$ be $W$ for a low factor, $b$ for a successive difference, or $b_{\rm last}$ for a saturated factor. For every $t\in\mathcal B$ with $\Psi(t)\ne0$,
\begin{equation}\label{tv:width}
 \max_{v_H=u}\sigma_H |t_H|\le b_u R^{1+o(1)},
 \qquad
 \max_{v_H=u}\sigma_H |t_H|\ge b_u\quad\text{if the factor is not low}.
\end{equation}
For the upper bound use $2M$ for nonsaturated factors. At saturation use the box and $b_{h_0}\ge n^{h_0/2}/(2^{D+1}M)$.

\paragraph{The estimate away from the center.}
Let $p$ be the least even integer at least $2^{D+5}(r+1)(D+2)^2(\log n)^2$. In particular $p\le R^{1+o(1)}$. The following lemma concerns the law with fixed $S$, including the empty set.

\shortbreak
\begin{lemma}[Decay away from the central region]\label{tv:high}
For each noncentral multiplier $\Psi$ and $|S|\le\sqrt n$ there is an event $\mathcal E$ with $\Pr(\mathcal E^c)\le \exp(-6\log^2 n)$ such that, simultaneously for all $t\in\mathcal B$ with $\Psi(t)\ne0$,
\[
 \left|\E\left[\1_{\mathcal E}e^{i\langle t,\gamma(Y_S)\rangle}\right]\right|
 \le \exp(-p/2^{D+2}).
\]
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{th:smooth} given Lemma~\ref{tv:high}]
Define
\[
 g(x)=\sum_{z\in\mathcal Z} h(z)\prod_H K_{H,W/\sigma_H}(\sigma_H x_H-z_H).
\]
The grid bounds apply in reverse order, with each derivative in $x_H$ supplying a factor at most $C_1\sigma_H M(W/\sigma_H)=C_1MW$. Increase the absolute constant for $j\ge1$ to absorb the undifferentiated mass $e^2$. In the inversion formula for $\E h(\gamma(Y_S))$, the central term is $\E g(T(Y_S))$. For each remaining multiplier, the exceptional part costs at most $2^D e^2\exp(-6\log^2 n)$ by \eqref{tv:l1}, since the event is fixed throughout its region. On the event itself use Lemma~\ref{tv:high} to bound the contribution by $|\mathcal Z|\exp(-p/2^{D+2})$. Since $|\mathcal Z|\le(2n^{D+1}+1)^r$, summing over at most $R^{2+o(1)}$ regions gives the result.
\end{proof}

\needspace{6\baselineskip}
\subsection{Choosing the active edge sets}
We prove Lemma~\ref{tv:high} in the remainder of this appendix. The aim is to difference the phase $f=\sum_H t_H\gamma_H(Y_S)$ so that a large part of it becomes linear in a set of independent signs. The number of differences will also eliminate all terms with fewer than a chosen number $m$ of vertices.

Fix a noncentral region and choose a maximizer $j$ of $b_u$ over $u\ge h_0$, favoring a non-low factor in a tie. Put $b=b_j$. Whenever
\[
 b>n^{j/2} R^{-7j} \quad\text{and}\quad
 \max_{u>j} b_u>b R^{-8},
\]
replace $j$ by a maximizer over $u>j$ and $b$ by its nominal scale. Empty maxima are zero. All choices use the region alone, independently of the individual frequency vector. The indices strictly increase, so the process terminates. Each replacement from an index $i$ gives $b>n^{i/2}R^{-7i-8}\gg W$ by $n\ge R^{75}$. Thus the selected factor is always non-low, and $\max_{v_H=j}\sigma_H|t_H|\ge b$.

\paragraph{Moderate case.}
If $b\le n^{j/2}R^{-7j}$ let $m$ be the smallest integer at least two with $b\le n^{m/2}R^{-7m}$. If there was a preceding index $i$, raise $m$ to at least $i+1$. Then $h_0\le m\le j$ and
\[
 \max_{u\ge m} b_u=b,\qquad R^{9m}\le b\le n^{m/2}R^{-7m}.
\]
Indeed, in the absence of a replacement, saturation would force $b\ge b_{h_0}>n^{h_0/2}R^{-7h_0}$. The lower bound follows from $b\ge W$ at $m=2$, from minimality otherwise, or from the replacement bound when $m=i+1$.
Choose
\[
 k=m-2,\qquad N=\lceil R^3\rceil,\qquad s=\left\lfloor(n^m/b^2)^{1/m}\right\rfloor.
\]
Thus $R^{14}/2\le s\le nR^{-18}$, $Ns/n\le R^{-15+o(1)}$ and $Ns^m b^2/n^m=(1+o(1))R^3$.

\paragraph{Large case.}
Otherwise put $m=j$, $k=m-2$ and $w=b/n^{m/2}$. The stopping rule and \eqref{tv:width} give
\[
 R^{-7m}< w\le1,\qquad
 w\le\max_{v_H=m}|t_H|\le w R^{1+o(1)},\qquad
 \max_{v_H>m}\sigma_H|t_H|\le b R^{-7+o(1)} .
\]
If $w\ge R^{-5/2}$ or $k=0$ choose $s=1$. Otherwise put $s=\lfloor(R^{-5}/w^2)^{1/k}\rfloor$. Set $N=\lceil R^6/(s^k w^2)\rceil$. Then
\[
 Ns^k w^2=(1+o(1))R^6,\qquad Ns/n\le R^{-21}.
\]
Indeed, for $k=0$ we have $w^2>R^{-28}$ and $N\le 2R^{34}$. For $k>0$ we have $s\le R^{14m/k}\le R^{42}$ and $2^{-k}R^{-5}\le s^k w^2\le1$, giving $N\le R^{11+o(1)}$.

\paragraph{Templates and differencing.}
Take $N$ disjoint templates away from $S$. Within each template take disjoint vertex groups $V_0,V_1,\ldots,V_k$, all of size $s$ except that $V_0$ has size two in the large case. Let $V_*$ be their combined union across templates. This is possible since $|V_*|\le (k+2)Ns=o(n)$. Call a label in $V_*$ active. Let $A$ consist of the edges internal to individual groups $V_0$, and $B_i$ of the edges from $V_i$ to earlier groups in its own template for $1\le i\le k$. All other edges are called exterior.

For each block $B_i$ introduce two independent copies of its signs. Write $\alpha f$ for the alternating sum of $f$ over all $2^k$ choices of copies, with sign $(-1)^{\#\text{second choices}}$. We will impose an event $\mathcal E$ measurable outside $A$. Let $\mathcal E^\square$ be the intersection of these events over the $2^k$ choices. Repeated Cauchy--Schwarz gives
\[
 \left|\E[\1_{\mathcal E}e^{if}]\right|^{2^k}
 \le \E_{\rm rest}\left[\1_{\mathcal E^\square}
 \left|\E_A e^{i\alpha f}\right|\right].
\]
Indeed, square out one block at a time, conditioning on all other signs. Each squaring introduces a second copy of the current block and subtracts its phase. At the end condition outside $A$ and use the triangle inequality. For $k=0$ only this last step is needed.

Discard terms independent of $A$ in the inner absolute value. A surviving copy must meet $A$ and each $B_i$, so it uses at least $m$ active labels and has $v_H\ge m$. A copy using exactly $m$ active labels has two in one $V_0$ and one in each later group index. All lie in the same template since an edge witnessing $B_i$ must go to an earlier group in that template, inductively.

In the moderate case retain copies using exactly $m$ active labels whose remaining vertices are outside $V_*\cup S$. In the large case retain copies with $v_H=m$. Each retained copy uses just one edge of $A$. Write the resulting phase as $L+U$, where $L=\sum_{e\in A}\delta_e X_e$ comes from retained copies and $U$ from all other surviving copies.

We will show
\begin{equation}\label{tv:crit}
 \|U\|_{L^{2p}(A)}\le1\quad\text{on }\mathcal E^\square,\qquad
 \Pr\left[\mathcal E^\square,\ \sum_{e\in A}\sin^2\delta_e<R^{3/2}\right]\le e^{-p}.
\end{equation}
The same event $\mathcal E$ works for every frequency in the region. The probability estimate is pointwise in $t$ with a uniform bound, so no union bound over frequencies is required.

To see sufficiency, replace $e^{iU}$ by its Taylor polynomial through order $p-1$. On $\mathcal E^\square$ this polynomial has conditional $L^2$ norm at most $\exp(\|U\|_{L^{2p}(A)})\le e$, mean absolute approximation error at most $1/p!$, and degree in $A$ at most $Dp$. The squared norm of the projection of $e^{iL}$ onto these degrees is $\Pr[\sum_e\xi_e\le Dp]$ for independent Bernoulli variables of means $\sin^2\delta_e$, by expanding $e^{i\delta_e X_e}=\cos\delta_e+iX_e\sin\delta_e$. When the total mean is at least $R^{3/2}$ this probability is $\exp(-\Omega(R^{3/2}))$ by Chernoff since $Dp\le R^{1+o(1)}$. Apply Cauchy--Schwarz on this event and bound the inner absolute value trivially by one otherwise. Thus
\[
 \left|\E[\1_{\mathcal E}e^{if}]\right|^{2^k}
 \le e\exp(-\Omega(R^{3/2}))+1/p!+e^{-p}\le e^{-p/2}.
\]
Taking the $2^k$-th root and using $k=m-2\le D-1$ proves Lemma~\ref{tv:high}.

\needspace{6\baselineskip}
\subsection{A conditional bound on the nonlinear error}
The high moment in \eqref{tv:crit} is taken only in $A$. For a polynomial $u$ supported on monomials with exactly $a\ge2$ endpoints and at most $D$ edges,
\begin{equation}\label{tv:vertex}
 \|u\|_{2p}\le R^{1/2+o(1)}(2pa)^a\|u\|_2.
\end{equation}
Split by the edge pattern on the $a$ endpoints in increasing label order. There are at most $R^{1+o(1)}$ such patterns by the same binomial estimate as for $r$, now allowing $a\le2D$. By orthogonality and Cauchy--Schwarz it suffices to prove the estimate with factor $(2pa)^a$ for a single pattern. Expand the $2p$-th moment. Each nonzero term requires every label in at least two copies by edge parity. There are at most $(2pa)^{2pa}$ partitions of the vertex slots by equal labels. For any such partition, take absolute values and drop the distinctness constraints between its blocks, extending the coefficient array by zero outside increasing tuples. The sum of the products is at most $\|u\|_2^{2p}$ for this pattern. Indeed, sum over one label at a time. If a label occurs in $l\ge2$ factors, H\"older in that variable followed by $\|\cdot\|_{\ell^l}\le\|\cdot\|_{\ell^2}$ replaces each factor by its counting-measure $\ell^2$ norm in that variable. Each factor uses a label at most once, so iteration gives the bound. This proves \eqref{tv:vertex}.

For type $H$ and a nonempty $I\subseteq A$ with $a$ endpoints, let $F_{H,I}$ be the coefficient at $\chi_I$ from the remainder copies of type $H$ before differencing, without $t_H$. Here we already restrict to copies meeting every required edge set and force the signs inside $S$. These coefficients depend only on signs outside $A$. Impose the event
\[
 |F_{H,I}|\le R^{3/2}\|F_{H,I}\|_2\qquad\text{simultaneously for all }H,I .
\]
Put $p_0=\lceil(\log n)^2\rceil$. Hypercontractivity gives
$\|F\|_{p_0}\le(p_0-1)^{D/2}\|F\|_2\le R^{1+o(1)}\|F\|_2$.
The failure probability is at most $\exp(-10\log^2 n)$ by Markov and a union bound over at most $r n^{2D}$ nontrivial coefficients, since $p_0\log R\gg\log^2 n+D\log n$. This is the first part of $\mathcal E$. On $\mathcal E^\square$, $|\alpha F_{H,I}|\le 2^k R^{3/2}\|F_{H,I}\|_2$.

\paragraph{Counting copies.}
Write $q=m$ in the moderate case and $q=k$ in the large case. For fixed $H$, the number of ordinary copies meeting every required edge set with $a$ endpoints of their $A$ edges is at most
\begin{equation}\label{tv:ordinary}
 R^{1+o(1)} Ns^q n^{v_H-m}(Ns/n)^{a-2}.
\end{equation}
Choose a witnessing edge in $A$ and one in each $B_i$. In increasing order, each new witnessing edge introduces its vertex in group $i$ and may introduce an extra earlier vertex. Each witness therefore attaches one new vertex to an existing component or starts a new component with two new vertices. With $l$ extra earlier vertices the forest has $l+1$ components on $m+l$ vertices. Each component lies in one template. Given the witnesses in the abstract graph, there are at most $2^{O(D)}m^l N^{l+1}s^{q+l}$ choices for their labels. Here $m^l$ chooses the earlier group indices for the extra vertices, and in the large case the root edge is specified by its template. If there are $u$ further active labels, they cost at most $(mNs)^u$, followed by $n^{v_H-m-l-u}$ choices for the remaining labels. Necessarily $l+u\ge a-2$ since $k$ distinct later groups must be present. There are at most $(2D)^{k+1}$ ways to choose the oriented witnesses and at most $2^{D+1}$ choices of additional active slots. Combined with $m^{l+u}$, this costs at most $R^{1+o(1)}$ since $k+1+l+u\le v_H-1\le D$. This proves \eqref{tv:ordinary}. For $a=2$ the presence of an extra active label gives a further factor $Ns/n$.

We claim that $\sum_{I:v(I)=a}\|F_{H,I}\|_2^2$ is bounded by \eqref{tv:ordinary} as well. Group copies by their residual edge set $J$ after deleting clique-internal edges. This includes $I=J\cap A$. For fixed $I$, distinct $J$ give orthogonal characters on the other signs. Thus the sum on the left is exactly the sum of squared multiplicities of $J$. For fixed $H$ the number of vanished labels is determined by $J$, namely $z=v_H-v(J)$. Copies avoiding $S$ have multiplicity one. A copy meeting $S$ also contains an active vertex outside $S$, so connectedness forces a surviving crossing edge. Such a support cannot coincide with one avoiding $S$, and at least $z+1$ original vertices belong to $S$. Requiring these labels among the nonactive slots improves \eqref{tv:ordinary} by a factor at most $2^{D+1}(|S|/n)^{z+1}$. For a fixed residual support the multiplicity is at most $(D+1)!|S|^z$, by assigning the visible labels to slots and filling the missing ones. To bound the sum of squared multiplicities, multiply the number of copies by this maximum multiplicity. Since $|S|\le\sqrt n$, the resulting ratio to \eqref{tv:ordinary} is at most
\[
 R^{1+o(1)} (|S|^2/n)^z |S|/n\le R^{1+o(1)} n^{-1/2}.
\]
Summing over $z$ preserves this bound. Consequently in the moderate case with $a=2$ the remainder gains a factor at most $R^{-15+o(1)}$ in \eqref{tv:ordinary}, since every omitted copy either uses an extra active label or meets $S$.

\paragraph{Summing the error.}
Write $U_a$ for the part of $U$ using $a$ endpoints in $A$. On $\mathcal E^\square$, conditional Parseval and Cauchy--Schwarz over $H$ give
\[
 \begin{aligned}
 \|U_a\|_{L^2(A)}^2
 &\le 2^{2k} R^3 r \sum_H |t_H|^2
            \sum_{I:v(I)=a}\|F_{H,I}\|_2^2\\
 &\le \begin{cases}
 R^{11+o(1)}(Ns/n)^{a-2}R^{-15\1_{\{a=2\}}},&\text{moderate},\\
 R^{14+o(1)}(Ns/n)^{a-2}R^{-16\1_{\{a=2\}}},&\text{large}.
 \end{cases}
 \end{aligned}
\]
Indeed, the coefficient threshold costs $R^3$, the two sums over types cost at most $R^{2+o(1)}$, \eqref{tv:width} costs $R^{2+o(1)}$ after squaring, and \eqref{tv:ordinary} costs $R^{1+o(1)}$ beyond its explicit counting factors. The remaining factor $Ns^q b^2 n^{-m}$ is asymptotic to $R^3$ or $R^6$, respectively. In the large case every remainder copy has $v_H>m$, so its squared frequency gains $R^{-16}$ by the stopping rule. We use this gain only at $a=2$.

For $a=2,3$ the $A$-degree is at most one and three, respectively, so hypercontractivity costs at most $R^{1/2+o(1)}$ and $R^{3/2+o(1)}$ in passing to $L^{2p}(A)$. Both resulting norms are at most $R^{-1/2+o(1)}$ since $Ns/n$ is at most $R^{-15+o(1)}$ or $R^{-21}$, respectively, in the two cases. For $a\ge4$, use \eqref{tv:vertex} to get the common upper bound
\[
 \|U_a\|_{L^{2p}(A)}
 \le R^{7+1/2+a-(15/2)(a-2)+o(a)} .
\]
The sum over $a\ge4$ decays geometrically, proving the first part of \eqref{tv:crit}.

\needspace{6\baselineskip}
\subsection{Energy of the linear phase}
\paragraph{Moderate case.}
Fix one template. Let $V'=[n]\setminus (V_*\cup S)$. For each connected type $H$ with $v_H\ge m$ and root edge $e$ in this template, let $U_{He}$ be the sum of retained differenced monomials at $e$ of type $H$, with $X_e$ removed, divided by $s^{k/2} n^{(v_H-m)/2}$. Thus
\[
 \delta_e=s^{k/2} n^{-m/2}\sum_{H:v_H\ge m} \sigma_H t_H U_{He}.
\]
Our goal is a simultaneous lower bound over the region. Denote by $G$ the matrix with entries $G_{HH'}=s^{-2}\sum_e U_{He} U_{H'e}$. We show that, except with probability $\exp(-10\log^2 n)$ over the exterior and the duplicated $B_i$ signs,
\begin{equation}\label{tv:gram}
 R^{-1-o(1)} I\preceq G,\qquad \max_{H,e}|U_{He}|\le R^2 .
\end{equation}

The expected matrix is diagonal by orthogonality. To bound its diagonal, start at an edge of $H$ and order the other vertices so each is adjacent to an earlier vertex. Map the initial edge to $e$, put the first $k$ new vertices into $V_1,\ldots,V_k$ and the rest in $V'$. This gives at least $s^k(|V'|)_{v_H-m}/(D+1)!$ distinct copies, using falling factorial notation. The upper bound $(D+1)^{k+2}s^k n^{v_H-m}$ follows by choosing the slots for the active vertices. Distinct copies have orthogonal differenced monomials since each expanded Fourier support at fixed $e$ records the original edge set upon restoring $e$ and forgetting the copy indices. Each has squared norm $2^k$ since it meets every $B_i$. As $(|V'|)_{v_H-m}=(1+o(1))n^{v_H-m}$, we have
\[
 R^{-1-o(1)}\le \E G_{HH}\le R^{1+o(1)},\qquad
 \E U_{He}^2\le R^{1+o(1)} .
\]

Every entry of $G$ has variance at most $R^{4+o(1)}/s$. To see this, expand the covariance using four connected copies, two of type $H$ and two of type $H'$, with a common root edge within each pair. Every nonroot edge must occur at least twice and some nonroot edge must be shared between the two pairs for nonzero covariance. Consequently every vertex label occurs at least twice, including the root labels. If all labels occurred exactly twice, each vertex in the first copy would have a unique partner copy containing it. As every edge, including the root, is repeated, adjacent vertices must have the same partner. By connectedness that partner is the other copy with the same root, contradicting the shared nonroot edge across pairs.

Thus there is a strict deficit in at least one group relative to four labels in $V_0$, two in each later group, and $v_H+v_{H'}-2m$ in $V'$. Assign each of the at most $4(D+1)$ vertex slots to a symbol from these group-specific lists. This accounts for both identifications and group choices at cost at most $(4D+4)^{4D+4}\le R^{4+o(1)}$. For any assignment, there are at most $s^{4+2k} n^{v_H+v_{H'}-2m}/s$ choices of actual labels, since $s\le n$. The factors from differencing cost at most $2^{4k}=R^{o(1)}$. Dividing by the squared normalization proves the variance bound.

Hypercontractivity at $p_0=\lceil(\log n)^2\rceil$ for degrees $2D$ and $D$ respectively gives
\[
 \|G_{HH'}-\E G_{HH'}\|_{p_0}\le R^{4+o(1)}s^{-1/2}\le R^{-3+o(1)},
 \qquad
 \|U_{He}\|_{p_0}\le R^{3/2+o(1)} .
\]
Markov and a union bound give entrywise deviations at most $R^{-5/2}$ and the maximum bound in \eqref{tv:gram}, with the indicated failure probability. The operator norm of the deviation is then at most $rR^{-5/2}\le R^{-3/2+o(1)}$, proving \eqref{tv:gram}.

For each successful template we obtain
\[
 \sum_e\delta_e^2\ge R^{-1-o(1)}s^m n^{-m} b^2\ge R^{-1-o(1)},
 \qquad \max_e|\delta_e|\le R^{4+o(1)}/s=o(1).
\]
Here the lower bound uses the selected non-low index $j\ge m$, and the upper bound uses \eqref{tv:width}, $r\le R^{1+o(1)}$ and the definition of $s$. In particular $\sum_e\sin^2\delta_e\ge R^{-1-o(1)}$.

We impose as the second part of $\mathcal E$ that, given the exterior signs, the conditional probability of \eqref{tv:gram} for the duplicated $B_i$ signs is at least $9/10$ in each template. This event depends only on the exterior, and fails with probability at most $10N\exp(-10\log^2 n)$ by Markov and a union bound. Given the exterior, template events involve disjoint sets of duplicated signs, hence are independent. Thus on a good exterior, the probability that fewer than $N/2$ templates succeed is $\exp(-\Omega(N))\le e^{-p}$. We use independence only given the exterior. In bounding the intersection with $\mathcal E^\square$, we retain the good-exterior condition and drop the coefficient event. On $N/2$ successful templates the total energy is at least $(N/2)R^{-1-o(1)}\ge R^{3/2}$. This proves the second part of \eqref{tv:crit}. The two failure bounds for the original event $\mathcal E$ sum to at most $\exp(-6\log^2 n)$, since $N=\lceil R^3\rceil$ here.

\paragraph{Large case.}
Each template has one root edge, and the $\delta_e$ are independent across templates since they depend only on the duplicated signs of their own template. Here $\mathcal E$ consists only of the coefficient event, with failure probability at most $\exp(-10\log^2 n)$. Write $\delta$ for one root coefficient. We claim
\[
 \E\sin^2\delta\ge s^k w^2 R^{-4-o(1)} .
\]
As $Ns^kw^2\ge R^6$, Chernoff for independent variables in $[0,1]$ gives the second part of \eqref{tv:crit}.

For $w<R^{-5/2}$, orthogonality gives
\[
 s^k w^2\le \E\delta^2\le s^k w^2 R^{4+o(1)}\le R^{-1+o(1)}.
\]
Here $s^k w^2\le R^{-5}$ also for $k=0$, when $s^k=1$. Each connected $m$-vertex type has between $s^k$ and $m!s^k$ placements. For the lower bound use the connected ordering above with one fixed assignment to the group indices. Each choice of labels gives a different vertex set. For the upper bound use $r,m!\le R^{1+o(1)}$, the differencing factor $2^k=R^{o(1)}$, and $|t_H|\le wR^{1+o(1)}$. Hypercontractivity yields $\E\delta^4\le 3^{2D}(\E\delta^2)^2$, so the contribution from $|\delta|>1$ to the second moment is negligible. This proves the claim in this case.

For $w\ge R^{-5/2}$ we have $s=1$. Set
$\beta=\E\,\operatorname{dist}(\delta,\pi\mathbb Z)$.
Take any connected $H$ on $m$ vertices and place it in the template using the connected ordering, including the root and meeting every $B_i$. Take the mixed finite difference of $\delta$ in the first copies of all $e_H-1$ nonroot signs of this placement, subtracting values at $-1$ from those at $+1$ successively. For an empty list use $\delta$ itself. Its expected distance to $\pi\mathbb Z$ is at most $2^{e_H-1}\beta$, by subadditivity and averaging all fixed assignments of the differenced signs.

Since the placement meets every $B_i$, all surviving terms in the difference must take the first copy in every group. Our placement contributes $2^{e_H-1}t_H$. Other contributions are strict supersets, and for $l$ extra edges there are at most $m^{2l}$ such supersets on the template, each contributing in absolute value $2^{e_H-1}|t_{H'}|$ for its type $H'$. As $|t_H|\le\pi/2^{e_H}$, the distance of $2^{e_H-1}t_H$ to $\pi\mathbb Z$ is exactly $2^{e_H-1}|t_H|$. Thus writing $u_e=\max_{v_H=m,e_H=e}|t_H|$, with an empty maximum set to zero, we have
\[
 u_e\le\beta+\sum_{l=1}^{D-e}m^{2l}u_{e+l}.
\]
The coefficient of $\beta$ in the iterated bound is at most $1+\sum_{a=1}^{D-e}2^{a-1}m^{2a}$, since a positive increment of $a$ has $2^{a-1}$ ordered compositions. This is at most $(1+2m^2)^{D+1}$. Consequently $w\le\max_e u_e\le R^{2+o(1)}\beta$.
Now $\E\sin^2\delta\ge4\beta^2/\pi^2$ proves the claim, completing \eqref{tv:crit} and Lemma~\ref{tv:high}.\hfill$\square$

\needspace{14\baselineskip}
\section{The full output via weighted phases}\label{sec:full}
\begin{restate}{Theorem}{full}
Fix $0<\ep<1/2$ and $\rho=n^{-1/2-\ep}$. Let $X\sim Q$ and $Y\sim P$ or $P_{\lfloor n\rho\rfloor}$. There is a constant $c_\ep>0$ such that every real polynomial $F$ of degree at most $d$ on the sign cube $\X$, with range size $R=|F(\X)|$ satisfying
\[
 (2/\ep)^d\left(1+\frac{\log R}{\log n}\right)\le c_\ep\log n,
\]
obeys $\TV\big(\Law(F(Y)),\Law(F(X))\big)\le(1+o(1))n^{-2\ep}/(2\sqrt\pi)$.
The edge count attains this bound to leading order.
\end{restate}

We prove a uniform estimate for the phases $\exp(\ii sF)$, $s\in\R$. Recall that $P_k$ plants a clique on a uniform $k$-set and $\Pi_t$ is the $L^2(Q)$ projection onto the span of the sign characters whose edges meet at most $t$ vertices.

\shortbreak
\begin{proposition}\label{phase}
Put $g=2/\ep$. For $A_0\ge 3$ and $d\ge1$ with $(A_0+1)g^d\le c'_\ep\log n$, there is a common cutoff $2\le t\le c\log n$ as in Lemma~\ref{lem:edge-reduction} such that, for every real polynomial $p$ of degree at most $d$ and $k\le2n\rho$,
\[
 |\E_{P_k}(f-\Pi_t f)|\le n^{-A_0},\qquad f=\exp(\ii p).
\]
Here $c'_\ep>0$ may be chosen sufficiently small.
\end{proposition}
\begin{proof}[Deduction of Theorem~\ref{full}]
Fix a test $H=h(F)$ with $h:F(\X)\to[0,1]$. Put $B(s)=\sum_{z\in F(\X)}h(z)e^{-\ii sz}$ and write $\mathcal A_M u=(2M)^{-1}\int_{-M}^M u(s)\,ds$. By orthogonality in the limit,
\[
 H=\lim_{M\to\infty}\mathcal A_M B(s)e^{\ii s F},\qquad
 \lim_{M\to\infty}\mathcal A_M|B(s)|^2=\sum_z|h(z)|^2\le R.
\]
Take $c_\ep\le c^\prime_\ep/4$, use the proposition with $A_0=3+\log R/\log n$ and apply Cauchy--Schwarz. The transfer error for $H$ is at most $\sqrt R\,n^{-A_0}\le n^{-3}$. Lemma~\ref{lem:edge-reduction} now gives the claimed bound. Constant polynomials are trivial.
\end{proof}

\paragraph{Mechanism of the proof.}
Restrict attention to a random induced subgraph containing the plant. Let $\beta$ be the conditional mean of the phase given this subgraph, and let $q$ be its Fourier projection. Under $Q$, $\beta-q$ has small norm because the restriction removes most characters. To transfer this to planting, we force the clique edges one at a time and compare ratios along this path. Products of a phase and a conjugate phase with common free coordinates lose a degree. This permits induction for both $|\beta|^2-|q|^2$ and comparisons of the ratios.

We use linear combinations of nearby evaluations of $\beta$ and $q$. The interpolated denominator approximates $q(Y)$ simultaneously along the path. If $|q(Y)|$ is small relative to the interpolation error or the cutoff, we bound $|\beta(Y)-q(Y)|$ directly without division. Otherwise we compare successive ratios. Conditioning on the few planted vertices in each summand keeps the cost governed by the clique size.

\needspace{6\baselineskip}
\subsection{The induction with prescribed vertices}
At level $j$, $0\le j\le d$, let $U$ be any set of $N_j$ vertices and fix a prescribed set $B\subseteq U$. On the edges $\binom U2$, draw independent fair signs $X$, writing $Q$ for their law at this level. Independently draw a uniform $k$-subset $S$ of $U\setminus B$, with $k\le2n\rho$. For a deterministic set of edges $M\subseteq\binom U2$, define
\[
 (Y_M)_e=\begin{cases}
  +1,&e\in M,\ e\subseteq B\cup S,\\
  X_e,&\text{otherwise}.
 \end{cases}
\]
For $F\subseteq\binom U2$, let $V(F)$ be its endpoints. We count only vertices outside $B$ in the Fourier projection,
\[
 v_B(F)=|V(F)\setminus B|,\qquad
 \Pi^B_t f=\sum_{v_B(F)\le t}\widehat f(F)\chi_F,
 \qquad \widehat f(F)=\E_Q[f(X)\chi_F(X)].
\]
Let $A_j,b_j,t_j$ be the parameters below, with $b_0=0$. Uniformly in the allowed sets, masks and clique sizes, we prove by backward induction
\begin{equation}\label{weighted}
 |\E[(f-\Pi^B_{t_j} f)(Y_M)]|\le n^{-A_j}\|h\|_2,\qquad f=h\exp(\ii p),\quad
 \Pi^B_{b_j}h=h,\quad \deg p\le d-j .
\end{equation}
Here $p$ is a real polynomial and the multiplier $h$ may be complex. The desired case $j=0$ uses $U=[n]$, $B=\varnothing$, $h=1$ and the full mask.

\needspace{6\baselineskip}
\subsection{Choice of parameters}
Fix $0<\xi<1$ with $g\xi>4$ and $g\xi^3>1$. Let $C=20/(1-\xi)$, choose $\lambda_*>0$ small with $C\lambda_*<\ep/4$, and set $\lambda_j=\lambda_*\xi^{d-j}$,
$N_j=\lfloor n^{1-\sum_{i<j}\lambda_i}\rfloor$. For $j<d$ use
\begin{equation}\label{budget}
 r_j=\left\lceil\frac{A_j+20}{\ep-C\lambda_j}\right\rceil,\quad
 A_{j+1}=2r_j,\quad
 t_j=\lceil1000 r_j/\lambda_j\rceil,\quad
 b_{j+1}=4\max(b_j,t_j).
\end{equation}
Allow $|B|\le2\sum_{i<j}r_i$ and set $t_d=b_d$, making \eqref{weighted} exact at level $d$.

We detail the uniform estimates behind this choice. The recursion gives $A_j\ge g^j A_0$ and $A_j=O_\ep(g^j(A_0+1))$, since the product of $(1-C\lambda_i/\ep)^{-1}$ is bounded and the additive terms form a geometric sum after division by $g^j$. In particular $|B|=O_\ep(A_j)$. For $j<d$, $b_j=O_\ep(t_j)$ by summing the recursion with $t_i=O_\ep(g^i(A_0+1)/\lambda_i)$, since $g\xi>4$. Also $t_{j+1}=O_\ep(t_j)$, including the last step. Thus
\[
 \frac{t_j^2}{\lambda_j r_j\log n}
 \le O_\ep(c'_\ep)(g\xi^3)^{-(d-j)} .
\]
Here and below the constants implicit in $O_\ep$ are independent of $c'_\ep$. Hence any of the finitely many factors $\exp(O_\ep(t_j^2))$ below can be absorbed in $n^{\lambda_j r_j}$ by reducing $c'_\ep$. All cutoffs are at most an arbitrarily small multiple of $\log n$. Since $d\le\log_g\log n$ and $g\xi>1$, $\min_j\lambda_j\log n\to\infty$.

\paragraph{Moment bounds.}
Fix $j<d$ and abbreviate $(A_j,r_j,t_j,\lambda_j)$ by $(A,r,t,\lambda)$. The chance that $S$ at level $j+1$ contains any specified $l$ available vertices is at most $n^{-(1/2+a)l}$, where
\[
 a=\ep-2\lambda/(1-\xi)>0 .
\]
This follows from $\sum_{i\le j}\lambda_i\le\lambda/(1-\xi)$ and the falling factorial bound. The same estimate holds at level $j$. Thus for the density $L$ of a masked plant at either level, with its own prescribed set $B'$,
\[
 \|\Pi^{B'}_u L\|_2^2\le\sum_{v=0}^u n^{-2av}2^{\binom{v+|B'|}2}
 \le\exp(O_\ep(t^2)),\qquad u=O_\ep(t).
\]
For a polynomial $H$ supported on characters with $O_\ep(t)$ vertices, every fixed moment norm under $Q$ is bounded by $\exp(O_\ep(t^2))\|H\|_2$, by cube hypercontractivity since its ordinary degree is $O_\ep(t^2)$. We use the Bonami--Beckner inequality $\|H\|_p\le\sqrt2(p-1)^{\deg(H)/2}\|H\|_2$ for $p\ge2$, allowing complex coefficients. Conditioning on $O_\ep(t^2)$ signs costs at most another such factor.

\needspace{6\baselineskip}
\subsection{Local comparisons after revealing a few planted vertices}
Normalize $\|h\|_2=1$. Choose $T$ uniformly of size $N_{j+1}$ inside $U$ containing $B$, then choose $S$ uniformly inside $T\setminus B$. This has the required marginal law. Put $I_T=\binom T2$ and write
\[
 \beta(X)=\E_w f(X_{I_T},w),\qquad q=\Pi^B_t \beta,
 \qquad \Delta_T=\|\beta-q\|_2
\]
using fresh uniform exterior signs $w$. Conditional averaging commutes with projection, since both are diagonal in the character basis. All planting is inside $T$. Hence the left side of \eqref{weighted} is $|\E(\beta-q)(Y_M)|$. Both $\beta$ and $q$ have norm at most one and
\[
 \E_T\Delta_T^2\le (2n^{-\lambda})^t\le n^{-500r}
\]
by Parseval, since every discarded character has more than $t$ nonprescribed vertices.

Fix $J\subseteq U\setminus B$ of size at most $2r$ and condition on $J\subseteq S$, whenever feasible. Then $T$ is uniform containing $B\cup J$, and $S\setminus J$ is uniform in $T\setminus(B\cup J)$ of size $k-|J|$. This is a level $j+1$ instance with prescribed set $B'=B\cup J$. The conditional mean of $\Delta_T^2$ is at most $n^{-490r}$, since the cost of conditioning $T$ to contain $J$ is at most $(2n^\lambda)^{2r}$. Continue to define $\beta,q$ with the original $B$.

Fix a set $W$ of at most $|B|+2r+2$ vertices. For a sign assignment $u$ on $\binom W2$, let $H_u(x)$ denote $H$ evaluated after replacing $x_e$ by $u_e$ on these edges. Use the same $W$ for both assignments $u,v$. For any fixed mask $M'$ and either discrepancy
\[
 D_1=|\beta|^2-|q|^2,\qquad D_2=\beta_u q_v-\beta_v q_u,\qquad G=|D_i|^2 ,
\]
we claim, assuming \eqref{weighted} at $j+1$, that
\begin{equation}\label{comp}
 \E[G(Y_{M'})\mid J\subseteq S]\le n^{-2r}\exp(O_\ep(t^2)).
\end{equation}
First bound the null norm at fixed $T$. Each discrepancy is a sum of two products with a factor $\beta-q$ or its overwritten version, by adding and subtracting $q\overline\beta$ or $q_u q_v$. Thus $\|D_i\|_1\le e^{O_\ep(t^2)}\Delta_T$. All factors have $16$-norm at most $e^{O_\ep(t^2)}$ by the moment bounds, with Jensen applied to $\beta$ using $|f|=|h|$. Interpolating between $1$ and $8$ gives
\[
 \|G\|_2=\|D_i\|_4^2\le \|D_i\|_1^{2/7}\|D_i\|_8^{12/7}
 \le e^{O_\ep(t^2)}\Delta_T^{2/7}.
\]

To apply the induction, expand $G$ and use independent exterior inputs for every occurrence of $\beta$ and its conjugate. Each of at most four terms is an average of $H e^{\ii p'}$. The phase factors occur in conjugate pairs with identical free coordinates. For $D_2$ this uses the common overwritten set. Thus the terms of degree $d-j$ in the free coordinates cancel, giving $\deg p'\le d-j-1$. Each $H$ is a product of at most four substituted $h,q$ or their conjugates, so $\Pi^{B'}_{b_{j+1}}H=H$. By H\"older on the joint space of free and exterior signs, $\E_w\|H\|_2\le e^{O_\ep(t^2)}$, using the eighth moments of the factors.

The common projection in \eqref{weighted} lets us recombine the terms after averaging. Given $T$ and the event $J\subseteq S$, the level $j+1$ density $L$ gives the upper bound
\[
 \E_Q[(\Pi^{B'}_{t_{j+1}} L)G]+e^{O_\ep(t^2)} n^{-2r}
 \le e^{O_\ep(t^2)}(\|G\|_2+n^{-2r}).
\]
Averaging over $T$ with $\E[\Delta_T^2\mid J\subseteq S]\le n^{-490r}$ proves \eqref{comp}.

\needspace{6\baselineskip}
\subsection{Interpolation using planted vertices}
Order the edges in $M$ deterministically. Let $x_i$ be the graph with planting mask equal to the deterministic prefix of length $i$. Thus $x_0=X$ and $x_m=Y_M=:Y$ for $m=|M|\le n^2$. For $J\subseteq S$, let $x_i(J)$ agree with $Y$ on the edges inside $B\cup J$ and with $x_i$ elsewhere. For a function $H$ put
\[
 H_i^*=\sum_{\substack{I\subseteq S\\ |I|\le r}}\ \sum_{J\subseteq I}
 (-1)^{|I|-|J|} H(x_i(J))
 =\sum_{\substack{J\subseteq S\\ |J|\le r}} c_{|J|}H(x_i(J)).
\]
The coefficients depend only on $k,r$ and the indicated size. Their total absolute weight is at most
\[
 K=\sum_{\ell\le r}2^\ell\binom k\ell\le n^{(1/2-\ep)r}e^{O(r)} .
\]
At $i=m$ this formula returns $H(Y)$ exactly.

\shortbreak
\begin{lemma}[Interpolation error]\label{tail}
For every $i$, $\E|q_i^*-q(Y)|^2\le n^{-2ar}\exp(O_\ep(t^2))$.
\end{lemma}
\begin{proof}
Fix $T$, so that $q$ is fixed. By inclusion-exclusion the displayed sum evaluates at all ones the part through degree $r$ of the multilinear polynomial $z\mapsto q(x_i(\{v\in S:z_v=1\}))$. For $\chi_F$ with $v_B(F)\le t$, the omitted sum $R_F$ has magnitude at most $3^t$, since the function depends on at most $t$ selectors and each coefficient on $\ell$ of them is bounded by $2^\ell$. It vanishes unless at least $r$ vertices of $V(F)\setminus B$ belong to $S$. Conditional on $S,T$, every term carries the same character on the edges outside $\binom{B\cup S}2$. Hence the product for $F,G$ has mean zero unless $F\triangle G\subseteq\binom{B\cup S}2$.

Group the characters by $v_B(F)$, at cost $t+1$ by Cauchy--Schwarz. Within a group let $h'$ be the number of new nonprescribed vertices in $G$ relative to $F$. Exactly $h'$ old ones disappear. All those $2h'$ vertices must be in $S$, and at least $r$ nonprescribed vertices of $F$ must also be in $S$, with overlap allowed. The probability is at most
\[
 2^t n^{-(1/2+a)(h'+\max(h',r))}.
\]

For fixed $F$, the number of choices of $G$ at this distance is at most $n^{h'}e^{O_\ep(t^2)}$. Since
\[
 h'-(1/2+a)(h'+\max(h',r))\le -2ar ,
\]
the matrix of absolute second moments has row sums at most $e^{O_\ep(t^2)}n^{-2ar}$. It is symmetric, so the same bound holds for its operator norm. Now use $\|q\|_2\le1$ and absorb the costs of summation.
\end{proof}

\needspace{6\baselineskip}
\subsection{Comparing successive ratios}
Define $\alpha=\max_i|q_i^*-q(Y)|$, $B_0=|\beta_0^*-q_0^*|$ and
$D_i^*=\beta_i^*q_{i+1}^*-\beta_{i+1}^*q_i^*$ for $i<m$. The preceding estimates yield
\begin{equation}\label{finalest}
 \begin{aligned}
 \E\alpha &\le n^{1-ar}e^{O_\ep(t^2)},&
 \E B_0&\le K n^{-200r}e^{O_\ep(t^2)},\\
 \E|D_i^*|&\le K^2 n^{-r}e^{O_\ep(t^2)},&
 \E\sqrt{|D_1(Y)|}&\le n^{-r/2}e^{O_\ep(t^2)} .
 \end{aligned}
\end{equation}
The first bound uses the sum of the second moments in Lemma~\ref{tail}. For the second, condition on each $J\subseteq S$ in the expansion and bound the error on $X$ with any assignment inside $B\cup J$. Taking the maximum over assignments costs $e^{O_\ep(t^2)}$ by a sum over them and the density bound for fixed overwrites. Use the conditional estimate for $\Delta_T^2$. The last bound follows from \eqref{comp} without any new prescribed vertices.

For the determinant expand both starred sums. Fix $J,J'$ and condition on $J\cup J'\subseteq S$. The two evaluations $x_i(J),x_{i+1}(J')$ can be obtained from $x_i$ by overwriting signs inside the common set consisting of $B,J,J'$ and the endpoints of the next edge. Take the maximum over the two assignments, at cost $e^{O_\ep(t^2)}$, and use \eqref{comp} with only $J\cup J^\prime$ newly prescribed. The next edge adds at most two vertices to the overwrite set and need not be planted. This bounds the conditional mean absolute determinant by $n^{-r}e^{O_\ep(t^2)}$. On summing, the probabilities of the conditioning events multiply the absolute weights to give at most $K^2$, since this is the bound for every $S$. This step avoids a union bound over possible vertex labels.

Let $z=|q(Y)|$ and $\eta=n^{-A-3}$. If $z\le\max(2\alpha,\eta)$ then
$|\beta(Y)-q(Y)|\le4\alpha+2\eta+\sqrt{|D_1(Y)|}$. Otherwise every $|q_i^*|\ge z/2$. Telescope the ratios $\beta_i^*/q_i^*$ and multiply by $z$ to obtain
\[
 |\beta(Y)-q(Y)|\le 2 B_0+4\eta^{-1}\sum_{i<m}|D_i^*|.
\]
In expectation the determinant term is at most
$n^{5+A-2\ep r+\lambda r}$, absorbing exponential factors as above. The first and last terms of \eqref{finalest}, with fixed multipliers, are bounded by $n^{1-ar+\lambda r}$ and $n^{-r/2+\lambda r}$. Each is at most $n^{-A-5}$ by \eqref{budget}, since $\ep<1/2$. Together the bounds give $\E|\beta(Y)-q(Y)|\le n^{-A}$. This proves \eqref{weighted} and Proposition~\ref{phase}.

\needspace{14\baselineskip}
\section{Conditioning on binary shifts}\label{sec:modproof}
\begin{restate}{Theorem}{mod}
Fix $0<\ep<1/2$, $0<\delta<2\ep$ and $\rho=n^{-1/2-\ep}$. Let $X\sim Q$, let $Y\sim P$ or $P_{\lfloor n\rho\rfloor}$, and let $b\ge1$ be an integer. If $F$ has integer coefficients in the edge indicators and degree at most $d$ with $d+b-1\le(2\ep-\delta)\log_2 n$, then
\[
 \TV\big(\Law(F(Y)\bmod 2^b),\Law(F(X)\bmod 2^b)\big)
 \le (1+o(1))\frac{n^{-2\ep}}{2\sqrt{\pi}} .
\]
For integer coefficients in the sign basis it suffices that $b\le(2\ep-\delta)\log_2 n$, regardless of degree.
\end{restate}

Encode a graph by its indicator vector $z\in\FF_2^{\cE}$. Addition in the shifts is modulo two. We retain the sign basis $\chi_F(z)=\prod_{e\in F}(2z_e-1)$ for Fourier coefficients and projections. For a function $\phi:\FF_2^{\cE}\to\mathbb C$ with $|\phi|=1$, define
\[
 \Delta_h\phi(z)=\phi(z)\overline{\phi(z+h)}\qquad (h\in\FF_2^{\cE}).
\]
We say that $\phi$ has \emph{difference degree at most $s$} if $\Delta_{h_s}\cdots\Delta_{h_1}\phi$ is constant in $z$ for every choice of shifts. For $s=0$ this means that $\phi$ is constant. If $\phi$ has difference degree at most $s\le(2\ep-\delta)\log_2 n$, Lemma~\ref{modapprox} approximates its planted expectation by a polynomial in the clique size. We then obtain the projection bound \eqref{modtransfer}.

Fix such a phase $\phi$. Put $K=\lfloor n^{1/2-\ep+\delta/4}\rfloor$ and $f(l)=\E_{P_l}\phi$ for $0\le l\le K$. A sample from $P_l$ may be generated by first drawing a uniform $K$-set $U$ and then a uniform $l$-subset of $U$ to plant. We will keep track of how much of each $U$ intersects other such sets.

\shortbreak
\begin{lemma}[Approximation in the clique size]\label{modapprox}
There is $c_\delta>0$ such that for every $1\le t\le K$ the function $f$ on the integer grid $\{0,\ldots,K\}$ is within $2\exp(-c_\delta t)$ in sup norm of a complex polynomial of degree less than $t$.
\end{lemma}
\begin{proof}
By finite-dimensional duality it is enough to bound $|\sum_l \nu_l f(l)|$ for complex weights with $\sum_l|\nu_l|=1$ and $\sum_l\nu_l p(l)=0$ for polynomials of degree less than $t$. Draw $l$ with law $|\nu_l|$ and give the sample weight $\omega_l=\nu_l/|\nu_l|$ on its support. Choose $U$ independently. Conditional on $U,l$, draw the planted subset and the graph as above. Our target is the absolute expectation of the weight times $\phi(z)$.

\paragraph{One step of the recursion.}
At stage $r$, after fixing the earlier shifts, a sample consists of a base graph $z$ and $m=2^r$ records $(U_i,l_i,S_i)$, where $S_i\subseteq U_i$ is the planted $l_i$-set. The graph for record $i$ is $z+h_i$, with the offset $h_i$ determined by the earlier shifts. The sample weight is a product of $\omega_{l_i}$ or their conjugates. The phase is the corresponding $r$-fold difference. Initially $h_1=0$.

Square the absolute expectation at the current stage by taking two independent samples, conjugating the second integrand. Write $h=z+z'$ for the new shift. The new phase is a difference and the two lists concatenate, with $h$ added to all shifts in the second list. Before conditioning on $h$ we discard samples violating the overlap bound below, paying their probability since the integrand has modulus one. On the retained event condition on $h$ and use the resulting \emph{probability law} at the next stage. The contribution is at most the supremum of the absolute conditional expectations. This normalization allows the common base graph to have a highly nonuniform conditional distribution.

\paragraph{Overlap bound.}
For each record let $a_i$ count vertices of $U_i$ belonging to at least one other set in the list. At stage $r$ retain only histories satisfying the previous restrictions and
\begin{equation}\label{prune}
 \sum_{i=1}^m\min(t,a_i)\le \frac{rtm}{s+1}.
\end{equation}
This is automatic for $r=0$. The following observation controls the new intersections.

\paragraph{Uniformity of private vertices.}
Given all earlier shifts, the conditional law, up to a normalizing constant, has density relative to independent prior records and a uniform base graph equal to
\[
 \1_{\{\text{all preceding overlap bounds hold}\}}
 \prod_{i=1}^m 2^{\binom{l_i}2}
 \1_{\{z+h_i\text{ has all edges on the planted subset of record }i\}} .
\]
Indeed this holds initially. Multiplication for independent copies and the bijection $(z,z')\leftrightarrow(z,h)$ give the formula at each step. Normalizing constants depend only on the fixed history of shifts. In particular the weight phases play no role in the sampling law.

One may generate each $U_i$ as an ordered list of $K$ distinct vertices and use a random subset of its slots. Fix the equality pattern of all slots and the actual labels of all repeated slots. Even conditional on the sizes and selected slots, the labels of the remaining private slots are a uniform injection into the unused vertices, after marginalizing the graph. To see this, each forced edge incident to a private slot occurs in just one record. Integrating its fair base sign cancels exactly the corresponding factor two. All remaining constraints involve only repeated labels. All overlap restrictions depend only on slot equalities.

\paragraph{Cost of discarding.}
Consider the step producing $M=2^r$ records from two lists of size $M/2$. If \eqref{prune} first fails, at least $tM/(s+1)$ previously private slots counted with multiplicity have gained an intersection. On one side at least $q=\lceil tM/(2(s+1))\rceil$ private slots hit the other side. Condition on the entire opposite list, and on the pattern and repeated labels of this side. Since $MK=o(n)$, uniform injection and a union bound give failure probability at most
\[
 2\binom{MK}{q}(2MK/n)^q
 \le 2\left(\frac{4e(s+1)MK^2}{tn}\right)^q
 \le n^{-\delta tM/(8(s+1))}.
\]
Here $MK^2/n\le n^{-\delta/2}$. All estimates hold conditionally on any admissible history.

\paragraph{Termination.}
After $s$ differences the phase is constant. By \eqref{prune} some record has $a_i<t$. Choose it from the slot pattern alone. Fix all $U_j$ and all records other than $i$, leaving $l_i$ and the planted slots of record $i$ to be averaged under their original prior. After integrating the base graph, only edges forced by multiple records can affect the weight of a selection of its planted slots. This depends on the selection only through the membership indicators of its $a_i$ shared slots. Any such function is a multilinear polynomial on those indicators. A product of $j$ indicators has expectation $(l_i)_j/(K)_j$ given $l_i$. Hence the resulting expression before multiplying by $\omega_{l_i}$ or its conjugate is a polynomial of degree below $t$ under the original prior. The signed sum vanishes. This calculation is in the numerator of the conditional expectation, so posterior changes in the distribution of $l_i$ cause no difficulty.

Let $B_r$ be the supremum of absolute conditional expectations over admissible histories at stage $r$. The recursion gives $B_s=0$ and
$B_{r-1}^2\le B_r+\eta^{2^r}$ with $\eta=n^{-\delta t/(8(s+1))}$. Backwards induction gives $B_r\le2\eta^{2^r}$. Since $s=O(\log n)$, the result follows.
\end{proof}

\needspace{6\baselineskip}
\subsection{Returning to the actual clique size}
For any fixed $B>0$ there is a fixed $u=u(B,\delta)\ge2$ such that for $k\le2n\rho$,
\begin{equation}\label{modtransfer}
 \left|\E_{P_k}(\phi-\Pi_u\phi)\right|\le n^{-B}.
\end{equation}
To see this, let $\partial$ be the forward difference on the integer grid. Fourier expansion gives
\[
 f(k)=\sum_{j=0}^k \binom kj\,\partial^j f(0),\qquad
 \partial^j f(0)=\binom nj^{-1}\sum_{v(F)=j}\widehat\phi(F).
\]
Indeed the expectation of $\chi_F$ equals $\binom{k}{v(F)}/\binom{n}{v(F)}$. Truncating at $u$ gives exactly $\E_{P_k}\Pi_u\phi$.

Choose $u$ with $\delta(u+1)/4>B+2$. By Lemma~\ref{modapprox}, taking $t$ a sufficiently large constant times $\log n$, there exists a polynomial $p$ of degree below $t$ approximating $f$ on the grid to error $n^{-B-u-3}$. Replacing $f$ by $p$ at $k$ and in the first $u+1$ terms costs $O_u(n^{-B-3})$ since $\partial^j$ has absolute coefficient sum $2^j$. On the continuous interval $[0,K]$, Markov's polynomial inequality gives
\[
 \|p^{(j)}\|_\infty\le (2t^2/K)^j\|p\|_\infty .
\]
For complex coefficients apply the real inequality to rotated real parts. Comparing a maximizer to the nearest grid point gives $\|p\|_\infty\le 2$ for large $n$, since $t^2=o(K)$. Repeated integration bounds $|\partial^j p(0)|$ by the same derivative norm for $j\le t$. Thus the omitted sum for $p$ is at most
\[
 2\sum_{j>u}\frac{(2k t^2/K)^j}{j!}
 \le n^{-\delta(u+1)/4+o(1)} ,
\]
proving \eqref{modtransfer}.

\begin{proof}[Proof of Theorem~\ref{mod}]
For any integer $a$, use the phase $\phi(z)=\exp(2\pi\ii a F(z)/2^b)$. An indicator monomial of degree at most $d$ is a linear combination of sign characters with coefficients in $2^{-d}\Z$. Each additive difference of a character multiplies it by zero or two. After $d+b$ differences the phase is identically one, so $d+b-1$ differences give a constant. For integer sign coefficients the same reasoning gives difference degree at most $b-1$. Apply \eqref{modtransfer} with $B=4$ to every modular Fourier character. The sum of absolute Fourier coefficients of any $[0,1]$-valued rule on $\Z/2^b\Z$ is at most $2^{b/2}$ by Parseval. Hence its error is $o(n^{-2\ep})$, and Lemma~\ref{lem:edge-reduction} proves the theorem.
\end{proof}

The number of records doubles at each step. The estimate $2^sK^2/n=o(1)$ explains the restriction on $s$. Recovering the full integer by taking a larger modulus would in general exceed this bound.

\clearpage

\begingroup
\linespread{1}\small
\phantomsection

\endgroup
\end{document}